%% file: main.tex
\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathrsfs}
\usepackage{microtype,xcolor}
\usepackage[a4paper,textwidth=158mm,top=26mm,bottom=26mm,
            headheight=15pt,headsep=7mm]{geometry}
\definecolor{ink}{RGB}{17,74,91}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered,breaklinks]{hyperref}
\hypersetup{pdfauthor={Wenxuan Chen},pdflang={en},
 pdftitle={The Integral Tate Conjecture for One-Cycles over Finite Fields},
 pdfsubject={Algebraic cycles and unramified cohomology},
 bookmarksdepth=2}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Gal}{Gal}

\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\SO}{SO}

\DeclareMathOperator{\Spec}{Spec}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\bP}{\mathbb P}
\newcommand{\cL}{\mathcal L}
\newcommand{\cN}{\mathcal N}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\nr}{\mathrm{nr}}
\newcommand{\Ts}{\mathrm{tors}}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries \@title\par\end{center}}
\renewcommand{\@setauthors}{\vskip 9pt\begin{center}\large
 \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip 9pt}
\renewcommand{\l@section}{\@tocline{1}{1.5pt}{1pc}{}{}}
\makeatother
\title[Integral Tate for one-cycles over finite fields]{%
The Integral Tate Conjecture for One-Cycles\\ over Finite Fields}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{21 December 2026}
\subjclass[2020]{Primary 14C25, 14G15. Secondary 14F20, 14F22, 14D05}
\keywords{Integral Tate conjecture, one-cycles, finite fields,
unramified cohomology, Lefschetz pencils, cycle class map}
\begin{document}
\begin{abstract}
\normalsize
Let $X$ be a smooth projective variety of pure dimension $d\ge 1$ over a
finite field of characteristic $p$. For every prime $\ell\ne p$, we prove
that the cycle map identifies the $\ell$-adic completion of the Chow group
of one-cycles with the full arithmetic cohomology group
$H^{2d-2}_{\mathrm{\acute et}}(X,\mathbb Z_\ell(d-1))$.
In particular, the integral cycle map is surjective, including on
classes that vanish over the algebraic closure. For threefolds we
deduce the vanishing of degree three unramified cohomology with
coefficients in $\mathbb Q_\ell/\mathbb Z_\ell(2)$. The proof uses
the Tate theorem for divisors on surfaces over finite fields. A line
in the exceptional plane of a blowup gives an integral pairing that
controls Frobenius in a pencil of surfaces. To prove injectivity
after completion, we lift cycles with prescribed cohomology classes
through ramified covers and divide the difference of two generic
points on a curve.
\end{abstract}
\maketitle
\tableofcontents
\input{introduction}
\input{preliminaries}
\input{residual}
\input{reflection-words}
\input{fixed-vectors}
\input{pencils}
\input{full-pencil}
\input{orbits}
\input{edges}
\input{orthogonal-sections}
\input{unitary}
\input{antiunitary}
\input{twisted-roots}
\input{twisted-sections}
\input{etale-norms}
\input{marked-curves}
\input{branched-norms}
\input{separation}
\input{division}
\input{completion}

\input{references}
\end{document}

%% file: introduction.tex
\section{Introduction}\label{sec:intro}

Let $X$ be a smooth projective variety of pure dimension $d\ge1$
over a finite field $k$ of characteristic $p$. For a prime
$\ell\ne p$, consider the arithmetic cycle map
\[
 \cl_X:\CH_1(X)\otimes\Z_\ell\longrightarrow
             H^{2d-2}_{\et}(X,\Z_\ell(d-1)).
\]
Here $\CH_1$ denotes one-cycles modulo rational equivalence, and
the cohomology is taken over $k$ itself. Even when every geometric
Frobenius invariant has a cycle representative over $k$, there
remains the problem of representing the classes whose restriction
to the algebraic closure is zero. This distinction can affect the
answer for cycles of higher dimension \cite{SS24}.

\begin{theorem}[Integral Tate for one-cycles]\label{main:surj}
The map $\cl_X$ is surjective for every $\ell\ne p$.
\end{theorem}

Our second result concerns relations between cycles. Define
\[
 \cN(X)=\ker\cl_X,\qquad
 \widehat{\CH_1(X)}_\ell=\varprojlim_a\CH_1(X)/\ell^a .
\]
The kernel is taken on the ordinary tensor product.

\begin{theorem}[Completion]\label{main:complete}
One has $\cN(X)=\ell\cN(X)$, and the cycle map induces an isomorphism
\[
 \widehat{\CH_1(X)}_\ell
      \xrightarrow{\;\sim\;}H^{2d-2}_{\et}(X,\Z_\ell(d-1)).
\]
For every positive integer $n$ prime to $p$, the map
\[
 \CH_1(X)/n\longrightarrow H^{2d-2}_{\et}(X,\Z/n(d-1))
\]
is injective. For $n=\ell^a$ its image consists of the reductions
of integral $\ell$-adic classes.
\end{theorem}

\begin{theorem}[Unramified cohomology]\label{main:nr}
If $X$ is a smooth projective geometrically integral threefold over
$k$, then for every $\ell\ne p$ and every $n$ prime to $p$,
\[
 H^3_{\nr}(k(X)/k,\Q_\ell/\Z_\ell(2))=0,\qquad
 H^3_{\nr}(k(X)/k,\mu_n^{\otimes2})=0 .
\]
The same conclusions hold after extending the field of constants
to $\bar k$.
\end{theorem}

All three theorems apply over every finite extension of $k$.
Theorem~\ref{main:nr} answers the prime-to-$p$ part of
Colliot-Th\'el\`ene and Kahn's Question~5.4 \cite{CTK}.
For a threefold with a larger field of constants one applies
the result over that field, and for a disconnected scheme one
works component by component. Surjectivity alone gives divisibility
of the unramified group. Injectivity at all finite levels gives
a uniform bound for the orders of its $\ell^a$-torsion subgroups,
which forces vanishing.

\subsection{Relation to earlier results}

Our external input is the Tate theorem for divisors on surfaces
over finite fields, in the form \eqref{eq:surface-tate}.
We invoke the proof in OpenAI's preprint of 19 December 2026
\cite[Theorem~1.1]{OA}. The arguments below also give implications
from \eqref{eq:surface-tate} for a fixed $\ell$ over the finite
extensions of a fixed $k$. In particular, the surface generation
theorems and the construction of sections killing torsion classes
are independent of this input.

Schoen \cite[Theorem~0.5]{Schoen} deduced from the surface
conjecture that integral geometric classes fixed by an open
subgroup of $G_k$ are represented by cycles over $\bar k$.
Descent by trace multiplies a class defined over $k$ by the degree
of the extension of definition of the cycle. This can lose
information at $\ell$. For rational coefficients, the result on
one-cycles follows from the divisor theorem and hard Lefschetz,
as in \cite[Corollary~14.1]{OA}.

Scavia and Suzuki \cite[Theorem~1.2]{SS} proved arithmetic
surjectivity from the surface conjecture in odd characteristic
for varieties lifting smoothly and projectively to the Witt
vectors, outside a finite set of coefficient primes. For the cube of the Fermat cubic in
characteristic $p\ne3$ they proved vanishing of the unramified group
for $\ell\ne p$, with the extra condition $\ell>3$ if
$p\equiv1\bmod3$ \cite[Theorem~1.1]{SS}. Tian and Xu formulated the arithmetic
surjectivity problem as \cite[Conjecture~1.1]{TX} and proved it
for varieties geometrically admitting a separably rationally
connected fibration over a curve \cite[Theorem~1.3]{TX}.
In a concurrent preprint, J.~Chen \cite[Theorem~1.3]{JC}
removed the lifting hypothesis in odd characteristic, retaining
a finite exceptional set of primes. Theorem~\ref{main:surj}
allows arbitrary characteristic and has no exceptional invertible
prime. Our use of a pencil and of Frobenius elements to detect
classes owes much to Schoen's method and its arithmetic development
by Scavia and Suzuki.

One consequence is the following form of the local--global
principle for zero-cycles. We give it for a smooth projective
total space, the setting in which it follows directly from
Colliot-Th\'el\`ene's reduction.

\begin{corollary}\label{main:local}
Let $X\to C$ be a dominant morphism of smooth projective
geometrically integral varieties over $k$, with $C$ a curve
and smooth geometrically integral generic fibre $V/k(C)$ of
dimension $r$. Write $K=k(C)$ and $V_v=V\times_K K_v$.
Let $(z_v)_v$ be a family of local zero-cycles orthogonal to
$\Br(V)\{\ell\}$ under the Brauer--Manin pairing.
For every $a\ge1$ there is $z_a\in\CH_0(V)$ whose class agrees
with that of $z_v$ in $H^{2r}(V_v,\Z/\ell^a(r))$ at every $v$.
\end{corollary}
\begin{proof}
The morphism is flat since it is dominant from an integral
scheme to a smooth curve. For $r\ge1$ apply
\cite[Proposition~3.2, p.~8]{CT99} with $i=r$ and $j=1$,
as recalled in \cite[\S1.3]{SS}. The required surjectivity on
completions follows from Theorem~\ref{main:surj}, since the target
is complete. The Kummer sequence identifies the orthogonality
condition with the one for the Brauer pairing. This gives a single
cycle at each level for all places.
For $r=0$ one has $V=\Spec K$. Global reciprocity supplies Brauer
classes with invariants $1/\ell^a$ and $-1/\ell^a$ at any two
distinct places and zero elsewhere. Thus all local degrees are
congruent modulo $\ell^a$, which gives the assertion.
\end{proof}

\subsection{Outline of the proof}

The first step is geometric. We reduce to a threefold and choose
a pencil of surfaces after blowing up a point. A line in the
exceptional plane disappears on pushforward to the threefold.
Adding its class to the class we want to lift changes one pairing
by a unit. We arrange that the vector in this pairing lies in
the radical of the vanishing lattice modulo $\ell$. A product
of two reflections then corrects the lifting problem one power
of $\ell$ at a time. The same product, applied to a space enlarged
by one dimension, detects the part of an arithmetic class carried
by a cocycle. Keeping the abstract vanishing module throughout
retains the relations lost by reduction inside the ambient
cohomology. The proof of Theorem~\ref{main:surj} ends in
Section~\ref{sec:orth}.

For the kernel we need to lift a cycle through a finite cover
and prescribe the arithmetic class of its lift. We first do this
for certain \'etale covers of prime degree. A blowup along curves
turns the obstruction into a torsion class in degree three with
coefficients in the kernel of trace. We kill this class on a
surface of prescribed divisor class modulo $\ell$. A second
application of surface generation corrects the cohomology class
upstairs. For $\ell=2$ the trace kernel is a sign system. For
odd $\ell$ the integral calculation requires a ramified cyclotomic
coefficient ring. Moving a node gives a primitive root of unity
on its vanishing line. This supplies the first congruence in the
unitary calculation of Section~\ref{uni:unitary}.

To pass to ramified covers we move a curve so that each of its
contacts with the branch divisor has multiplicity divisible by
$\ell$. This requires taking a root of the divisor of marked
points on a varying curve. A free action on an auxiliary complete
intersection then reduces the lifting problem to the \'etale case
(Theorem~\ref{ram:branched}).

Finally, on a general curve through two moving points $x,y$ we
divide $[x]-[y]$ by $\ell$ on its Jacobian. For odd $\ell$ we
descend the pair by interchanging the points under the quadratic
constant field involution. This puts the required inversion action
on every successive cyclic cover. After separating their branch
divisors we can lift through all these covers while retaining
zero arithmetic class. The difference of the two projections acts
surjectively on $\cN(X)$ and now factors through multiplication
by $\ell$. This proves divisibility in
Section~\ref{tower:division-section}. The last section deduces
Theorems~\ref{main:complete} and~\ref{main:nr}. It also gives
a condition on zero-cycles under which the ordinary tensor product
already maps isomorphically to arithmetic cohomology
(Corollary~\ref{main:support}).

%% file: preliminaries.tex
\section{The surface input and arithmetic duality}\label{sec:basics}

Throughout, $k$ is finite of characteristic $p$, $\bar k$ is an algebraic
closure, and $k_r$ is the extension of degree $r$ in $\bar k$.
We use arithmetic Frobenius as the generator of $G_k=\Gal(\bar k/k)$.
Put
\[
  O=\Z_\ell,\qquad F=\F_\ell,\qquad J=\Q_\ell/\Z_\ell
  \qquad(\ell\ne p).
\]
We write $\bar X=X_{\bar k}$ and use \'etale cohomology throughout.
For an integral local system we take continuous cohomology. On schemes
of finite type over $k$ or $\bar k$ the groups with finite coefficients
are finite, so the integral groups used here are inverse limits of the
finite ones. We use the usual Tate twists, sometimes suppressing them
over $\bar k$ after choosing compatible roots of unity.
For a smooth projective $d$-fold and a locally constant system $\cL$ of
finite free $O$-modules write
\[
 B_i(X,\cL)=H^{2d-i}(X,\cL(d-1)),\qquad B_i(X)=B_i(X,O).
\]
We use these groups also for varieties with a larger field of constants.
Their values are intrinsic to the scheme, and pushforward to the
smaller field incorporates the trace.

\subsection{Divisors on a surface}

The only Tate theorem needed as input is the following assertion, for
every smooth projective surface $S$ over a finite extension of $k$.
Writing $k$ for that extension, one has
\begin{equation}\label{eq:surface-tate}
  \Pic(S)\otimes\Q_\ell\longrightarrow
  H^2(\bar S,\Q_\ell(1))^{G_k}\quad\text{surjective}.
\end{equation}
This is the surface theorem of OpenAI \cite[Theorem~1.1]{OA}.
In particular it applies in characteristic two. We give the passage
to integral arithmetic classes since the injectivity here will be
used in the norm argument.

\begin{lemma}\label{geom:pic}
For any smooth projective surface over a finite field the arithmetic
Chern class is an isomorphism
\[
 c_1:\Pic(S)\otimes O\xrightarrow{\;\sim\;}H^2(S,O(1)).
\]
\end{lemma}
\begin{proof}
We may work one connected component at a time over its field of
constants. The group $\Pic(S)$ is finitely generated by the
N\'eron--Severi theorem and finiteness of the rational points of
the Picard variety. Taking inverse limits in the Kummer sequences gives
\[
 0\longrightarrow\Pic(S)\otimes O\longrightarrow H^2(S,O(1))
    \longrightarrow T_\ell\Br(S)\longrightarrow0 .
\]
The left hand systems have surjective transition maps. The term
$H^1(k,H^1(\bar S,\Q_\ell(1)))$ vanishes by weights, since Frobenius
has no eigenvalue $1$ on $H^1(\bar S,\Q_\ell(1))$.
Hochschild--Serre and \eqref{eq:surface-tate} therefore give
surjectivity over $\Q_\ell$. The Tate module on the right is torsion
free, so it vanishes.
\end{proof}

\subsection{Duality and a reduction in dimension}

For smooth projective $X$ put $\cL^\vee=\mathcal Hom_O(\cL,O)$.
Cup product and trace give perfect pairings, in the sense of
Pontryagin duality,
\begin{equation}\label{eq:dual}
 B_i(X,\cL)\ \times\
 H^{i+1}(X,\cL^\vee\otimes J(1))
   \longrightarrow H^1(k,J)=J .
\end{equation}
Indeed, at each level this follows by geometric Poincar\'e duality
and the duality of invariants and coinvariants over a finite field.
Taking limits gives \eqref{eq:dual}. We use the finite coefficient
version in the same way. The geometric dual of
$H^j(\bar X,\cL(t))$ is
$H^{2d-j}(\bar X,\cL^\vee\otimes J(d-t))$.
These pairings are compatible with proper pushforward and pullback
by the projection formula \cite[Expos\'e XVIII]{SGA4}.
In particular a submodule of $B_i(X,\cL)$ is the whole group if
its annihilator vanishes, since submodules of finitely generated
$O$-modules are closed.

For $i=2$ the sequence
\begin{equation}\label{eq:HS}
 0\longrightarrow H^1(k,H^{2d-3}(\bar X,\cL(d-1)))
 \longrightarrow B_2(X,\cL)
 \longrightarrow B_2(\bar X,\cL)^{G_k}
 \longrightarrow0
\end{equation}
follows from Hochschild--Serre and $\operatorname{cd}_\ell(k)=1$.
Under \eqref{eq:dual} the classes in $H^3(X,\cL^\vee\otimes J(1))$
restricting to zero on $\bar X$ are exactly the dual of the
right hand group of \eqref{eq:HS}. Indeed these classes are
$H^1(k,H^2(\bar X,\cL^\vee\otimes J(1)))$, and cup product with
the left hand group of \eqref{eq:HS} has filtration at least two.
For a finite extension $k'/k$, corestriction
$H^1(k',J)\to H^1(k,J)$ is the identity when both groups are read
on their respective arithmetic Frobenius elements. The transfer
sends the generator for $k$ to that for $k'$.

\begin{lemma}\label{geom:cut}
If $P\subset X$ is a smooth complete intersection of dimension three
obtained by successive smooth ample sections, then
\[
 B_2(P,\cL)\longrightarrow B_2(X,\cL)\quad\text{is onto},\qquad
 B_1(P,\cL)\longrightarrow B_1(X,\cL)\quad\text{is an isomorphism}.
\]
The first conclusion still holds with the trace included if the
sections are taken over an extension of degree prime to $\ell$.
\end{lemma}
\begin{proof}
The complement of a smooth ample section in a smooth projective
$n$-fold is affine. Affine vanishing and duality give the geometric
weak Lefschetz isomorphisms in degrees $<n-1$ and injectivity in
degree $n-1$ for finite locally free coefficients
\cite[Expos\'e XIV]{SGA4}. This applies also over finite quotients
of a discrete valuation ring and to dual coefficients. Passing to
the direct limit and applying Hochschild--Serre gives injectivity
in arithmetic degree three and an isomorphism in degree two for
$\cL^\vee\otimes J(1)$. Now apply \eqref{eq:dual}. For the last
assertion restriction followed by trace multiplies by a unit.
\end{proof}

When a finite list of open conditions is imposed on geometric
parameters in a geometrically integral parameter space, we use
Lang--Weil \cite{LangWeil} over extensions of all sufficiently large
degrees. In particular the degrees can be taken congruent to $1$
modulo any fixed integer. The following version for prescribed
Frobenius elements will be useful.

\begin{lemma}\label{geom:cheb}
Let $U$ be smooth and geometrically integral over $k$, and set
$\Pi=\pi_1(U)$, $\Pi_0=\pi_1(U_{\bar k})$, with fixed geometric
base point. Suppose a nonempty open subset of $\Pi$ contains an
element $\gamma$ mapping to arithmetic Frobenius in $G_k$. For any
$M\ge 1$ there is a point of $U(k_r)$ with $r\equiv1\bmod M$
whose Frobenius lies in that open set, after a choice of path.
One can impose membership in any given dense open of $U$.
\end{lemma}
\begin{proof}
Choose a finite quotient of $\Pi$ in which the inverse image of the
image of $\gamma$ is contained in the open set. In the connected
Galois cover belonging to this quotient take a geometric component.
The action of arithmetic Frobenius on the components agrees with
that of the specified element, in the convention of the fibre
functor. Twisting Frobenius by its inverse gives a descent of the
component to $k$. More explicitly, identify a geometric fibre
with the quotient so that monodromy acts on the left. Compose
Frobenius with the deck transformation given by right multiplication
by the inverse of the specified element. The two actions commute,
and this composite stabilizes the chosen component containing
the identity in the marked fibre. Lang--Weil gives points on the
twist over $k_r$ in the prescribed open for every sufficiently
large $r$. Take $r$ congruent to $1$ modulo $M$ and the order of
the specified element. Undoing the twist gives the required
Frobenius conjugacy class, and a path chooses the representative.
\end{proof}

%% file: residual.tex
\section{Reflections on the residual quotient}\label{res:section}

Let $F=\mathbb F_\ell$, and let $B$ be a nondegenerate symmetric
bilinear form on an $s$-dimensional $F$-space $V$, alternating if
$\ell=2$. Let $\mathcal D\subset V\setminus\{0\}$ span $V$.
In odd characteristic assume $B(d,d)\ne 0$ for $d\in\mathcal D$.
Write
\[
 r_d x=
 \begin{cases}
 x-2B(d,x)d/B(d,d)&(\ell\ne 2),\\
 x+B(d,x)d&(\ell=2).
 \end{cases}
\]
Assume that the lines $Fd$ form a single orbit under
$\Gamma=\langle r_d:d\in\mathcal D\rangle$. In characteristic two
this is an assumption on the vectors themselves.

\begin{lemma}\label{res:simple}
The module $V$ is absolutely irreducible and
$\operatorname{End}_\Gamma(V)=F$. For any $j$ independent roots
$d_1,\dots,d_j$ in $\mathcal D$ the product of their reflections
has fixed space $\langle d_1,\ldots,d_j\rangle^\perp$ of dimension $s-j$.
\end{lemma}
\begin{proof}
Over any extension field, a nonzero vector in a stable subspace
pairs nontrivially with some root. Subtracting its image under the
corresponding reflection gives a nonzero multiple of that root.
Transitivity gives the whole space. An endomorphism commuting with
$\Gamma$ preserves the line $(r_d-1)V$ and acts by the same scalar
on all its translates. Finally the successive changes to a vector
under the $j$ reflections lie on independent lines. If their sum
vanishes, each change vanishes.
\end{proof}

\subsection{Odd characteristic}

\begin{proposition}\label{res:odd}
Suppose $\ell$ and $s$ are odd, $s\ge 11$, and $\ell\nmid s+2$.
Then $H^1(\Gamma,V)=0$. The possibilities for the action are as follows.
\begin{enumerate}
\item The group is $O(V)$ or the subgroup generated by one of its
two classes of reflections. In both cases it contains $O(V)'$.
\item In a basis over $\overline F$, the group consists of all signed
permutations or all permutations with an even number of sign changes.
\item The group is $S_{s+1}$ on the hyperplane of vectors of coordinate
sum zero, with $\ell\nmid s+1$.
\end{enumerate}
\end{proposition}

\begin{proof}
If $g$ is an isometry and $\operatorname{rank}(g-1)=1$, the image
of $g-1$ is the orthogonal complement of its fixed hyperplane.
If $g$ were unipotent,
this image would be an isotropic line $Fu$. Writing
$gx=x+a(x)u$ and comparing norms gives $2a(x)B(x,u)=0$ for every
$x$, impossible for two nonzero linear forms. Thus the theorem and
table of Zalesskii and Serezhkin apply over $\overline F$
\cite[pp.~478--480, especially \S\S0.3 and 0.6--0.8]{res:ZS}.
All exceptional ranks are at most eight. The additional symmetric
group $S_{s+2}$ on a quotient of its augmentation module requires
$\ell\mid s+2$.

In the monomial rows of the table the group contains the permutations
and diagonal matrices with entries $t,t^{-1}$ at any two positions
and $1$ elsewhere. Here $t$ has order $m$ or $2m$, respectively,
in the notation of \cite[\S0.6]{res:ZS}. If $t^2\ne 1$, invariance
forces $B(e_1,e_1)=0$ and $B(e_1,e_j)=0$ for $j\ne 1$, by putting
$t^{-1}$ at a position other than $1,j$. This leaves exactly the
two signed permutation groups in the statement.

For the orthogonal rows let the field in the table be $\mathbb F_q$.
For a fixed represented norm $a\ne0$ of the generating class we may
choose two vectors of norm $a$ with any prescribed inner product
$b\in\mathbb F_q$. Indeed the perpendicular space of the first
represents every scalar, since any nondegenerate binary form over
a finite field of odd order does so by counting squares.
The product of the two reflections has trace $s-4+4b^2/a^2$,
which lies in $F$. Thus $F$ contains every square of $\mathbb F_q$,
hence all of $\mathbb F_q$ by taking differences.
Here and in the symmetric case conjugacy descends to $F$ since the
intertwining equations are
linear over $F$ and a nonzero intertwiner is invertible by
irreducibility. The invariant form is unique up to scale by
Lemma~\ref{res:simple}.

We record why the subgroup generated by either reflection class
contains the derived group, also for use on a perpendicular space.
In any such orthogonal space $W$ of dimension at least six let $H$
be generated by all reflections of a prescribed norm square class.
For independent $u,v$ of the same nonzero norm $a$, choose $t$ with
$2(a-t)$ in that class. There is a vector $w$ of norm $a$ with
$B(w,u)=B(w,v)=t$. The direction of this affine space of solutions
to the linear equations has rank at least $\dim W-4$, so on a
translate of a nondegenerate plane the norm takes all values by
completing the square. Reflections in $u-w$ and $w-v$ carry $u$
successively to $w$ and $v$. Thus all reflections of the other
class have the same image modulo $H$, which is normal in $O(W)$.
As reflections generate $O(W)$, the quotient has order at most two.

For $O(V)$ a cocycle can be made zero on the central element $-1$
by subtracting a coboundary. Its values then lie in $V^{\langle-1\rangle}=0$.
Each remaining group is generated by $s$ reflections. For a subgroup
generated by one orthogonal reflection class this follows from
\cite[\S0.8, p.~480]{res:ZS}, whose exceptions have dimensions at most
five. For the signed permutations take adjacent
swaps and one sign change, or adjacent swaps and a swap with both
signs reversed. For $S_{s+1}$ take adjacent swaps.
For such generators $r_1,\ldots,r_s$ the map
\[
 V\longrightarrow\bigoplus_{i=1}^s(r_i-1)V,\qquad
 v\longmapsto\big((r_i-1)v\big)_i
\]
is injective since $V^\Gamma=0$, hence an isomorphism.
For any cocycle $c$, the relation $r_i^2=1$ gives
$c(r_i)\in\ker(1+r_i)=(r_i-1)V$. A single coboundary therefore
agrees with $c$ on every generator.
\end{proof}

\begin{corollary}\label{res:stabilizer}
Under the hypotheses of Proposition~\ref{res:odd}, suppose also
$s\equiv-1\pmod\ell$. For $d\in\mathcal D$ let
$\Gamma_d=\{g\in\Gamma:gd=d\}$. Then
\[
 \operatorname{Hom}_\Gamma(V,\operatorname{Sym}^2 V)=0,\qquad
 \operatorname{Hom}(\Gamma_d,F^+)=0 ,
\]
where $F^+$ is the additive group.
\end{corollary}
\begin{proof}
The congruence excludes the symmetric group in the third case.
In either remaining case the group contains all even sign changes
in a suitable basis. Indeed in the orthogonal case we can rescale
the form to have square determinant since $s$ is odd, and split off
unit vectors successively to obtain an orthonormal basis. A change
of two signs is the commutator of a single sign change and a swap.
On this diagonal subgroup the coordinate characters are distinct
from the trivial character and from every product of two coordinate
characters. This proves the first assertion.

In the orthogonal case put $W=d^\perp$. Inside $O(W)$ the stabilizer
contains the subgroup generated by the prescribed class of reflections
in $W$. This subgroup is generated by involutions and has index at
most two in $O(W)$ by the preceding proof. In the monomial case a
reflection has its root supported on one or two coordinates. The
permutation image of the stabilizer preserves that support and
contains the full symmetric group on its complement, of index at
most two in the image. The diagonal kernel is a $2$-group.
In both cases any homomorphism to $F^+$ vanishes.
\end{proof}

\subsection{Characteristic two}

Here a quadratic refinement of $B$ means a function $Q$ with
$Q(x+y)=Q(x)+Q(y)+B(x,y)$. We will need a statement about functions
on the roots even when there is no invariant refinement on $V$.

\begin{proposition}\label{res:binary}
Let $\ell=2$ and $s\ge 8$. Suppose that $4\mid s$ or that
$\mathcal D$ contains three distinct pairwise orthogonal roots
which all pair to $1$ with a fourth root.
For any quadratic refinement $Q$ of $B$, every $f:\mathcal D\to F$
satisfying
\[
 f(d+e)=f(d)+f(e)\qquad (d,e\in\mathcal D,\ B(d,e)=1)
\]
has the form
\[
 f(d)=\lambda(d)+a(1+Q(d))\qquad
 (\lambda\in V^\vee,\ a\in F).
\]
If a refinement takes value $1$ on all roots, every such $f$ is
the restriction of a linear form and $H^1(\Gamma,V)=0$.
\end{proposition}

\begin{proof}
Join roots when they pair to $1$. The graph is connected since
each transvection preserves every component and the roots form
one orbit. Sums of adjacent roots are roots. Call such additions
the operations generating roots from a chosen subset.
We give the graph argument to keep track of the labels as well as
the roots. For the related description of basis graphs by changes
of basis see Seven \cite[Theorem~3.7, p.~5 of the preprint]{res:Seven}.

\smallskip
\noindent\emph{Finding a chain or an $E_6$.}
An independent chain of $m$ roots, with only consecutive pairs
adjacent, spans the space of even subsets of $m+1$ points with
symmetric difference and the dot product. Identify the chain with
the consecutive pairs. Their transvections act by adjacent swaps,
so every pair is generated. The pairing of any root $y$ with these
pairs is specified by a subset $S$ up to complementation, with
value $1$ on pairs crossing the cut. If both sides have at least
three points, take three from each side in that order. Their five
consecutive pairs together with $y$ give an $E_6$ diagram, with
$y$ attached to the middle pair. Its span is nondegenerate of
dimension six, since the radical of the five pairs is generated
by the full six-point set, which pairs to $1$ with $y$.

Start with an adjacent pair of roots. Given a chain of even length
$m<s$, its span $W$ is nondegenerate. By connectedness and spanning,
a root $y$ outside $W$ pairs nontrivially with $W$. A cut with a
singleton side extends the chain after reordering the points.
The only remaining case before finding an $E_6$ is a side of size
two, say $u$. Then $y=u+b$ with $0\ne b\in W^\perp$, and $u'+b$
is a root for every pair $u'$ by permutations. Take a root $z$
pairing to $1$ with $b$. If its cut already gives an extension or
an $E_6$, we are done with this step. If its cut is trivial, add
$u'+b$ to make the cut a pair. Now the smaller side is a pair.
Add $u'+b$ with $u'$ disjoint from it. Each addition is between
adjacent roots and preserves the pairing with $b$, so the new root
remains outside $W$. Its cut has a side of size four, with complement
of size one or at least three since $m+1$ is odd and at least five.

After extending to length $m+1$, the set of all $m+2$ points spans
the radical of the new chain. A root pairing to $1$ with this
vector is outside the span and cuts the points into two odd sets.
Thus we can extend once more or find an $E_6$. Iteration gives a
chain basis or an $E_6$.

\smallskip
\noindent\emph{The chain case without an $E_6$.}
For a chain basis every root is an even subset of $s+1$ points.
The cut criterion leaves only pairs and complements of singletons.
Regard the latter as pairs joining the omitted point to a new point.
For distinct roots, adjacency is intersection in one point, so a
root cannot be adjacent to three pairwise disjoint pairs. Hence
$4\mid s$. Set $Q_0(u)=|u|/2\bmod 2$ in the original even subset
model. It takes value $1$ on pairs and $0$ on complements of
singletons. Subtract from $f$ the linear form matching it on the
chain basis. The result vanishes on the generated pairs, hence is
invariant under their transvections and constant on the remaining
roots. This proves the formula with $Q_0$.

\smallskip
\noindent\emph{Growing an $E_6$.}
We construct a basis of roots and a refinement $Q_0$ taking value
$1$ on the basis, such that all vectors of value $1$ are generated
from it. Start with the six roots above, prescribing these six
values. In the even subsets $L$ of the six points the refinement
is $|u|/2\bmod 2$. For the extra root $y$ with cut $S$ of size
three, $Q_0(y+u)=1$ precisely when $|S\mathbin{\triangle}u|=3$.
The swaps act on this last subset by permutations, giving all
twenty such roots. In particular both $y$ and $y+r$ occur for
the full set $r$, and their pairing is $1$. This generates $r$,
the only vector of value $1$ in $L$ besides the pairs.

In a nondegenerate space of dimension $n\ge 6$ over $F$, either
quadratic value occurs at least four times subject to at most two
consistent linear equations. The direction has dimension at least
$n-2>n/2$ and contains a nondegenerate plane. Both values occur
on each of at least four translates of this plane. In particular
the transvections at all vectors of value $1$ act transitively on
the nonzero vectors of each given value. For distinct vectors of
equal value pairing to $1$, use the transvection at their sum.
If they pair to zero, pass through a vector of the same value
pairing to $1$ with both.

Suppose the constructed nondegenerate span $W$ is proper.
Choose roots $u+b,v+c$ with $u,v\in W$, $b,c\in W^\perp$,
$u\ne 0$, $B(b,c)=1$, using connectedness and then spanning.
Adjoin these roots to the basis, extending the refinement by
assigning both value $1$. For $t=b,c,b+c$ call a direction $t$
attained if some $w+t$ of value $1$ with $0\ne w\in W$ has been
generated. Transitivity on $W$ then gives every such $w+t$.
We have $b$ and also $c$ if $v\ne 0$. If $v=0$, adding $c$ to
$u+b$ gives $b+c$. From two attained directions obtain the third
by choosing distinct nonzero orthogonal $W$ components of the
required values and adding the resulting adjacent roots.
Finally if $Q_0(t)=1$, the two other directions have equal value.
Choosing the same nonzero $W$ component for both gives $t$ by
addition. This completes the construction on
$W\perp\langle b,c\rangle$ and hence, by induction, on $V$.

Subtract the linear functional matching $f$ on the constructed
basis. The difference vanishes on every vector of value $1$ and
is constant on the remaining roots by transitivity on the nonzero
vectors of value zero. This proves the formula with $Q_0$ in
this case too. Since two refinements differ by a linear functional,
it holds with any $Q$.

\smallskip
\noindent\emph{Cocycles.}
Suppose now $Q=1$ on $\mathcal D$.
For each root $d$ the roots orthogonal to $d$ span $d^\perp$.
By transitivity it suffices to take $d$ in the constructed basis.
In the chain case the pair $d$ together with the pairs disjoint
from it span $d^\perp$. In the $E_6$ case $Q_0(d)=1$, so each
coset of $Fd$ in $d^\perp$ has a representative of value $1$.
For a cocycle $c$ the involution relation gives $B(c(r_d),d)=0$.
For a distinct orthogonal root $e$, commutation gives
\[
 (r_e-1)c(r_d)=(r_d-1)c(r_e)\in Fe\cap Fd=0 .
\]
Consequently $c(r_d)=f(d)d$. The relation $r_dr_er_d=r_{d+e}$
for adjacent roots gives the stated addition rule for $f$.
Thus $f(d)=B(d,v)$ for some $v\in V$ by the formula with $Q$,
and $c(g)=gv-v$ on the generators.
\end{proof}

%% file: reflection-words.tex
\section{Integral reflection words}\label{orth:words}

We work first over \(F=\mathbb F_\ell\).  Let \(A\) be a finite
dimensional space with a quadratic form \(q\) and polar form
\((\, ,\, )\).  Put
\[
 R=\operatorname{rad}(\, ,\, ),\qquad
 R_0=\{b\in R:q(b)=0\},\qquad V=A/R,\qquad s=\dim_F V.
\]
Write \(p:A\to V\) for the projection.  For odd \(\ell\) we have
\(q(t)=(t,t)/2\) and \(R_0=R\).  For \(\ell=2\), the restriction
of \(q\) to \(R\) is linear and may be nonzero.

Let a family of roots \(\delta\) with \(q(\delta)=-1\) span \(A\).
We allow repetitions and require \(p\delta\ne0\) for every root.
Let \(\Gamma\) be generated on \(V\) by the maps induced by
\[
 s_\delta(t)=t+(t,\delta)\delta .
\]
For odd \(\ell\) assume that \(V\) is absolutely irreducible and
\(H^1(\Gamma,V)=0\).  For \(\ell=2\) assume that the projected
roots form one \(\Gamma\)-orbit and satisfy the hypotheses of
Proposition~\ref{res:binary}, as they do when \(s\ge8\) and
\(4\mid s\).  In this case absolute irreducibility follows from
Lemma~\ref{res:simple}.

\subsection{Translations and labels}

We keep track of a word in the algebra
\(\mathcal I_A=A\otimes_F A\), with a formal unit adjoined.  Use
\[
 (a\otimes b)(c\otimes d)=(b,c)a\otimes d,\qquad
 (a\otimes b)^*=b\otimes a,\qquad [a,b]=a\otimes b-b\otimes a.
\]
The action is \((a\otimes b)t=(b,t)a\).  A formal reflection
\(\widehat s_\delta=1+\delta\otimes\delta\) is a self-adjoint
involution.  Every word \(h\) satisfies \(h^*=h^{-1}\), so
\(h(a\otimes b)h^{-1}=ha\otimes hb\).  Keeping the tensors allows
us to evaluate a word also on vectors outside \(A\), even when
the action on \(A\) has a kernel.

\begin{lemma}\label{orth:translations}
The kernel of the action of the reflection words on \(V\) induces
on \(A\) all maps \(t\mapsto t+f(pt)\) with
\(f\in\operatorname{Hom}_F(V,R_0)\).  For all \(b\in R_0\) and
\(t\in A\) a word of even length has formal value
\begin{equation}\label{orth:U}
 U_b(t)=1+[b,t]-q(t)b\otimes b .
\end{equation}
In particular \(U_b(b')=1+[b,b']\) for \(b'\in R_0\).

Assign a scalar \(t_\delta\in F\) to each root in the family.
Suppose that no linear functional on \(A\) takes all these assigned
values.  All the conclusions hold also for
\begin{equation}\label{orth:augment}
 A'=A\oplus F\epsilon,\qquad
 q'(t+j\epsilon)=q(t),\qquad \delta'=\delta+t_\delta\epsilon .
\end{equation}
Thus \(R_0\) is replaced by \(R_0\oplus F\epsilon\).
\end{lemma}

\begin{proof}
Each reflection fixes \(R\) pointwise and preserves \(q\).
Consequently the image of the kernel on \(A\) is an additive
subgroup of \(\operatorname{Hom}_F(V,R_0)\), stable under
\(\Gamma\).  It is a linear subspace since \(F\) is a prime field.
The module \(V^\vee\) is simple with endomorphism ring \(F\).
Every submodule of a direct sum of copies of \(V^\vee\) is a sum
of simple submodules, and each inclusion of a copy is given by
a column of scalars.  The image thus equals
\(\operatorname{Hom}_F(V,L)\) for a subspace \(L\subset R_0\).

Suppose \(L\ne R_0\), and choose a nonzero functional on \(R_0\)
annihilating \(L\).  For odd \(\ell\), quotienting \(A\) by the
kernel of this functional in \(R\) gives an extension of \(V\) by
a trivial line.  Since the translations have image in \(L\),
the action on this extension factors through \(\Gamma\).
It splits since \(V^\vee\simeq V\) and \(H^1(\Gamma,V)=0\).
This gives an invariant linear functional on \(A\) extending the
chosen one.  Such a functional vanishes on every root because
\((s_\delta-1)A=F\delta\), a contradiction.

For \(\ell=2\), extend the chosen functional to a linear functional
\(\tau\) on \(A\).  Enlarge the family of roots by the images of
its members under all reflection words.  This preserves both the
group and the projected root set \(\mathcal D\).  If roots
\(\delta,\eta\) have the same projection \(d\), the product
\(s_\delta s_\eta\) acts by
\(t\mapsto t+(pt,d)(\delta+\eta)\).  Thus
\(\delta+\eta\in L\) and \(\tau(\delta)\) depends only on \(d\).
The resulting function \(f\) on \(\mathcal D\) satisfies
\(f(d+e)=f(d)+f(e)\) when \((d,e)=1\), by reflection of one
root in the other.  Choose any quadratic refinement \(q_*\) of
the pairing on \(V\).  By Proposition~\ref{res:binary},
\[
 f(d)=\nu(d)+j(1+q_*(d)),\qquad \nu\in V^\vee,\quad j\in F.
\]
The linear functional \(\nu p+j(q-q_*p)\) therefore agrees with
\(\tau\) on the roots and vanishes on \(R_0\).  This contradicts
the choice of \(\tau\).  This argument only uses transitivity
after projection to \(V\).

Now fix \(b\in R_0\).  As \(p\delta\ne0\), a translation just
constructed carries \(\delta\) to \(\delta+b\).  Conjugating the
formal reflection and multiplying gives
\[
 \widehat s_\delta\widehat s_{\delta+b}
       =1+[b,\delta]+b\otimes b=U_b(\delta).
\]
This word has even length.  Direct multiplication gives
\[
 [b,t][b,u]=-(t,u)b\otimes b,\qquad U_b(t)U_b(u)=U_b(t+u).
\]
The roots span \(A\) additively, which proves \eqref{orth:U}
for all \(t\).

Finally the marked roots in \eqref{orth:augment} span \(A'\).
Otherwise their span would be the graph of a linear functional
on \(A\).  Their projections to \(V\) are unchanged, so the same
argument applies.  In particular the enlargement by conjugates
in characteristic two can be made after assigning the labels.
\end{proof}

\begin{lemma}\label{orth:labels}
Let a group act by isometries on a symmetric \(F\)-space \(M\).
Suppose \(\iota_A:A\to M\) preserves the bilinear pairing and
chosen group elements \(\sigma_\delta\) act as reflections in
\(\iota_A\delta\).  Let \(w\) be a \(1\)-cocycle satisfying
\[
 w(\sigma_\delta)=t_\delta\iota_A\delta
\]
with labels that do not come from a linear functional on \(A\).
For any
\(b\in R_0\) and \(j\in F\), there is a word \(h\) of even length
whose formal value on \(A\) is \(1\), whose action on \(M\) is
trivial, and for which \(w(h)=j\iota_A b\).  Every word with
formal value \(1\) on \(A'\) acts trivially on \(M\) and has
cocycle value zero.
\end{lemma}

\begin{proof}
Adjoin to \(M\) an orthogonal hyperbolic plane with isotropic basis
\(\epsilon,f\) and \((\epsilon,f)=1\).  Send \(A'\) into this sum
by \(\iota_A\) on \(A\) and by \(\epsilon\mapsto\epsilon\).
Preservation of the pairing makes evaluation of formal tensors
multiplicative, even when \(\iota_A\) has a kernel.  The reflection
in \(\iota_A\delta+t_\delta\epsilon\) fixes \(\epsilon\), induces
\(\sigma_\delta\) on \(\epsilon^\perp/F\epsilon\), and sends \(f\)
to \(f+t_\delta\iota_A\delta\) modulo \(F\epsilon\).
The cocycle law shows that for any word \(h\) the \(M\)-component
of the image of \(f\) is \(w(h)\), where the word is evaluated
in the chosen group elements.  Take the word with value
\(U_b(j\epsilon)=1+j[b,\epsilon]\).  Projection to the old tensor
algebra gives \(1\), and evaluation on \(f\) adds \(j\iota_A b\).
The last assertion follows from the same evaluation.
\end{proof}

\subsection{Congruences at every prime}

Let \(O=\mathbb Z_\ell\).  Let \(K\) be a finitely generated
\(O\)-module with a symmetric \(O\)-valued pairing, generated by
roots \(\delta\) of square \(-2\).  It may have torsion.  Every
square belongs to \(2O\), and on \(A=K/\ell K\) we put
\[
 q(\bar t)=(t,t)/2\bmod\ell .
\]
Replacing \(t\) by \(t+\ell u\) changes the half square by
\(\ell(t,u)+\ell^2(u,u)/2\), so \(q\) is well defined.  Use the
hypotheses on \(A\) and its roots from the beginning of this
section.  In the integral algebra \(\mathcal I=K\otimes_O K\)
we use the same multiplication, involution and formal reflections
as over \(F\).  We have \(\mathcal I/\ell\mathcal I=\mathcal I_A\).

\begin{proposition}\label{orth:layers}
Suppose \(r\in K\) satisfies
\begin{equation}\label{orth:deep}
 b=\bar r\in R,\qquad (r,r)\in 2\ell^2 O .
\end{equation}
For \(t\in A\) and \(n\ge1\), some word of even length has value
\begin{equation}\label{orth:layer}
 1+\ell^n[b,t]\pmod{\ell^{n+1}\mathcal I},
\end{equation}
where the bracket may use arbitrary integral lifts.
In the presence of the labels in \eqref{orth:augment}, the word
can simultaneously have formal value \(1\) on \(A'\).
\end{proposition}

\begin{proof}
We have \(b\in R_0\).  For each root \(\delta\), use
Lemma~\ref{orth:translations} to choose a word \(u\) carrying
\(\bar\delta\) to \(\bar\delta+b\).  With labels, choose it on
\(A'\) to translate the marked root by \(b\).  Evaluate \(u\)
integrally, put \(\eta=u\delta\) and \(d=\eta-\delta\), and use
\(u\widehat s_\delta u^{-1}=\widehat s_\eta\).
Writing \(d=r+\ell v\), we obtain
\[
 (d,d)=(r,r)+2\ell(r,v)+\ell^2(v,v)\in2\ell^2O,\qquad
 (\delta,d)=-(d,d)/2\in\ell^2O.
\]
The last equality uses \((\eta,\eta)=(\delta,\delta)\).

Set \(1+X=\widehat s_\delta\widehat s_\eta\).
Expansion gives
\[
 X=[d,\delta]+d\otimes d+(\delta,d)\delta\otimes\eta .
\]
Consequently, modulo \(\ell^2\mathcal I\),
\[
 X\equiv[d,\delta]+d\otimes d,\qquad
 X^2\equiv 2d\otimes d,\qquad X^3\equiv0 .
\]
The binomial formula now gives
\[
 (1+X)^\ell\equiv
 1+\ell[d,\delta]+
 \left(\ell+2\binom{\ell}{2}\right)d\otimes d
 \equiv 1+\ell[d,\delta]\pmod{\ell^2\mathcal I}.
\]
This computation includes \(\ell=2,3\).  In the marked algebra
the product before powering is \(U_b(\bar\delta+t_\delta\epsilon)\),
whose \(\ell\)-th power is \(1\).  Multiplication of words adds
the first order terms, so spanning by the roots gives
\eqref{orth:layer} for \(n=1\).

Given \eqref{orth:layer}, write the word as \(1+\ell^n Y\) with
\(Y=[r,\widetilde t]+\ell Z\), where \(\widetilde t\) lifts \(t\).
This choice follows directly from the congruence.  The
\(\ell\)-th power is \(1+\ell^{n+1}Y\) modulo
\(\ell^{n+2}\mathcal I\), with one possible extra term \(4Y^2\)
when \(n=1\) and \(\ell=2\).  In that case
\(Y^2\bmod2=[b,t]^2=-(t,t)b\otimes b=0\) because the polar form
is alternating.  The marked value stays \(1\) throughout.  No
step requires cancellation of \(\ell\) in \(\mathcal I\).
\end{proof}

\begin{corollary}\label{orth:infinite}
If \(b\) in \eqref{orth:deep} has nonzero image in
\((K/K_{\mathrm{tors}})/\ell(K/K_{\mathrm{tors}})\), the group
generated by the reflections on \(K\otimes_O\mathbb Q_\ell\) is
infinite.
\end{corollary}

\begin{proof}
Choose \(t,u\in A\) with \((t,u)=1\).
On a lift of \(u\) the displacement in \eqref{orth:layer} is
\(\ell^n r\) modulo \(\ell^{n+1}K\).  Its image in the free
quotient thus has valuation exactly \(n\), for every \(n\ge1\).
\end{proof}

%% file: fixed-vectors.tex
\section{Fixed vectors in prescribed cosets}\label{orth:fixed}

Keep the integral hypotheses of Section~\ref{orth:words}, including
\eqref{orth:deep}.  Let \(T\) be a finitely generated \(O\)-module
containing \(K\).  Allow a symmetric \(\mathbb Q_\ell\)-valued
pairing extending the form on \(K\), with \((T,K)\subset O\).
Write
\[
 W=K\otimes_O\mathbb Q_\ell,\qquad
 T_{\mathbb Q}=T\otimes_O\mathbb Q_\ell .
\]
Assume \(W\) is nondegenerate and put \(m=\dim W\).  A compact group \(\Pi\)
acts continuously by isometries on \(T\), preserving \(K\).
A closed subgroup \(\Pi_0\) contains chosen elements
\(\sigma_\delta\) acting on \(T\) by
\(z\mapsto z+(z,\delta)\delta\), one for each root in the
family.  Suppose the image of \(\Pi_0\) on \(W\) contains an open
subgroup of \(\operatorname{SO}(W)\).

\begin{proposition}\label{orth:lift}
Let \(x\in T\) satisfy
\begin{equation}\label{orth:unit}
 gx-x\in K\quad(g\in\Pi),\qquad (x,r)\in O^\times .
\end{equation}
For every \(\phi\in\Pi\) there is an open neighbourhood of a point
of \(\Pi_0\phi\) in \(\Pi\) such that every \(g\) in the neighbourhood
fixes some \(x_g\in x+\ell K\).  Thus the invariant class of \(x\)
in \(T/K\), possibly torsion, has a fixed integral lift there.
The neighbourhood may be required to have the image of \(\phi\)
in any prescribed finite continuous quotient killing \(\Pi_0\).
\end{proposition}

\begin{proposition}\label{orth:detect}
Under the hypotheses of Proposition~\ref{orth:lift}, suppose that
the pairing on \(T\) is integral.  Let \(M\) be a finite dimensional
symmetric \(F\)-space with continuous isometric \(\Pi\)-action,
and let \(\iota:T/\ell T\to M\) be equivariant and preserve the
pairing.  Write \(\iota z\) for the image of \(z\in T\) and
\(\iota_A\) for the composite \(A\to T/\ell T\to M\).
Suppose the chosen elements act on \(M\) by reflection in
\(\iota\delta\), and a continuous \(1\)-cocycle \(w:\Pi\to M\)
satisfies
\[
 w(\sigma_\delta)=t_\delta\iota\delta .
\]
If no linear functional on \(A\) takes the values \(t_\delta\)
on the corresponding roots, then for any prescribed \(c_0\in F\)
the neighbourhood and the lifts can be chosen to satisfy
\[
                   (w(g),\iota x_g)=c_0 .
\]
\end{proposition}

\begin{proof}[Proof of Propositions \ref{orth:lift} and \ref{orth:detect}]
Every tensor in \(\mathcal I\) acts from \(T\) to \(K\), by the
integrality of \((T,K)\).  A congruence modulo
\(\ell^n\mathcal I\) therefore gives a congruence modulo
\(\ell^n K\) on any vector of \(T\).  This applies to the
rational pairing allowed above and requires no saturation of
\(K\) in \(T\).

The form on \(W\) gives a decomposition
\(T_{\mathbb Q}=W\perp W^\perp\) even if the ambient pairing is
degenerate.  Write the image of \(x\) as \(y+z\) in this
decomposition.  Then \(z\) is fixed by all of \(\Pi\), since
\(gx-x\in K\).  We may replace \(x\) by \(x+\ell u r\) for
\(u\in O\) to arrange \((y,y)\ne0\).  Indeed, the square of the
new projection is a polynomial in \(u\) with nonzero linear term
\(2\ell(x,r)u\).  All the desired congruences are unchanged.
Define \(a\in A^\vee\) and normalize \(r\) by a unit so that
\[
 a(\bar t)=(x,t)\bmod\ell\quad(t\in K),\qquad a(b)=1 .
\]

\smallskip
\noindent\emph{Correction modulo \(\ell K\).}
Start with \(g=\phi\).  If necessary, multiply on the left by
one chosen reflection to arrange
\begin{equation}\label{orth:sign}
 \det(g|W)=(-1)^{m-1}.
\end{equation}
Each subsequent correction by a word of even length preserves
this sign.  For \(d=gx-x\in K\) and \(t=\bar d\in A\), equality
of squares gives \((x,d)+(d,d)/2=0\), hence
\(a(t)+q(t)=0\).  Evaluating \eqref{orth:U} on \(gx\) yields
\[
 (U_b(t)-1)gx\equiv
 (a(t)+(t,t)-q(t))b-t=-t\pmod{\ell K}.
\]
Here \((b,gx)\bmod\ell=a(b)=1\), with the pairing computed using
any lift of \(b\).  We used \((t,t)=2q(t)\), also valid in
characteristic two.  Multiplication on the left by the word for
\(U_b(t)\) now gives \(gx-x\in\ell K\).

For Proposition~\ref{orth:detect}, multiply next by the word
from Lemma~\ref{orth:labels} with value \(U_b(j\epsilon)\) on
\(A'\).  Its old formal value is \(1\) modulo \(\ell\), so the
congruence persists.  It acts trivially on \(M\) and adds
\(j\iota_A b\) to \(w(g)\).  As
\((\iota_A b,\iota x)=1\), we can prescribe
\((w(g),\iota x)=c_0\).

\smallskip
\noindent\emph{Integral correction.}
If \(gx-x=\ell^n v\) with \(v\in K\) and \(n\ge1\), equality
of squares gives
\[
                 (x,v)+\ell^n(v,v)/2=0 .
\]
The cancellation takes place in \(\mathbb Q_\ell\) and the two
terms lie in \(O\).  In particular \(a(\bar v)=0\) since
\((v,v)\in2O\).  Use Proposition~\ref{orth:layers} with
\(t=\bar v\).  On \(gx\) this word adds, modulo \(\ell^{n+1}K\),
\[
           \ell^n\big(a(\bar v)b-a(b)\bar v\big)=-\ell^n\bar v ,
\]
where vectors on the right may be lifted arbitrarily.  Thus the
error goes to \(\ell^{n+1}K\).  When detecting \(w\), take the
word with formal value \(1\) on \(A'\), preserving \(w(g)\)
by Lemma~\ref{orth:labels}.

The conditions at each depth on \(g\in\Pi_0\phi\), including
\eqref{orth:sign} and the prescribed pairing when applicable,
give nested nonempty closed subsets of a compact space.
Their intersection gives \(gx=x\) with all these conditions.

\smallskip
\noindent\emph{An open neighbourhood.}
Choose \(N\ge1\) such that \(\ell^N T\) is torsion free.
Take an open subgroup \(H\) of \(\Pi_0\) acting trivially on
\(T/\ell^N T\) and, in the detection problem, trivially under
the finite affine action \(v\mapsto hv+w(h)\) on \(M\).
The image of \(H\) on \(W\) contains a neighbourhood of the
identity in \(\operatorname{SO}(W)\), since it is closed of
finite index in the image of \(\Pi_0\).

We can multiply \(g\) on the left by an element of \(H\) fixing
\(y\) on \(W\) so as to obtain
\begin{equation}\label{orth:line}
                  \ker\big((g-1)|_W\big)=\mathbb Q_\ell y .
\end{equation}
Indeed, put \(U=y^\perp\cap W\) and let \(k=g|U\).  As
\((y,y)\ne0\) and \(gy=y\), equation~\eqref{orth:sign} gives
\(-k^{-1}\in\operatorname{SO}(U)\).  There are elements \(h\)
arbitrarily close to \(1\) in this group with \(hk-1\)
invertible.  To see this, express \(-k^{-1}\) as an even product
of orthogonal reflections.  Such a factorization follows by
induction on dimension.  For an isometry carrying a vector
\(u\) of nonzero square to \(v\), at least one of \(v-u,v+u\)
has nonzero square.  If the difference has nonzero square,
reflection in it sends \(v\) to \(u\).  Otherwise reflection in
the sum sends \(v\) to \(-u\), followed by reflection in \(u\).
One then works in \(u^\perp\), and the determinant determines
the parity.  In the product, interpolate each normal vector
linearly from a common vector of nonzero square to its indicated
value.  The resulting rational family \(h(t)\) is defined at
\(0,1\) and satisfies \(h(0)=1\), \(h(1)=-k^{-1}\).  Thus
\(\det(h(t)k-1)\) is nonzero for arbitrarily small \(t\).
An empty product already suffices if \(k=-1\).

Extend \(h\) by the identity on \(\mathbb Q_\ell y\) and realize
it by an element of \(H\).  The resulting \(g\) fixes \(x\)
rationally and modulo \(\ell^N T\), hence integrally, because
the error is torsion in \(\ell^N T\).  This proves
\eqref{orth:line} at a point of \(\Pi_0\phi\), with the detection
condition still in force when required.

For \(g'\) close to \(g\) the sign in \eqref{orth:sign} persists.
It forces eigenvalue \(1\) on \(W\), since an orthogonal operator
and its inverse have the same characteristic polynomial.  A
nonvanishing minor of size \(m-1\) in \eqref{orth:line} then gives
a fixed line varying continuously with \(g'\).  Solving with
this minor gives a vector \(y'\) on that line tending to \(y\).
For \(g'\) sufficiently close, \(y'-y\) lifts to some
\(u'\in\ell^N K\), since the image of \(\ell^N K\) is a lattice
in \(W\).  The vector \(x_{g'}=x+u'\) is fixed rationally.
Restricting to \(g'\) with the same action as \(g\) on
\(T/\ell^N T\) makes it fixed integrally as above.  We may also
require \(w(g')=w(g)\), when relevant, and impose the specified
finite quotient condition.  This proves both propositions.
\end{proof}

\subsection{A prescribed integral cocycle}

\begin{corollary}\label{orth:twist}
Keep the group and module hypotheses at the beginning of this
section, and let \(D=T/K\).  Let \(c:\Pi\to T\) be a continuous
\(1\)-cocycle.  Suppose there exist \(v\in T_{\mathbb Q}\) and
\(\lambda\in D\) such that
\begin{equation}\label{orth:twistdata}
 c(g)_{\mathbb Q}=gv-v,\qquad
 c(g)\bmod K=g\lambda-\lambda,\qquad
 c(\sigma_\delta)\in O\delta
\end{equation}
for all \(g\in\Pi\) and all the chosen elements.
Take a lift \(z_0\in T\) of \(\lambda\) and assume
\((z_0-v,r)\in O^\times\).
For any \(\phi\in\Pi\) there is an open neighbourhood of a point
of \(\Pi_0\phi\) such that for every \(g\) in it there exists
\[
          z\in z_0+\ell K,\qquad gz-z=c(g).
\]
The same finite quotient conditions as in
Proposition~\ref{orth:lift} may be imposed.
\end{corollary}

\begin{proof}
The first and last conditions of \eqref{orth:twistdata} give
\(c(\sigma_\delta)=(v,\delta)\delta\) in \(T\), since
\((\delta,\delta)=-2\) makes the root line free and its integral
coefficient unique.  In particular \((v,K)\subset O\).  The unit
condition is independent of the lift of \(\lambda\), as
\(\bar r\in R\).

Set \(T'=T\oplus Oe\) and \(ge=e-c(g)\).  This is an action by
the cocycle law, and the map
\[
            T'\longrightarrow T_{\mathbb Q},\qquad
                  t+u e\longmapsto t-u v
\]
is equivariant.  The pullback pairing on \(T'\) pairs \(K\)
integrally with \(T'\).  Each \(\sigma_\delta\) acts on \(T'\)
by the required reflection formula, including on \(e\), by the
integral equality above.  The vector \(x=z_0+e\) satisfies
\eqref{orth:unit} by the condition in \(D\) and the unit
hypothesis.  Applying Proposition~\ref{orth:lift} to \(T'\)
gives a fixed vector \(z+e\) with \(z\in z_0+\ell K\), as desired.
\end{proof}

%% file: pencils.tex
\section{Surface pencils with integral coefficients}\label{sec:pencils}

We collect the geometric facts needed to apply the reflection
calculations. We will also use them for a character of a cyclic
cover. At a prime dividing the degree of the cover the character
space cannot in general be cut out by an integral idempotent.

\subsection{The geometric setting}

Let $P$ be a smooth projective geometrically integral threefold.
For now work over $\bar k$. Write $\Lambda$ for $O$ or, when
$\ell$ is odd, $\Z_\ell[\zeta_\ell]$ for a primitive $\ell$th root
of unity. Let $\varpi$ denote $\ell$ in the first case and
$\zeta_\ell-\zeta_\ell^{-1}$ in the second. Use the identity
involution on $O$ and complex conjugation on the cyclotomic ring.
Let $\mathcal E$ be a rank one $\Lambda$-system given by a character
of order dividing $\ell$. Its reduction is constant. We use the
form $h(v,w)=\bar v w$ in a character basis. When $\ell=2$ this
includes the sign system, with a generator of norm one.

Choose a sufficiently positive very ample line bundle $H$ on $P$.
In the projective space $\mathcal B=|H|$ let $\mathcal U$ denote the
open subset of smooth members. We may require separation of jets on
subschemes of bounded length, in particular second jets at a point
and first jets at two distinct points. These conditions hold for
all sufficiently high powers of a fixed very ample bundle, also
after tensoring with a globally generated bundle. This follows by
applying Serre vanishing to the universal ideal over each of the
finitely many Hilbert schemes of points involved.
A general line gives a Lefschetz pencil
\[
      P\xleftarrow{\ \sigma\ } W \xrightarrow{\ f\ } \bP^1 ,
          \qquad j:U\hookrightarrow\bP^1
\]
with smooth connected base curve $C$ and smooth locus $U$ in the
parameter line. Indeed the incidence of a section singular at a
marked point is a projective bundle over $P$. Its general member has
a single ordinary quadratic singularity, by the jet conditions.
The locus of sections with a worse singularity or two singularities
has codimension at least two in $\mathcal B$. The quadratic term
is required to define a smooth projective conic, a nonempty open
condition also in characteristic two. Bertini gives the assertion
about $C$. Thus $W$ is the blowup in $C$, its exceptional divisor
is $C\times\bP^1$, and $W$ is regular even at the critical points.
This description allows an inseparable map from the incidence to
the reduced discriminant.

Take a smooth geometric member $i:S\to P$. For the character system
and its pullbacks put
\begin{equation}\label{geom:modules}
 \begin{gathered}
 T=H^2(S,\mathcal E(1)),\qquad D=H^4(P,\mathcal E(2)),\qquad
 K=\ker(i_*:T\longrightarrow D),\\
 M=H^2(S,F(1)),\qquad N=i^*H^2(P,F(1)),\qquad
 A=K/\varpi K,\quad R=\rad A,\quad V=A/R .
 \end{gathered}
\end{equation}
Here $T$ has the form obtained by cup product and trace, linear
in the second variable. Its reduction gives the form on $A$
and the natural map $\iota:A\to M$ respects it. For each
$a\ge1$ use a subscript $a$ on $\mathcal E$ to denote reduction
modulo $\varpi^a$. We use the entire group with finite coefficients
at each level. In particular $\iota$ may have a kernel.

\begin{proposition}\label{geom:roots}
The map $i_*$ in \eqref{geom:modules} is onto. The form on $K$ becomes
nondegenerate over the fraction field of $\Lambda$. There are integral
vanishing roots $\delta\in K$, one for each nodal member and choice
of path and local basis of norm one, with
\begin{equation}\label{geom:reflection}
 h(\delta,\delta)=-2,\qquad
 s_\delta t=t+\delta h(\delta,t),\qquad
 K=\sum_\delta\Lambda\delta,\qquad \iota(A)=N^\perp .
\end{equation}
Here $s_\delta$ is the action of any element of the corresponding
inertia group with nontrivial quadratic character. Inertia acts
through this character. At each finite level $a$, suppressing twists,
\begin{equation}\label{geom:direct}
 R^1 f_*\mathcal E_a=H^1(P,\mathcal E_a)_{\bP^1},\quad
 R^2 f_*\mathcal E_a=j_*j^* R^2 f_*\mathcal E_a,\quad
 R^3 f_*\mathcal E_a\hookrightarrow j_*j^*R^3 f_*\mathcal E_a ,
\end{equation}
where $j$ denotes the open immersion.
The same statements on direct images hold for the dual systems.
\end{proposition}

\begin{proof}
Weak Lefschetz and duality give surjectivity of $i_*$ at every
finite level. Passing to inverse limits of finite groups preserves
it. Over the fraction field the pairing between the character and
its inverse is perfect, and cup product with $H$ is an isomorphism
in complementary degrees two and four. Indeed one can apply hard
Lefschetz on the finite \'etale cover trivializing $\mathcal E$ and
then take character summands \cite[Th\'eor\`eme 4.1.1]{WeilII}.
Thus the ambient summand in degree two is nondegenerate, with
orthogonal complement $K$ after extension of scalars.

We spell out the local argument at a node $x$. The ordinary
quadratic calculation gives a rank one module of vanishing cycles,
concentrated in degree two. The local class with support has square
$-2$ and the variation at a nontrivial inertia element is the
rank one operator of the Picard--Lefschetz formula
\cite[Exp.~XV, 2.2.5(C)--(D), 3.1.2, 3.2.1 and 3.4]{SGA7},
\cite[\S6]{Sanya}. These are local assertions before mapping to
the cohomology of the proper fibre. The system is constant on the
strict localization at $x$. Tensoring the local class and the local
variation by its stalk therefore gives the same calculation with
$\mathcal E_a$. To see the coefficient in the global formula, the
map from smooth cohomology to the local vanishing module is adjoint
to the map from the local class with support for the dual system.
This follows from the local trace pairing in the variation formula.
A choice of basis of norm one in the character fibre and the dual basis
gives the root and the functional $h(\delta,-)$, respectively.
The composite is $s_\delta-1$ as in \eqref{geom:reflection}. The
local generators can be chosen compatibly with coefficient change.
The integral root is obtained by taking their images in the inverse
limit. Its pairing with any class coming from $P$ is zero by
specialization, hence its Gysin image vanishes by finite level
duality with the dual system. In characteristic two the inertia
character can be wild. It is nontrivial here because the total
space is regular at the node. In the local quadratic equation the
constant term is a uniformizer and the separable quadratic
extension giving the sign is ramified
\cite[Exp.~XV, Th\'eor\`eme 3.4]{SGA7}.

Each root is primitive in the torsion free quotient of $T$.
For odd $\ell$ this follows from its unit norm. For $\ell=2$ a
multiple of two in that quotient has square divisible by four.
Consequently the root has order $\ell^a$ in the group with
coefficients $O/\ell^a$ when $\Lambda=O$, by the injection of
$T/\ell^a T$ into that group. In the cyclotomic case it spans a
free direct summand by the unit norm. In either case the local
evaluation map onto the vanishing module is surjective by perfect
duality. Here $\Lambda/\varpi^a$ is a finite principal ideal ring
with a perfect character pairing: a character nontrivial on its
socle identifies it with its additive dual. This also proves the
assertions about perfect pairings with finite coefficients.
The specialization sequence now gives \eqref{geom:direct}.
In degree two the image is the orthogonal complement of the dual
root, precisely the inertia invariants. In degree three there is
no additional class supported at the singular parameter.

It remains to verify generation, including torsion. For finite
dual coefficients the common annihilator of the roots in degree
two on $S$ equals the space of sections of the second direct
image on $\bP^1$. Indeed geometric inertia groups with all choices
of paths generate the geometric fundamental group of $U$, since
$\bP^1$ has trivial geometric fundamental group. All these sections
lift to $H^2(W,\mathcal E_a^\vee)$, with twists understood.
In the Leray spectral sequence the only possible obstruction is
$d_2^{0,2}$ with target $H^2(\bP^1,R^1f_*\mathcal E_a^\vee)$.
Its target survives intact. The corresponding products
$f^*[\mathrm{pt}]\cup\sigma^*u$, for $u\in H^1(P,\mathcal E_a^\vee)$,
restrict to the products of the point class with $u|_C$ on
$C\times\bP^1$, and $H^1(P,\mathcal E_a^\vee)\to
H^1(C,\mathcal E_a^\vee)$ is injective by two applications of weak
Lefschetz. Hence the differential vanishes.

The blowup formula in degree two adds only the classes from
$H^0(C,\mathcal E_a^\vee)(-1)$. These sections extend from $P$,
and on $S$ the base curve is a divisor of class $H|_S$.
Thus the annihilator is exactly the ambient restriction image.
Finite duality identifies the span of the roots with the kernel
of Gysin at every level, as in the constant coefficient calculation
of \cite[Proposition 4.3.3]{WeilII}. The integral span is a closed
submodule of $T$. Each element of $K$ lies in its image at every
finite level, hence belongs to it. At the first level we obtain
$\iota(A)=N^\perp$.
\end{proof}

%% file: full-pencil.tex
\subsection{Restriction to a general line}

\begin{lemma}\label{tw:full}
Let $\mathcal U$ be a nonempty open in a projective space $\mathcal B$
of positive dimension over an algebraically closed field. For a finite
list of continuous representations of $\pi_1(\mathcal U)$ on finitely
generated $\mathbb Z_\ell$-modules, the joint image on
$\pi_1(D\cap\mathcal U)$ is the full joint image for every line $D$ in
some nonempty open of the Grassmannian. This holds for every prime
$\ell$.
\end{lemma}

\begin{proof}
Let $\Gamma$ be the compact image on the direct sum $M$, and let
$N_n$ be the kernel of its action on $M/\ell^nM$. Choose $n\ge2$
with $\ell^n M_{\mathrm{tors}}=0$. In a decomposition into free and
torsion parts, elements of $N_n$ fix the torsion and have zero component
from the free part to the torsion. On the free part of rank $r$ they
lie in $1+\ell^n\operatorname{Mat}_r(\mathbb Z_\ell)$. The leading
matrices identify $N_n/N_{n+1}$ with a subspace of
$\operatorname{Mat}_r(\mathbb F_\ell)$. Taking $\ell$th powers carries
each leading matrix to the same matrix one level higher. The subspaces
therefore stabilize, say from $n_0$ on. A closed subgroup surjecting
onto $\Gamma/N_{n_0+1}$ realizes every leading matrix in $N_{n_0}$,
hence in all subsequent layers by taking powers. Successive corrections
and closedness give the whole group.

Let $W\to\mathcal U$ be the connected finite \'etale Galois cover
of this finite quotient. Write $G$ for the Grassmannian and $Z$ for
the incidence of $(w,D)$ with the image of $w$ on $D$. The map
$Z\to G$ is smooth of relative dimension one, by the description
as a finite \'etale cover of an open in the universal line.
In $Z\times_G Z$ the locus of pairs with distinct images in
$\mathcal B$ is an open of $W\times W$, since two distinct points
determine a line. It is irreducible, as $W$ is smooth and connected.
The complement is finite over $Z$ and so has smaller dimension than
every component of the fibre product. Thus $Z\times_G Z$ is irreducible.

If the geometric generic fibre of $Z$ were disconnected, pairs on
the same component and pairs on different components would give
two nonempty Galois stable open and closed subsets of its square.
They descend to the generic fibre, contradicting irreducibility.
Here one can first pass to a separable closure, since purely inseparable
extensions preserve the underlying topology. Smoothness now gives
geometric irreducibility of the generic fibre, hence of the fibres on
a nonempty open by \cite[Tag 0559]{Stacks}. On this open the restricted
cover is connected, which gives the required finite quotient.
\end{proof}

%% file: orbits.tex
\subsection{Transport of the integral vanishing line}

\begin{lemma}\label{geom:orbit}
For a general pencil the geometric monodromy on $T$ is transitive
on its vanishing lines. The lines obtained by smoothing a generic
marked node of the universal family also belong to this orbit.
Here the lines are free cyclic submodules of $T$ itself.
\end{lemma}
\begin{proof}
For constant coefficients the conjugacy of vanishing cycles is
the theorem of Orgogozo and Gabber
\cite[\S11]{tw:Orgogozo}, \cite[Theorem 5.2]{Illusie}.
We give the comparison for our local systems.

Let $\mathscr S\to\mathcal B$ be the universal section.
The reduced discriminant $\Delta$ is irreducible by the incidence
description above. For a geometric point $s$ of the locus of members
with one ordinary quadratic point, put
\[
    B_{(s)}=\Spec\mathcal O_{\mathcal B,s}^{\mathrm{sh}},
       \qquad U_s=B_{(s)}\times_{\mathcal B}\mathcal U ,
\]
using strict localization at the specified geometric point.
The regular local base is integral, so $U_s$ is connected.
For every finite coefficient level the classes on $\mathscr S_s$
with dual coefficients lift uniquely to classes on
$\mathscr S_{B_{(s)}}$ by proper base change \cite[Tag 095S]{Stacks}.
They give sections of the smooth second direct image on $U_s$.
Their common annihilator under the geometric surface pairing
is a locally constant subsheaf: it is a kernel between finite
locally constant sheaves. On any trait through $s$ with smooth
generic fibre and regular total space at the node, it is the
vanishing line by the specialization calculation in
Proposition~\ref{geom:roots}. Every such $s$ admits this test,
by adding to the section a parameter times a smooth member
nonvanishing at the node. Thus the annihilator is free of rank one
and is a direct summand at each level.

Take a geometric generic point $v$ of $\Delta$ specializing to $s$.
Pullback from $B_{(s)}$ to $B_{(v)}$ takes the lifted classes into
the corresponding set of classes at $v$. The annihilator at $v$ is
therefore contained in the pullback of the one at $s$. The two are
equal by their finite orders. This compares all the lines, including
the line obtained on a trait over the function field of the marked
incidence, after extension to an algebraically closed residue field.
The same specializations and paths work at every level. Passing to
the limit gives conjugacy under $\pi_1(\mathcal U)$, and
Lemma~\ref{tw:full} gives the assertion on a general line.
\end{proof}

The restriction to the smooth part of the pencil of the geometric
system in degree two is generated, in the sense of monodromy, by
the inertia actions in \eqref{geom:reflection}. More precisely we
use all paths and all elements of each inertia group with nontrivial
quadratic character. Those with trivial character are products of two
such elements. Including these choices matters when applying a
cocycle to the elements themselves.
Since the image of $A$ is $N^\perp$, we have
\begin{equation}\label{geom:dim}
 V\simeq N^\perp/(N^\perp\cap N),\qquad
 \dim_F V=\chi(S)-2+2b_1(P,F)-b_2(P,F)-\dim_F\rad N .
\end{equation}
Indeed the kernel of $A\to M$ lies in $R$ and $M$ is perfect.
We use weak Lefschetz in degree one and Poincar\'e duality on $S$.
The Euler characteristic with finite coefficients agrees with the
rational one by the coefficient sequence. As the degree of the
polarization grows, $\chi(S)$ has positive cubic leading term by
adjunction. Once $\dim V>0$, every root projects nontrivially to
$V$ by conjugacy and spanning.

%% file: edges.tex
\section{Two uses of the Leray filtration}\label{sec:edges}

We return to the finite field. We write $P$ for the threefold over
$k$, $H$ also for its Chern class, and use \eqref{geom:modules} with
$\bar P$ in place of $P$. An arithmetic system $\cL$ will restrict
to $\mathcal E$ on $\bar P$. It is either a rank one $O$-system as
above or one of the two trace kernels in \eqref{tw:coeff}. In the
latter case the arithmetic action on $\Lambda$ may conjugate
coefficients. The ideals $(\varpi^a)$ are preserved. The residual
line $\mathcal F=\cL/\varpi$ is self-dual over $F$, possibly with
a sign action by Frobenius. Write $M=H^2(S,\mathcal F(1))$ with this
action. Put $\Pi=\pi_1(U)$ and $\Pi_0=\pi_1(U_{\bar k})$.

We first seek a section on which a given torsion class becomes zero.
We then explain how to detect a class that annihilates Gysin images.
The first problem uses an integral cocycle, the second a finite one.

\subsection{An integral cocycle}

\begin{lemma}\label{geom:edge}
Suppose $\beta\in H^3(P,\cL(1))$ is torsion and $H\cup\beta=0$
in $H^5(P,\cL(2))$. There are a continuous cocycle $c:\Pi\to T$, a vector $v$ in $T$
tensored with the fraction field of $\Lambda$, and $\lambda\in D$
such that
\begin{equation}\label{geom:edge-data}
 c(g)_{\Q_\ell}=gv-v,\qquad
 i_*c(g)=g\lambda-\lambda,\qquad
 c(\sigma_\delta)\in\Lambda\delta
\end{equation}
for every $g\in\Pi$ and every chosen inertia element
$\sigma_\delta$. The cocycle vanishes on the kernel of the
local quadratic character in each inertia group.
If $u\in U(k_r)$ and its arithmetic Frobenius $g$ satisfies
$c(g)=gz-z$ for some $z\in T$, then $\beta$ restricts to zero in
$H^3(S_u,\cL(1))$ over $k_r$.
\end{lemma}

\begin{proof}
At each finite level the map
\[
 H^3(S,\mathcal E_a(1))\longrightarrow
 H^5(\bar P,\mathcal E_a(2))
\]
is an isomorphism, dual to weak Lefschetz in degree one.
The projection formula shows that $\beta$ vanishes on each smooth
geometric fibre. By \eqref{geom:direct} its pullback to $W$ thus
lies in the first Leray filtration. The graded piece in bidegree
$(1,2)$ embeds into $H^1(\bP^1,R^2f_*\cL_a(1))$, since there is
no incoming differential. Restriction from this group to the
smooth open is injective by \eqref{geom:direct} and the low degree
sequence for the open immersion. Its image there restricts to zero
in the first cohomology of each geometric inertia group. A class
on the open in degree one with locally constant finite coefficients
is represented by a continuous fundamental group cocycle. On inertia
this cocycle is thus a coboundary, giving the last condition in
\eqref{geom:edge-data} modulo $\varpi^a$ by the reflection formula.

The classes are compatible as $a$ varies. For a given class there
are only finitely many cocycle representatives, since two differ
by a coboundary with values in a finite module. Taking an inverse
limit of these nonempty finite sets gives the desired $T$-valued
cocycle. This uses the entire second cohomology at each level,
whose inverse limit is $T$. The root lines are free direct summands
at these levels, with compatible generators. Thus the integral
inertia condition holds. An integer killing $\beta$ makes every
level of the cocycle a coboundary. Taking the inverse limit of the
finite sets of solutions and dividing in the rational vector space
gives $v$.

On restricting further to the complement of a rational point of
$\bP^1$, the parameter line bundle $\mathcal O(1)$ becomes trivial.
We use this smaller open only to check the Gysin identity.
Its fundamental group surjects onto that of the original open. The embedding of the smooth family in $P\times U$
has relative divisor class $H$ there. Relative Gysin sends the
pullback of $\beta$ to $H\cup\beta=0$. Compatibility of the Leray
filtration with this map, obtained from the relative purity
morphism over $U$, shows that $i_*c$ is a coboundary at every
finite level. Again take the inverse limit of the finite solution
sets to obtain $\lambda$. Finally, restriction to $u$ evaluates
the cocycle on $g$. The assumed equality kills its first graded
piece at every level. The geometric restriction already vanishes,
and a finite field has cohomological dimension one at $\ell$.
Passage to the limit proves the assertion.
\end{proof}

\subsection{Pairing with the restriction of a finite class}

Use the inclusion of coefficient systems
\[
 \mathcal F^\vee\lhook\joinrel\longrightarrow\cL^\vee\otimes J,
 \qquad \varphi\longmapsto
       \big(t\mapsto \varphi(t\bmod\varpi)/\ell\bmod O\big).
\]
Here and below $a/\ell\bmod O$ for $a\in F$ is independent of
the lift. Identify $\mathcal F^\vee$ with $\mathcal F$ by the
residual pairing.

\begin{lemma}\label{geom:pairing}
Let $\widetilde\alpha\in H^3(P,\mathcal F^\vee(1))$ restrict to
zero on the smooth geometric fibres, and denote its image with
$\cL^\vee\otimes J(1)$ coefficients by $\alpha$.
The first Leray class of its pullback is represented on $U$ by
a cocycle $w:\Pi\to M$ satisfying
\[
 w(\sigma_\delta)=t_\delta\iota(\bar\delta),\qquad t_\delta\in F ,
\]
and vanishing on inertia elements with trivial quadratic character.
For $u\in U(k_r)$ with Frobenius $g$, any $z\in T^g$ lifts to an
arithmetic class $z_u\in H^2(S_u,\cL(1))$. Its Gysin image with
trace to $P$ pairs with $\alpha$ by
\begin{equation}\label{geom:localpair}
 \left\langle\alpha,(i_u)_* z_u\right\rangle
       = (w(g),\bar z)_M/\ell\bmod O ,
\end{equation}
where $\bar z$ is the image in $M$.
\end{lemma}
\begin{proof}
The finite level argument of Lemma~\ref{geom:edge} gives $w$ and
its inertia property. Hochschild--Serre for the surface gives the
asserted lift. The restriction of $\widetilde\alpha$ belongs to
filtration one on that surface and its class there is represented
by $w(g)$ in the coinvariants. Only the geometric image of $z_u$
contributes to the cup product. Changing $w(g)$ by $(g-1)M$ has
no effect since $\bar z$ is fixed. Apply the projection formula
and corestriction on $H^1(k_r,J)$ as in \eqref{eq:dual}.
\end{proof}

\begin{lemma}\label{geom:linear}
In Lemma~\ref{geom:pairing}, if $t_\delta=\nu(\bar\delta)$
for a single $F$-linear form $\nu:A\to F$ on all chosen roots,
then $\alpha|_{\bar P}=0$.
\end{lemma}
\begin{proof}
Extend $t\mapsto\nu(t\bmod\varpi K)/\ell$ from $K$ to an
$O$-linear functional $T\to J$. This is possible by divisibility,
and the extension is continuous because $T$ is finitely generated.
By geometric duality it is a class
$u_0\in H^2(S,\cL^\vee\otimes J(1))$. For a chosen inertia
element its coboundary evaluated on $t\in T$ is
\[
 ((\sigma_\delta-1)u_0)(t)
   =u_0\big(\delta h(\delta,t)\big)
   = t_\delta\big(h(\delta,t)\bmod\varpi\big)/\ell\bmod O .
\]
The first equality uses the fact that the reflection is its own
inverse. Only the restriction of the functional to $K$ occurs here.
This is exactly the image of $w(\sigma_\delta)$, so subtraction
kills the cocycle on all geometric inertia groups and hence on
$\Pi_0$. The extension of the functional to $T$ may have order
greater than $\ell$.

The equality of degree two direct images in \eqref{geom:direct}
also holds with the discrete dual coefficients, by passage to
the filtered colimit. Invariants of the local inertia action
commute with that colimit since the action factors through a
group of order two. The geometric first Leray piece on the
whole line therefore vanishes by restriction to the open.
The only remaining filtration term is represented by
\[
   f^*[\mathrm{pt}]\cup\sigma^*u,\qquad
   u\in H^1(\bar P,\cL^\vee\otimes J).
\]
This follows from the first equality of \eqref{geom:direct} and
the cohomology of the geometric projective line. Restrict to the
exceptional divisor $C\times\bP^1$. The pullback of $\alpha$
factors there through the geometric curve $C$, whose third
cohomology is zero. Hence $u|_C=0$ by the projective bundle formula.
Weak Lefschetz gives $u=0$, and the blowup pullback is split by
pushforward.
\end{proof}

%% file: orthogonal-sections.tex
\section{The exceptional line and integral surjectivity}\label{sec:orth}

Let $X/k$ be smooth, projective and geometrically integral.
We treat the constant system $\cL=O$ for any $\ell\ne p$.
We treat at the same time the following system for $\ell=2$:
if $\rho:X'\to X$ is a geometrically connected \'etale double
cover, take
\[
 \cL=\ker(\Tr:\rho_*O\longrightarrow O).
\]
Give a local generator $(1,-1)$ norm one. This defines a perfect
pairing on $\cL$. The restriction of the permutation pairing would
be twice this pairing. We need the sign system for lifting through
double covers.

Fix an integer $M_0\ge1$. In this section an allowed extension has
degree congruent to $1$ modulo $2\ell M_0$. Products of allowed
degrees are allowed. We use the same letter for a coefficient
system and its pullbacks.

\begin{theorem}\label{geom:gysin}
For $d=\dim X\ge2$,
\begin{equation}\label{geom:sum}
 \sum_{u:S\to X} u_*H^2(S,u^*\cL(1))= B_2(X,\cL),
\end{equation}
where $S$ ranges over smooth projective geometrically integral
surfaces over allowed extensions. The pushforward includes trace.
\end{theorem}

\begin{theorem}\label{geom:kill}
Suppose $\dim X=3$, $h_0\in\Pic(X)$ and
$\beta\in H^3(X,\cL(1))_{\Ts}$. Then $h_0\cup\beta=0$ in
$H^5(X,\cL(2))$ if and only if for every $a\ge1$ there are an
allowed extension $k'/k$ and a morphism $u:S\to X_{k'}$ from a
smooth projective geometrically integral surface such that
\begin{equation}\label{geom:kill-eq}
 u_*[S]\equiv h_0|_{k'}\pmod{\ell^a\Pic(X_{k'})},
 \qquad u^*\beta=0\quad\text{in }H^3(S,\cL(1)).
\end{equation}
One can take $S$ to be a very ample section on a blowup of $X_{k'}$
at distinct rational points.
\end{theorem}

\subsection{Choosing the polarization}

We give the details of a numerical adjustment used in both
theorems. In the notation of \eqref{geom:modules}, write $s=\dim_F V$.
Suppose first that a threefold with polarization $H$ is blown up at
one point, with exceptional plane $E$, and $tE$ is subtracted from
the pullback of $H$.

\begin{lemma}\label{geom:point}
Assume that both line bundles are very ample and have smooth
general sections. The Euler characteristic of a smooth section changes by $2t^2-t^3$.
If $\ell\nmid t$, the number $s$ changes by $2t^2-t^3-1$.
If $\ell\mid t$, it changes by $2t^2-t^3-2$.
\end{lemma}
\begin{proof}
Adjunction gives the Euler characteristic as the degree of
$Hc_2-H^2 c_1+H^3$, with Chern classes of the tangent bundle.
On the blowup, $E^3=1$, the first Chern class changes by $-2E$,
and $c_2 E=0$ by the tangent sequence on the plane with normal
bundle $\mathcal O(-1)$. The pushforward of $c_2$ is unchanged,
as a difference would be supported in codimension three. This
gives the first formula. The ambient space $N$ for the residual
system gains an orthogonal line of square $-t$ and the first
Betti number is unchanged. Apply \eqref{geom:dim}.
\end{proof}

\begin{lemma}\label{geom:design}
Let $X$ be a threefold, $H_0$ very ample, $h_0\in\Pic(X)$ and
$N_0\ge1$. After an allowed extension there are a blowup $b:P\to X$
at distinct rational points and a pencil as in
Section~\ref{sec:pencils} with polarization $H$ satisfying the
following conditions.
\begin{enumerate}
\item $b_*H=h_0+\ell^{N_0}nH_0$ for some arbitrarily large $n$.
For odd $\ell$, $s$ is odd, $s\ge11$ and $\ell\nmid s+2$.
For $\ell=2$, $s\ge8$ and $4\mid s$.
\item There are $r\in K$ and an invariant class $[L]\in D^{G_k}$
over the chosen field, with $b_*[L]=0$, such that
\begin{equation}\label{geom:deep}
 r\bmod\ell K\in R,\quad (r,r)\in2\ell^2 O,\qquad
 (r,z_L)\equiv-1\pmod\ell \quad(i_*z_L=[L]).
\end{equation}
The image of geometric monodromy on $K_{\Q_\ell}$ contains
an open subgroup of $\SO(K_{\Q_\ell})$.
\end{enumerate}
\end{lemma}
\begin{proof}
We may choose sufficiently many rational points after an allowed
extension. For the sign system choose them split in the double
cover, by applying Lang--Weil upstairs. Fix the resulting bases
of the coefficient systems over the exceptional planes. First
blow up one point, write $E_0$ for its exceptional plane, and choose
a rational line $L$ on it. We will use
\[
 H=b^*(h_0+\ell^{N_0}nH_0)-t_0E_0-t\sum_{j=1}^{e} E_j,
 \qquad t_0\in2\ell^2\Z_{>0}.
\]
The $E_j$ for $j>0$ are exceptional planes over further points.
Choose the exceptional coefficients sufficiently large and then
$n$ sufficiently large, so that the jet conditions hold for all
the finitely many choices below. For instance the negative
exceptional divisor is relatively ample on a point blowup.
One can reserve a fixed high power of a very ample line bundle
on the blowup, then make the remaining factor globally generated
by taking $n$ large. This can also be seen by prescribing jets
at the finitely many distinct centres. The required pencil opens
have rational points after another allowed extension.

For odd $\ell$ take $t$ even with $t\equiv2\bmod\ell$ and use
$e\in\{0,1,2,3\}$. By Lemma~\ref{geom:point}, each step changes
$s$ by an odd integer congruent to $-1\bmod\ell$. The two odd
possibilities for $s$ differ by $-2\bmod\ell$, so at least one
avoids the forbidden residue. For $\ell=2$ the root lattice is
even by \eqref{geom:reflection}, so $V$ is alternating and $s$ is
even. Take $t\equiv3\bmod4$. Changing $e$ from zero to one
changes $s$ by $2\bmod4$. The size conditions follow from
\eqref{geom:dim} for all sufficiently large $n$.

Use $E_0$ also for the Gysin class with the chosen local
coefficient. The identity $HE_0=-t_0 E_0^2$ gives a specified
integral multiple $HE_0=\ell^2 d_0$ in $D$, since the pullback
of a divisor on $X$ is trivial on $E_0$. Here $E_0^2$ means
cup product of the ordinary exceptional class with the class
carrying the local coefficient. Choose $z\in T$ with $i_*z=d_0$.
Set
\[
                r=i^*E_0-\ell^2z\in K .
\]
The ambient restriction pairs trivially with $K$. Moreover
\[
 (r,r)=-\int_{\bar P} H E_0^2+\ell^4(z,z)
          =t_0+\ell^4(z,z),\qquad
 (r,z_L)\equiv E_0\cdot L=-1\bmod\ell .
\]
In the integral the two coefficient factors are paired. This
proves \eqref{geom:deep} without dividing a cohomology class
of unknown order.

The roots are a single orbit up to sign by Lemma~\ref{geom:orbit}
and their norm. They span $K$, and every projected root is nonzero.
Propositions~\ref{res:odd} and \ref{res:binary} verify the
residual hypotheses of Section~\ref{orth:words} in the two cases.
The last pairing in \eqref{geom:deep} shows that $r$ survives
modulo $\ell$ in the free quotient. Thus
Corollary~\ref{orth:infinite} gives infinite rational image.
Apply the symmetric bilinear form lemma in the proof of
\cite[Th\'eor\`eme 4.4.1, Lemme 4.4.2, pp.~227--228]{WeilII}.
Indeed over an algebraic closure of $\Q_\ell$ the Zariski
closure is generated as an algebraic group by the reflections
in its orbit of a root. This orbit spans, and changing the
sign of the form gives roots of square two. The lemma gives
the full orthogonal group. To see openness, the span over
$\Q_\ell$ of logarithms of the compact image sufficiently close
to the identity is nonzero by infinitude and is stable under
conjugation by the Zariski closure. It is an ideal in the
orthogonal Lie algebra, which is simple since
$\dim K_{\Q_\ell}\ge s\ge8$. Here torsion maps to $R$, giving
the dimension inequality. Taking a basis of logarithms and
multiplying the corresponding one parameter subgroups gives an
open neighbourhood of the identity by the inverse function
theorem. These subgroups for parameters in $\Z_\ell$ lie in the
compact image by continuity of powers.
\end{proof}

\subsection{Making a torsion class vanish}

\begin{proof}[Proof of Theorem~\ref{geom:kill}]
If \eqref{geom:kill-eq} holds, take $a$ large enough to kill
$\beta$ by $\ell^a$, use the projection formula and then trace
down the allowed extension. This gives $h_0\cup\beta=0$.

Conversely take $N_0\ge a$ with $\ell^{N_0}\beta=0$ and use
Lemma~\ref{geom:design}. On $P$ one has $H\cup b^*\beta=0$.
The exceptional terms vanish because restriction of $\beta$ to
a point has degree three over a finite field. Lemma~\ref{geom:edge}
gives $c,v,\lambda$ satisfying \eqref{geom:edge-data}. Choose
$z_0$ with $i_*z_0=\lambda$. The functional $(v,-)$ on $K$ is
integral, since the inertia values are integral root multiples
and the roots span. We may add $[L]$ to $\lambda$ and $z_L$ to
$z_0$ without disturbing the equations. By \eqref{geom:deep} we
can thereby arrange $(r,z_0-v)\in O^\times$.
Corollary~\ref{orth:twist} applied in the coset of an arithmetic
Frobenius lift gives an open set on which $gz-z=c(g)$ has an
integral solution. Lemma~\ref{geom:cheb} finds such a parameter
over an allowed extension. Lemma~\ref{geom:edge} gives the vanishing
on the corresponding surface. Its pushforward has the prescribed
class by the choice of $H$.
\end{proof}

\subsection{Geometric invariants and the arithmetic kernel}

\begin{proof}[Proof of Theorem~\ref{geom:gysin}]
For $d=2$ take the identity, and for $d>3$ reduce to three
dimensions by Lemma~\ref{geom:cut} over an allowed extension.
For the sign system the pullback cover remains geometrically
connected: its nonzero geometric class in $H^1(-,\F_2)$ remains
nonzero by weak Lefschetz. We work on a threefold from now on.

Let $B$ denote the left side of \eqref{geom:sum}. First we show
that $B$ maps onto $H^4(\bar X,\cL(2))^{G_k}$.
For an invariant $\lambda_0$ use Lemma~\ref{geom:design} with
$h_0=0$. Put $\lambda=b^*\lambda_0+[L]$. A lift $x\in T$
satisfies $(r,x)\equiv-1\bmod\ell$, since the first summand
pairs trivially with $E_0$. Apply Proposition~\ref{orth:lift}
and Lemma~\ref{geom:cheb} in the coset above arithmetic Frobenius.
We obtain a geometric class fixed over an allowed field extension
and pushing to $\lambda$. Lift it to an arithmetic class on the
surface by Hochschild--Serre. Pushing to $X$ removes $[L]$, and
taking trace multiplies $\lambda_0$ by the total extension degree.
This degree is a unit, as required.

Suppose $B$ is proper. By \eqref{eq:dual} and finite generation
there exists a nonzero class
$\alpha\in H^3(X,\cL^\vee\otimes J(1))[\ell]$ annihilating $B$.
It lifts to $\widetilde\alpha\in H^3(X,\mathcal F^\vee(1))$
by the multiplication by $\ell$ sequence. Use again the pencil
with $h_0=0$. The pullback of $\widetilde\alpha$ vanishes on the
smooth geometric fibres: its product with $H$ vanishes since the
ambient term is divisible by $\ell$ and the remaining terms lie
over points. Now use the degree three Gysin isomorphism in the
proof of Lemma~\ref{geom:edge}. The pullback of $\alpha$ still
annihilates all surface images over further allowed extensions,
by the projection formula.

Form the cocycle $w$ of Lemma~\ref{geom:pairing}. If its labels
do not come from one linear form on $A$, use $x=z_L$ in
Proposition~\ref{orth:detect}. The map $T/\ell T\to M$ in that
proposition is reduction of coefficients. By \eqref{geom:deep}
the required pairing is a unit. Choose the prescribed value $1$
and apply Lemma~\ref{geom:cheb}. Equation~\eqref{geom:localpair}
gives a surface image pairing with $\alpha$ by $1/\ell\bmod O$,
a contradiction. Thus the labels are linear. By
Lemma~\ref{geom:linear} the geometric restriction of $\alpha$
vanishes after pullback to $\bar P$, hence on $\bar X$ by
pushforward. Its pairing therefore factors through the geometric
invariants by \eqref{eq:HS}. The surjectivity onto these invariants
already proved forces $\alpha=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:surj}]
For $d\ge2$ take $\cL=O$ in Theorem~\ref{geom:gysin}.
Lemma~\ref{geom:pic} realizes each surface class by a divisor.
Its proper pushforward is a one-cycle with the required arithmetic
class. For curves use the fundamental class. Splitting a smooth
projective scheme of pure dimension into its connected components
over their respective fields of constants gives the general result.
\end{proof}

%% file: unitary.tex
\section{Integral reflections in a ramified unitary group}\label{uni:unitary}

The cyclic covers used below give a Hermitian pairing over a ramified
extension. Conjugation changes the sign of a uniformizer, so the
successive congruence conditions alternate between symmetric and
alternating tensors. We first explain how monodromy on one root line
supplies the initial congruence.

Let $\ell$ be odd and let $\zeta$ be a primitive $\ell$th root of unity.
Put
\[
 E=\mathbb Q_\ell(\zeta),\qquad \mathcal O=\mathbb Z_\ell[\zeta],
 \qquad \bar\zeta=\zeta^{-1},\qquad
 \pi=\zeta-\zeta^{-1}.
\]
Write $E_0=\mathbb Q_\ell(\zeta+\zeta^{-1})$ for the fixed field.
Then $\pi$ is a uniformizer, $\bar\pi=-\pi$, and
$F=\mathcal O/\pi\mathcal O=\mathbb F_\ell$. Let $K$ be a finitely
generated $\mathcal O$-module, possibly with torsion. Let $h$ be an
integral Hermitian form, linear in the second variable and nondegenerate
on $K_E=K\otimes_{\mathcal O}E$. Suppose that $K$ is generated by an
indexed family of roots $\delta$ with $h(\delta,\delta)=-2$. Write
\[
 s_\delta x=x+\delta h(\delta,x),\qquad
 A=K/\pi K,\qquad R=\operatorname{rad} A,\qquad V=A/R .
\]
The reduced form is symmetric. We write it as $(\, ,\, )$ and choose
a splitting $A=V\oplus R$. Let $G$ be the closed group generated by the
$s_\delta$ on $K$, and let $\Gamma$ denote its image on $V$.

We use the algebra $\mathcal I_K=K\otimes_{\mathcal O}\overline K$,
writing $a\otimes b$ for $a\otimes\bar b$, with multiplication and
involution
\[
 (a\otimes b)(c\otimes d)=h(b,c)a\otimes d,\qquad
 (a\otimes b)^*=b\otimes a .
\]
The involution is conjugate linear. Adjoin a formal identity. A reflection
word is a product of the elements $1+\delta\otimes\delta$.
Each generator is an involution and each word satisfies $u^*u=uu^*=1$.
A tensor acts by $x\mapsto a h(b,x)$ wherever this formula is defined.
Keeping the tensors records congruences even when their action on $K$
has a kernel.

\begin{proposition}\label{uni:geometric}
Suppose that the root lines form one $G$-orbit, that
$s=\dim_F V\geq 11$ is odd with $s\equiv-1\pmod\ell$, and that
\begin{equation}\label{uni:scalar}
                 g\delta=\zeta\delta
       \quad\text{for some }g\in G\text{ and some root }\delta .
\end{equation}
Modulo $\pi$ the words realize all the elements
\begin{equation}\label{uni:trans}
 \begin{split}
  &1+b\otimes v-v\otimes b-\tfrac12(v,v)b\otimes b,\\
  &1+b\otimes b'-b'\otimes b
       \qquad (b,b'\in R,\ v\in V).
 \end{split}
\end{equation}
For each $n\geq1$ they realize
\begin{equation}\label{uni:layers}
  1+\pi^n\bigl(b\otimes t-(-1)^n t\otimes b\bigr)
      \pmod{\pi^{n+1}\mathcal I_K}
            \qquad (b\in R,\ t\in A),
\end{equation}
where any lifts may be used. Write $\Lambda=K/K_{\mathrm{tors}}$.
If $R$ has nonzero image in $\Lambda/\pi\Lambda$, the image of $G$
on $K_E$ contains an open subgroup of
$\operatorname{SU}(K_E,h)(E_0)$.

One may also assign labels $t_\delta\in F$ to the indices, provided
they are not the values of a single linear form on $A$. In the reduced
algebra replace $A$ by $A'=A\oplus F\epsilon$, with radical
$R'=R\oplus F\epsilon$, and use the roots $\delta+t_\delta\epsilon$.
Then \eqref{uni:trans} holds with $R'$ in place of $R$.
Each word required in \eqref{uni:layers} can be chosen to equal the
formal identity in this enlarged reduced algebra.
\end{proposition}

\subsection{The first congruence}

Take a free $\mathcal O$-module $\widetilde K$ surjecting onto $K$
and inducing an isomorphism modulo $\pi$. Pull back $h$ and choose
one lift of each root. The kernel is orthogonal to the whole module,
so the lifted reflections descend to the given ones. The algebra
$\mathcal I=\widetilde K\otimes_{\mathcal O}\overline{\widetilde K}$
with the multiplication above is free as a module. We may now divide
tensors by $\pi$ when extracting their leading terms. All congruences
descend to $\mathcal I_K$. Let $\mathcal G$ be the closure of the group
of lifted words, recording simultaneously their products in the enlarged
reduced algebra if labels are used. This group is compact, maps onto $G$,
and any of its prescribed finite congruences is realized by a finite word.
Without labels put $R'=R$ and $A'=A$.

The images of the roots span $V$ and have norm $-2$. The difference
between a vector and its reflection gives a root direction whenever
the pairing is nonzero. Transitivity thus gives absolute irreducibility.
By Proposition~\ref{res:odd} and Corollary~\ref{res:stabilizer},
\begin{equation}\label{uni:finite}
 H^1(\Gamma,V)=0,\qquad
 \operatorname{Hom}_\Gamma(V,\operatorname{Sym}^2 V)=0,\qquad
 \operatorname{Hom}(\Gamma_d,F^+)=0,
\end{equation}
where $\Gamma_d$ fixes the vector $d$ given by any root in $V$.
The labelled roots span $A'$ since otherwise their span would be the
graph of a linear form on $A$. The finite translation argument of
Lemma~\ref{orth:translations} gives \eqref{uni:trans} in $A'$. More precisely,
if $\mathcal U$ is the kernel of $\mathcal G\to\Gamma$, its reduced
formal image acts on $A'$ by all the maps
$v+r\mapsto v+r+Bv$ with $B\in\operatorname{Hom}(V,R')$.
If $1+X$ acts trivially then $X\in A'\otimes R'$, so $XX^*=0$.
Unitarity gives $X=-X^*$, hence $X\in\bigwedge^2R'$, which is
central. Conversely the commutator of the first words of
\eqref{uni:trans} for $(b,v)$ and $(b',w)$ is
$1-(v,w)(b\otimes b'-b'\otimes b)$. Such commutators fill the
central kernel. Thus this image has abelianization $V\otimes R'$,
with $\Gamma$ acting trivially on $R'$.

Lift the chosen splitting to
$\widetilde K=\widetilde V\perp\widetilde R$ by lifting a basis of $V$
and using its invertible Gram matrix. On $R$ we have the alternating
form
\[
                    J=\pi^{-1}h|_{\widetilde R}\bmod\pi .
\]
Indeed the Gram matrix on $\widetilde R$ vanishes modulo $\pi$, and
conjugation takes $\pi$ to $-\pi$. Identify $V\otimes V$ with
$\operatorname{End}(V)$ by the reduced pairing.

\begin{lemma}\label{uni:first}
Some element $u\in\mathcal G$ is the identity in the enlarged reduced
algebra and has
\[
  u=1+\pi S\bmod\pi^2\mathcal I,\qquad S_{VV}\ne0
\]
where $S$ is read in $A\otimes A$. It satisfies $S^t=S$.
\end{lemma}

\begin{proof}
For $u\in\mathcal U$, let $B_u:V\to R$ be its translation after
forgetting the labels, and put $D(u)=(u-1)_{VV}/\pi\bmod\pi$.
The two mixed blocks of $u-1$ modulo $\pi$ are $B_u$ and $-B_u^t$,
where the transpose uses the form of $V$. The multiplication law gives
\begin{equation}\label{uni:product}
              D(uv)=D(u)+D(v)-B_u^t J B_v .
\end{equation}
Indeed a product through the $R$ block contracts with the Gram matrix
$\pi J$ modulo $\pi^2$, and a product of two $VV$ blocks of the
increments is divisible by $\pi^2$.

If $J\ne0$, choose $b,b'\in R$ with $J(b,b')\ne0$ and independent
orthogonal $v_1,v_2\in V$. Use \eqref{uni:trans} to realize the two
translations $b\otimes(v_1,-)$ and $b'\otimes(v_2,-)$ without any
$\epsilon$ component. Their commutator $uvu^{-1}v^{-1}$ is the
identity in the enlarged reduced algebra by orthogonality. Comparing
$D(uv)$ and $D(vu)$ in \eqref{uni:product} gives for its $D$ value
\[
           -J(b,b')\bigl(v_1\otimes v_2+v_2\otimes v_1\bigr)\ne0 .
\]

Suppose $J=0$. The quotient of $\widetilde K/\pi^2\widetilde K$ by
the radical of its pairing is $\widetilde V/\pi^2\widetilde V$.
The same quotient is obtained from $K/\pi^2 K$ since the presentation
kernel lies in the radical. On this quotient $u\in\mathcal U$ acts
by $1+\pi D(u)$. Consequently $D$ is additive, symmetric by the
isometry condition, and equivariant for conjugation via $\Gamma$.
If the asserted element did not exist, $D$ would factor through the
reduced formal image of $\mathcal U$ in the enlarged algebra, hence
through its abelianization $V\otimes R'$. By \eqref{uni:finite} it
would vanish. The action on $\widetilde V/\pi^2\widetilde V$ would
then factor through $\Gamma$.

Take the image $\tilde d$ of the actual root of \eqref{uni:scalar}
in this quotient, with reduction $d$. For $\gamma\in\Gamma_d$ write
$\gamma\tilde d-\tilde d=\pi z_\gamma$, with $z_\gamma\in V$.
The map $\gamma\mapsto(d,z_\gamma)$ is additive under multiplication
in $\Gamma_d$, since $\gamma$ fixes $d$. It vanishes by
\eqref{uni:finite}. But the element in \eqref{uni:scalar} gives
\[
       (d,z_\gamma)=
       \left(\frac{\zeta-1}{\pi}\bmod\pi\right)(d,d)=-1
\]
because $(\zeta-1)/\pi=\zeta/(\zeta+1)$. This proves existence.
Finally $u^*u=1$ and $\bar\pi=-\pi$ imply $S^t=S$.
\end{proof}

\subsection{All higher congruences}

Let $L_n\subset A\otimes A$ consist of the leading tensors
$(u-1)/\pi^n\bmod\pi$ for $u\in\mathcal G$ congruent to $1$ modulo
$\pi^n\mathcal I$ and trivial in the enlarged reduced algebra.
Products add leading tensors, so $L_n$ is a vector space over the
prime field $F$. It is stable under conjugation by words, which acts
on both tensor factors by the same reduced isometry. Moreover
\[
           X^t=-(-1)^n X\quad(X\in L_n),\qquad
                     [L_i,L_j]\subset L_{i+j}
\]
by unitarity and the group commutator expansion.

Take $S\in L_1$ as in Lemma~\ref{uni:first}. Conjugate by translations
$1+B$ and $1-B$ on $A$, with $B=b\otimes(v,-)$. Half the difference
of the two conjugates equals
\[
              b\otimes S_{VV}v+S_{VV}v\otimes b
                      \pmod{R\otimes R}.
\]
Some $S_{VV}v$ is nonzero, and its $\Gamma$-orbit spans $V$.
Thus all symmetric mixed tensors occur modulo $R\otimes R$.
Conjugating a lift of $b\otimes v+v\otimes b$ for $v\ne0$ by a
translation taking $v$ to $v+b'$ and subtracting the lift gives precisely
$b\otimes b'+b'\otimes b$. Indeed the error in $R\otimes R$ is fixed.
These tensors span the possible errors, which can now be removed.

Inductively, bracket $b\otimes v+(-1)^n v\otimes b$ in $L_{n-1}$
with $S$ for $n\geq2$. A contraction with $R$ vanishes, so the
result modulo $R\otimes R$ is
\[
                b\otimes S_{VV}v-(-1)^n S_{VV}v\otimes b .
\]
Conjugation again supplies all mixed tensors of this symmetry type.
The same subtraction yields $b\otimes b'-(-1)^n b'\otimes b$ and
removes all errors. This proves \eqref{uni:layers} including the
condition on labels. The induction works also for $\ell=3$.

\subsection{An open orbit in a fibre of the norm}

We now prove the assertion about the open subgroup. Denote the image
of $K$ in $K_E$ by $\Lambda$ and choose $b\in R$ with nonzero image
in $\Lambda/\pi\Lambda$. There is an $x\in K_E$ with
\[
         h(K,x)\subset\mathcal O,\qquad h(b,x)\equiv1\pmod\pi .
\]
Indeed a lift of $b$ in $\Lambda$ is primitive, so a conjugate linear
functional on $\Lambda$ can be prescribed to take the value $1$ there.
Rational nondegeneracy represents it by $x$. Adding a suitable integral
multiple of $\pi\delta$ to $x$ makes $c=h(x,x)$ nonzero, since this
norm is quadratic in the multiple with nonzero leading coefficient.

We claim that
\begin{equation}\label{uni:orbit}
        \{y\in x+\pi\Lambda : h(y,y)=c\}\ \subset\ Gx .
\end{equation}
Suppose that the current translate $x_1$ has
$y-x_1=\pi^n w$ with $w\in\Lambda$ and $n\geq1$. Write
$a(t)=h(t,x_1)\bmod\pi$ on $A$, so $a(b)=1$. Equality of norms gives
\[
 h(x_1,w)+(-1)^n h(w,x_1)+(-1)^n\pi^n h(w,w)=0.
\]
For even $n$ this gives $a(\bar w)=0$ for any lift $\bar w\in A$
of the residue of $w$. By \eqref{uni:layers} the possible increments
of $x_1$ at this order include the images of
\begin{equation}\label{uni:increment}
                  t\longmapsto b\,a(t)-(-1)^n t .
\end{equation}
Indeed all tensors in $\mathcal I_K$ take $x_1$ into $\Lambda$, so
denominators in $x_1$ cost no precision. The image in \eqref{uni:increment}
is $\ker a$ for even $n$ and all of $A$ for odd $n$, as is seen on
$Fb\oplus\ker a$. Thus we can achieve agreement modulo
$\pi^{n+1}\Lambda$. Compactness gives \eqref{uni:orbit}.

\subsection{From the orbit to the special unitary group}

Put $m=\dim_E K_E$, so $m\geq s$ by the invertible Gram matrix on
$\widetilde V$. Let $H$ be the Zariski closure of the image of $G$ in
$\operatorname{Res}_{E_0/\mathbb Q_\ell}\operatorname{U}(K_E,h)$.
Every reflection has determinant $-1$, so $H^\circ$ lies in the
restriction of scalars of the special unitary group. Over
$\overline{\mathbb Q}_\ell$ the ambient group is a product of
$\operatorname{GL}(P_\tau)$, one for each embedding $\tau$ of $E_0$.
The two embeddings of $E$ above $\tau$ give the space
$P_\tau\oplus P_\tau^\vee$, with $\dim P_\tau=m$, and the norm becomes
$\phi_\tau(v_\tau)$. We have
\begin{equation}\label{uni:dense}
 \overline{H^\circ x}^{\,\mathrm{Zar}}
  =\prod_\tau\{(v_\tau,\phi_\tau):\phi_\tau(v_\tau)=c_\tau\},
                       \qquad c_\tau=\tau(c)\ne0 .
\end{equation}
Indeed this product is smooth and irreducible, each factor being an
affine space bundle over the nonzero vectors. The open set in
\eqref{uni:orbit} is Zariski dense in the norm fibre. We use here
the elementary fact that on a smooth geometrically integral variety
over a local field a nonempty analytic open set of rational points is
Zariski dense. In local coordinates given by an \'etale projection,
its image contains an open ball by the inverse function theorem
\cite[Prop.~6.4, pp.~39--40]{uni:Schneider}, so the closure has full
dimension. This proves density for $Hx$, and irreducibility gives
\eqref{uni:dense} since $H$ has finitely many components.

Fix one factor $P=P_\tau$. The action of $H$ on $P$ is irreducible.
The functionals defining the reflection differences span $P^\vee$,
since they come from the roots in the conjugate embedding under the
perfect rational pairing. Thus any nonzero invariant subspace contains
a root line, and transitivity gives all of $P$. As an $H^\circ$-module
$P$ is semisimple, since the $H$-translates of a minimal nonzero
$H^\circ$-submodule are simple submodules spanning $P$. A nontrivial
equivariant projection $D$ would give an invariant $\phi(Dv)$ which
varies on $\phi(v)=c_\tau$. This contradicts \eqref{uni:dense}.
Hence $H^\circ$, and thus its projected Lie algebra
$\mathfrak h\subset\mathfrak{sl}(P)$, acts irreducibly. Here we use
that in characteristic zero a subspace stable by the Lie algebra of
a connected algebraic group is stable by the group, by comparing the
dimension of its stabilizer with that of the group.

Use the negative line and positive eigenspace of one reflection to
write $P=\langle e\rangle\oplus U$. Since the reflection normalizes
$\mathfrak h$, the latter splits into its block diagonal part and
a space of matrices
\[
        p(u,\psi)=\begin{pmatrix}0&\psi\\ u&0\end{pmatrix},
                   \qquad (u,\psi)\in B\subset U\oplus U^\vee .
\]
Both projections of $B$ are surjective. Indeed the sum of the first
projection and $\langle e\rangle$ is stable under $\mathfrak h$,
by bracketing with the block diagonal part. Apply the same argument
to the dual.

If $(u,0)\in B$ with $u\ne0$, take $(v,\psi)\in B$ with $\psi(u)=1$.
Then $[p(u,0),p(v,\psi)]=\operatorname{diag}(-1,u\psi)$.
Its bracket with $p(w,\eta)$ is
\[
                       p(u\psi(w)+w,-\eta-\eta(u)\psi).
\]
Subtracting $p(w,\eta)$ and a multiple of $p(u,0)$ shows that $B$
contains $(0,2\eta+\eta(u)\psi)$ for every $\eta$. The map in the
second coordinate acts by $2$ on the annihilator of $u$ and by $3$
on the line of $\psi$. Both are invertible in characteristic zero.
Thus $B=U\oplus U^\vee$, and the brackets of the off-diagonal matrices
span the traceless block diagonal matrices. This gives
$\mathfrak h=\mathfrak{sl}(P)$.

Otherwise $B$ is the graph of an isomorphism $L:U\to U^\vee$.
Bracketing with $\operatorname{diag}(a,D)\in\mathfrak h$ gives
$LD+D^tL=2aL$. Taking traces after multiplication by $L^{-1}$ yields
$\operatorname{tr}D=(\dim U)a$, hence $a=0$ by tracelessness.
The upper left entry of $[p(u,Lu),p(v,Lv)]$ now shows that $L$ is
symmetric. Then $\mathfrak h$ preserves the symmetric form
$\operatorname{diag}(-1,L)$, as does the connected group. This is
impossible in \eqref{uni:dense}, where $v$ ranges over all nonzero
vectors. Thus every Lie algebra projection is surjective.

If the full Lie algebra were a proper subalgebra of the product,
two of its projections would be related by an isomorphism
$f:\mathfrak{sl}(P_1)\to\mathfrak{sl}(P_2)$. Indeed, add the simple
factors one at a time. At the first failure of surjectivity onto a
product, the kernel over the preceding factors is an ideal in the new
simple factor, hence zero. The resulting surjection from the preceding
product to the new factor must come from one simple factor, since
the images are commuting ideals. On the two corresponding norm fibres
put $M_i=v_i\phi_i-(c_i/m)1_{P_i}$. The function
\[
                         \operatorname{tr}\bigl(f(M_1)M_2\bigr)
\]
is invariant under $H^\circ$. Indeed $M_i$ transforms by conjugation,
and the graph of $f$ is stable under the two adjoint actions together.
But $f(M_1)$ is nonzero and traceless. Choose $v_2$ which is not an
eigenvector for it, then vary $\phi_2$ subject to $\phi_2(v_2)=c_2$.
The function varies, contradicting \eqref{uni:dense}. We conclude that
\begin{equation}\label{uni:closure}
        H^\circ=\operatorname{Res}_{E_0/\mathbb Q_\ell}
                           \operatorname{SU}(K_E,h).
\end{equation}

Finally intersect the compact image of $G$ with a sufficiently small
principal congruence subgroup on $\Lambda$. Its elements have determinant
one. The matrix logarithm and exponential are inverse on sufficiently
small neighbourhoods of $1$ and $0$, by their convergent power series.
Here logarithms are skew adjoint and traceless by $g^*=g^{-1}$ and
$\det(\exp D)=\exp(\operatorname{tr}D)$. Their $\mathbb Q_\ell$-span
is stable under conjugation by $G$, hence by $H$. It is nonzero by
\eqref{uni:orbit} and injectivity of the logarithm near $1$.
It is therefore a nonzero rational ideal of the Lie algebra in
\eqref{uni:closure}. The absolute Galois group permutes its simple
factors transitively, so the span is the entire Lie algebra. Take
actual logarithms $D_1,\ldots,D_q$ forming a basis. For $u_j\in
\mathbb Z_\ell$ the products
$\prod_j\exp(u_jD_j)$ belong to the compact image by approximation
by integer powers. Their differential at the origin is invertible in
logarithmic coordinates. The inverse function theorem now gives an open
neighbourhood in $\operatorname{SU}(K_E,h)(E_0)$. This completes the
proof of Proposition~\ref{uni:geometric}.

%% file: antiunitary.tex
\section{Integral lifts for antiunitary Frobenius}\label{uni:antiunitary}

Keep the notation and hypotheses of Proposition~\ref{uni:geometric}
and assume also that $m=\dim_E K_E$ is odd. Let $\Pi$ be a profinite
group equipped with a continuous surjective degree map to $\widehat{\mathbb Z}$
with kernel $\Pi_0$. Let $\Pi$ act continuously on a finitely generated
$\mathcal O$-module $T$ containing $K$ as a stable submodule.
Suppose $h$ extends to an integral Hermitian form on $T$.
Elements of even degree act linearly and preserve $h$, and elements
of odd degree act by conjugate linear maps satisfying
$h(gx,gy)=\overline{h(x,y)}$. Suppose $\Pi_0$ is topologically
generated by elements $\sigma_\delta$ acting on $T$ by
$x\mapsto x+\delta h(\delta,x)$, with the same indexing as the roots.
Thus $\Pi_0$ acts trivially on $D=T/K$. We allow repetitions among
the reflections. Write $T_E=T\otimes_{\mathcal O}E$.

\begin{theorem}\label{uni:arithmetic}
Let $c:\Pi\to T$ be a continuous $1$-cocycle. Suppose there are
$v\in T_E$ and $\lambda\in D$ satisfying
\begin{equation}\label{uni:cocycle}
 \begin{split}
 c(g)_E&=gv-v,\qquad c(g)\bmod K=g\lambda-\lambda
                                     \quad(g\in\Pi),\\
 c(\sigma_\delta)&\in\mathcal O\delta \quad\text{for every index}.
 \end{split}
\end{equation}
Choose $z_0\in T$ lifting $\lambda$ and assume that
\begin{equation}\label{uni:pair}
            a(t)=h(t,z_0-v)\bmod\pi\quad(t\in K)
                 \qquad\text{satisfies}\qquad a|_R\ne0.
\end{equation}
For every $\phi\in\Pi$ of odd degree there exist
$g_0\in\Pi_0\phi$ and an open neighbourhood of $g_0$ in $\Pi$
on which each $g$ admits a solution
\begin{equation}\label{uni:lift}
                 z\in z_0+K,\qquad gz-z=c(g).
\end{equation}
In particular the neighbourhood can be restricted by any finite
congruence on the degree satisfied by $\phi$.

Suppose now $c=0$ and take $v=0$. Let $M$ be a nondegenerate symmetric
$F$-space of finite dimension with a continuous isometric $\Pi$-action
and an equivariant $F$-linear map $\iota:T/\pi T\to M$ preserving pairings.
Write $\iota t$ for the image of $t\in T$ after reduction.
Assume $\sigma_\delta$ acts on $M$ by reflection in $\iota\delta$.
Let $w:\Pi\to M$ be a continuous $1$-cocycle with
$w(\sigma_\delta)=t_\delta\iota\delta$, where the labels $t_\delta$
are not the values of a linear form on $A$. Then one can impose
\begin{equation}\label{uni:detect}
                         (w(g),\iota z)\ne0
\end{equation}
simultaneously with \eqref{uni:lift}.
\end{theorem}

\begin{proof}
First, \eqref{uni:cocycle} implies the integral equality
$c(\sigma_\delta)=\delta h(\delta,v)$. The two sides agree rationally,
and the left side belongs to the free line $\mathcal O\delta$
since $h(\delta,\delta)=-2$. In particular $h(\delta,v)$ is integral.
The roots generate $K$, so $h(K,v)\subset\mathcal O$. This makes
$a$ a well-defined $F$-linear form on $A$, and changing $z_0$ by an
element of $K$ leaves its restriction to $R$ unchanged.

\smallskip
\noindent\emph{An integral fixed vector.}
Form $T'=T\oplus\mathcal O e$ with $ge=e-c(g)$, extending the action
with the stipulated semilinearity. This is an action by the cocycle
law. The map $T'\to T_E$, $t+u e\mapsto t-u v$ is equivariant.
Pull $h$ back along this map, allowing denominators, and put $x=z_0+e$.
Then
\[
                gx-x\in K,\qquad h(K,x)\subset\mathcal O .
\]
The integral equality just proved makes every $\sigma_\delta$ act on
$T'$ by the reflection formula. Thus on $x+K$ a tensor congruence
modulo $\pi^j\mathcal I_K$ gives an error in $\pi^j K$, even if $T'$
has torsion. In $T'_E=T'\otimes_{\mathcal O}E$ we have the orthogonal
projection onto $K_E$ by nondegeneracy there. Denote the projection
of $x$ by $x_K$. Replacing $x$ by $x+n\pi\delta$ for a suitable
integer $n$ makes $h(x_K,x_K)\ne0$ and leaves \eqref{uni:pair}
unchanged.

Start with $g=\phi$ and choose $b\in R$ with $a(b)=1$. Let
$t\in A$ be the reduction of $gx-x\in K$ and put $q(t)=(t,t)/2$.
Every element of $\Pi$ preserves norms since they lie in $E_0$.
Expanding $h(gx,gx)=h(x,x)$ and reducing the difference gives
$a(t)+q(t)=0$. Also $h(b,gx)\equiv1\pmod\pi$ since $b\in R$.
The word $U_b(t)$ of Lemma~\ref{orth:translations} therefore adds
\[
       b\bigl(a(t)+(t,t)\bigr)-t-q(t)b=-t
\]
to $gx$ modulo $\pi K$. After left multiplication we have
\begin{equation}\label{uni:start}
                         gx-x\in\pi K .
\end{equation}

For detection set $z=x-e$. Apply Lemma~\ref{orth:labels} to
$A\to T/\pi T\to M$, writing $\iota b$ for the image of $b$
under this composite. For any $j\in F$ choose a word with value
$1+j(b\otimes\epsilon-\epsilon\otimes b)$ in the enlarged algebra.
It is trivial in the old reduced algebra, acts trivially on $M$,
and has cocycle value $j\iota b$. Left multiplication by this word
preserves \eqref{uni:start} and adds $j\iota b$ to $w(g)$.
Since $v=0$ gives $(\iota b,\iota z)=1$, we can ensure
\eqref{uni:detect}.

If $gx-x=\pi^n y$ with $n\geq1$ and $y\in K$, then equality of norms
gives
\[
             h(x,y)+(-1)^n h(y,x)+(-1)^n\pi^n h(y,y)=0 .
\]
The division here is in $E$, so any choice of $y$ works. For even $n$
we get $a(y)=0$. Left multiplication by a word of \eqref{uni:layers}
changes the difference at order $n$ by \eqref{uni:increment}, since
$h(t,gx)\equiv h(t,x)\pmod\pi$ for $t\in K$. That map has exactly
the needed image for each parity. We can therefore obtain
$gx-x\in\pi^{n+1}K$, keeping $x$ fixed. For detection we take these
words trivial in the enlarged reduced algebra, so their actions on
$M$ are trivial and their cocycle values vanish by
Lemma~\ref{orth:labels}. The successive closed conditions in the compact
coset $\Pi_0\phi$ now give an element $g$ with $gx=x$ and with
\eqref{uni:detect} when required.

\smallskip
\noindent\emph{The fixed space over $E_0$.}
For any conjugate linear isometry $g$ of $K_E$ one has
\begin{equation}\label{uni:parity}
              \dim_{E_0}\ker(g-1)\equiv m\pmod 2 .
\end{equation}
Over an algebraic closure of $E_0$, the two embeddings of $E$ give
$P\oplus P^\vee$ with norm $\psi(u)$. Exchanging the summands and
preserving this pairing forces $g$ to have the form
\[
                      (u,\psi)\longmapsto (B\psi,B^{-t}u)
\]
for an invertible $B:P^\vee\to P$. The fixed space is identified
by its second coordinate with $\ker(B-B^t)$. An alternating matrix
has even rank, proving \eqref{uni:parity}.

Our element $g$ fixes $x_K$. Moreover $x-x_K$ in $T'_E$ is fixed by
all of $\Pi$, since every difference lies in both $K_E^\perp$ and
$K_E$. The vector $b$ used above has nonzero image in the free quotient
of $K$ modulo $\pi$, because $h(K,x)$ is integral and annihilates
torsion. Hence Proposition~\ref{uni:geometric} gives an open subgroup
of the special unitary group in the image of $\Pi_0$ on $K_E$.
The image of any open subgroup of $\Pi_0$ still contains a neighbourhood
of the identity in the special unitary group, since it is compact of
finite index in the original image.

Choose $N\geq1$ so large that $\pi^N T'$ is torsion free.
Restrict the correcting elements of $\Pi_0$ to those acting trivially
on $T'/\pi^N T'$ and, for detection, trivially on $M$ with $w$ equal
to zero. These conditions define an open subgroup by continuity and
the cocycle law. On $W=(E x_K)^\perp\subset K_E$, of even dimension
over $E$, we can make $g$ have no nonzero fixed vector by left
multiplication by an arbitrarily small special unitary transformation.
Indeed over the algebraic closure such multiplication replaces $B$
on $W$ by $AB$ with $A\in\operatorname{SL}(P_W)$, where $P_W$ is
the first summand for $W$. The matrices $AB$ run over all matrices
of determinant $\det B$. Among them is an invertible alternating
matrix, obtained by scaling one over the algebraic closure. Its
difference with its transpose is invertible. This defines a nonempty
Zariski open condition on the special unitary group of $W$.
This group is smooth and geometrically integral, since it becomes
a special linear group. Its rational points near the identity are
Zariski dense by the local argument used in \eqref{uni:dense}.

Extend the chosen transformation by the identity on $E x_K$ and realize
it by an element of the prescribed open subgroup of $\Pi_0$.
After left multiplication the new $g$ still fixes $x$ rationally
and modulo $\pi^N T'$, hence integrally since $\pi^N T'$ is torsion
free. The detection value is unchanged. On $E x_K$ it acts by
conjugation in the basis $x_K$, so we now have
\[
                         \ker(g-1|_{K_E})=E_0 x_K .
\]

\smallskip
\noindent\emph{An open neighbourhood.}
Set $g_0=g$. For every sufficiently close $g'$ of odd degree the
fixed space on $K_E$ has dimension one over $E_0$, by a nonvanishing
minor and \eqref{uni:parity}. Using the same minor to solve the linear
equations, choose a fixed vector $x'_K$ continuously with value $x_K$
at $g_0$. For $g'$ close enough, $x'_K-x_K$ lifts to some $u\in\pi^N K$.
Shrink the neighbourhood so that $g'$ agrees with $g_0$ on $T'/\pi^N T'$
and, for detection, $w(g')=w(g_0)$. Then $x'=x+u$ is fixed by $g'$
rationally since $x-x_K$ is fixed, and modulo $\pi^N T'$ by construction.
It is therefore fixed in $T'$. Taking $z=x'-e$ gives \eqref{uni:lift},
preserving \eqref{uni:detect} because $u\in\pi K$. The degree of $g_0$
equals that of $\phi$, so any stated finite congruence can be imposed
by a further open restriction.
\end{proof}

%% file: twisted-roots.tex
\section{Monodromy on the vanishing lines of a cyclic cover}
\label{tw:geometry}

Let $k$ be finite, let $\ell\ne\operatorname{char}k$ be odd, and write
$O=\mathbb Z_\ell$, $F=\mathbb F_\ell$ and $J=\mathbb Q_\ell/O$.
Consider a finite \'etale map $f:Y\to X$ of smooth projective
geometrically integral varieties which over $\bar k$ is a torsor under
$C_\ell$. Assume that arithmetic Frobenius acts on the geometric deck
group by inversion. Write $\epsilon$ for the sign character of the
quadratic extension of $k$, and put
\begin{equation}\label{tw:coeff}
 I=\ker(f_*O\xrightarrow{\mathrm{Tr}}O),\qquad
 \mathcal L_\eta=I\otimes\epsilon^\eta,\quad \eta=0,1.
\end{equation}
We use $\mathcal L$ for either choice and $\mathcal L'$ for the other.
These hypotheses persist under extensions of odd degree.

\subsection{The two integral lattices}
Choose an origin of a geometric fibre and a generator $\sigma$ of the
deck group. Put
\[
 E=\mathbb Q_\ell(\zeta),\quad \mathcal O=O[\zeta],\quad
 \bar\zeta=\zeta^{-1},\quad \pi=\zeta-\zeta^{-1}
\]
for a primitive $\ell$th root $\zeta$. Evaluation at $\sigma=\zeta$
identifies the augmentation ideal of $O[C_\ell]$ with $\pi\mathcal O$.
Indeed, the kernel on the full ring is the line generated by the sum of
the group elements, and $\zeta-1$ and $\pi$ are associates. Use $\pi$ as
basis of the ideal. The action on the sheets is affine, with linear part
$(-1)^d$ in degree $d$. Thus in this basis the action on
$\mathcal L_\eta$ is $v\mapsto\zeta^jv$ in even degree and
\[
                    v\longmapsto (-1)^{\eta+1}\zeta^j\bar v
\]
in odd degree, for a suitable $j$. In particular multiplication by
$\pi$ gives an arithmetic injection $\mathcal L'\to\mathcal L$ in
either direction. The quotient $\mathcal L/\pi\mathcal L'$ is the
residual line, which we denote also by $\mathcal L/\pi$. It has
arithmetic sign $(-1)^{\eta+1}$ and is geometrically constant.

Geometrically the two lattices give the same rank one $\mathcal O$-sheaf
$\mathcal E$. The pairing $(v,w)\mapsto\bar v w$ on fibres gives by cup
product and trace a Hermitian form $h$, linear in the second variable,
on the twisted second cohomology of a smooth geometric surface with
Tate twist $1$. Odd degree elements conjugate its values. Modulo $\pi$
it gives an arithmetic self-duality of the residual line. For arithmetic
duality with integral coefficients we use
$\mathcal L^\vee=\operatorname{Hom}_O(\mathcal L,O)$.

\subsection{The action of a stabilizer}
Let $P$ be a threefold with the cover in \eqref{tw:coeff}, allowing
pullback to a blowup at closed points. Work over $\bar k$, and write
$P'\to\bar P$ for the resulting connected geometric cover. For a very
ample line bundle $H$ as in the pencil construction, put
$\mathcal B=|H|$ and let $\mathcal U$ parametrize the smooth sections.
For a geometric smooth member $S$ put $T=H^2(S,\mathcal E(1))$.
Lemma~\ref{geom:orbit} gives transitivity on vanishing lines.
We now compute a scalar in the stabilizer of each such line.

\begin{proposition}\label{tw:scalar}
For a general Lefschetz pencil and every vanishing root $\delta\in T$
there is a geometric monodromy element $g$ such that
\[
                              g\delta=\zeta\delta .
\]
The equality holds in $T$, including its torsion.
\end{proposition}

\begin{proof}
In the projective bundle of kernels of first jet evaluation over
$\bar P$, a point $(x,[s])$ marks a singularity $x$ of a section.
The condition that the quadratic part define a smooth projective
conic is open and nonempty by second jet separation. Imposing
singularities at two distinct points gives an incidence of dimension
$\dim\mathcal B-2$ by separation of first jets there. Discarding
the closure of its image and imposing the conic condition leaves a
dense open $\Sigma$ on which the marked node is the only singularity.
In particular $\Sigma$ dominates the reduced discriminant, even when
the extension of function fields is inseparable.

The cover $\Sigma\times_{\bar P}P'\to\Sigma$ is connected since its
source is a nonempty open of a projective bundle over the integral
variety $P'$. Set $L=\bar k(\Sigma)$ and take the generic marked
section $(x,[s])$. Choose a representative $s$ and a section $b$
over $L$ with $b(x)\ne0$ and smooth zero divisor. Such sections
form a nonempty open over the infinite field $L$. The family
\[
                           s+t b=0\quad\text{over }L[[t]]
\]
is regular at $x$ and has smooth generic fibre, since the line contains
a smooth member. After extension to $\bar L[[t]]$ the local formula
applies also in characteristic two, where the quadratic inertia
character may be wild.

For clarity, put $\Lambda_n=O/\ell^n$ and
$C_n=(R^2\Phi\Lambda_n(1))_x$ on this geometric trait. The vanishing
line at level $\ell^n$ is canonically
\[
 \operatorname{Hom}_{\Lambda_n}(C_n,\Lambda_n)
                 \otimes_{\Lambda_n}(\mathcal E_x/\ell^n).
\]
Indeed, the root line in Proposition~\ref{geom:roots} is the annihilator of the
specialization image for the $\mathcal O/\ell^n$-linear dual local
system. The quotient by that image is $C_n$ tensored with the dual
fibre, since the sheaf is constant on the strict localization at $x$.
Duality over $\mathcal O/\ell^n$ follows from duality over $\Lambda_n$
by taking the coefficient of $\zeta^{\ell-2}$ in the power basis.
This functional gives a perfect multiplication pairing, with ones
on the antidiagonal and zeros above it. The construction is equivariant
for automorphisms of the trait with their chosen lifts to the
geometric generic point.

Connectedness of the marked cover gives an automorphism in
$\operatorname{Gal}(\bar L/L)$ acting by $\zeta$ on $\mathcal E_x$.
Act coefficientwise on $\bar L((t))$, fixing $t$, and extend to an
algebraic closure. Since the family is defined over $L[[t]]$ and
$\bar k$ is fixed, its action belongs to the geometric monodromy of
$\mathcal U$. On the inverse limit of the first factors it acts by a
sign. Indeed, for constant coefficients this limit embeds in the
second cohomology of the geometric generic fibre with twist $1$,
with a generator of square $-2$, and this pairing is invariant.
The scalar on the twisted integral line is therefore $\pm\zeta$.
Raising the element to the power $\ell+1$ gives $\zeta$.
The comparison of lines in Lemma~\ref{geom:orbit} transports this action
to each nodal vanishing line, and Lemma~\ref{tw:full} realizes the
same image on a general pencil.
\end{proof}

%% file: twisted-sections.tex
\section{Sections and Gysin maps for both arithmetic signs}
\label{tw:sections}

Keep the hypotheses and notation of \eqref{tw:coeff}. As in
Section~\ref{sec:orth}, the allowed extensions have degree $1$ modulo
$2\ell M_0$ for any fixed positive integer $M_0$.
We prove the following statements for both choices of $\mathcal L$.

\begin{theorem}\label{tw:kill}
Suppose $\dim X=3$, $h_0\in\operatorname{Pic}(X)$ and
$\beta\in H^3(X,\mathcal L(1))_{\mathrm{tors}}$. Then
$h_0\cup\beta=0$ in $H^5(X,\mathcal L(2))$ if and only if, for every
$a\ge1$, there exist an allowed extension $k'/k$, a blowup
$b:P\to X_{k'}$ at distinct closed points and a smooth geometrically
integral very ample section $i:S\hookrightarrow P$ satisfying
\begin{equation}\label{tw:killclaim}
 b_*[S]\equiv h_0|_{k'}\pmod{\ell^a\operatorname{Pic}(X_{k'})},
 \qquad i^*b^*\beta=0 .
\end{equation}
The centres may be taken of degree one or two, outside any prescribed
proper closed subset.
\end{theorem}

\begin{theorem}\label{tw:gysin}
If $d=\dim X\ge2$, then
\begin{equation}\label{tw:gysinclaim}
 \sum_u u_*H^2(S,u^*\mathcal L(1))
               =H^{2d-2}(X,\mathcal L(d-1)).
\end{equation}
Here $u:S\to X$ ranges over morphisms from smooth projective
geometrically integral surfaces over allowed extensions, and the
pushforward includes trace to $k$.
\end{theorem}

\subsection{Choosing the polarization}
We work first in dimension three. Let $b:P\to X$ be a blowup at
closed points, allowing a preliminary extension of the stated degree and retaining the
notation $k$ for the new field. The pullback cover remains geometrically
connected, as it is the blowup of the cover at the inverse images of
the centres. Write $h_P$ for the polarization, $i:S\to\bar P$ for a
smooth geometric member of a general Lefschetz pencil, and set
\[
 \begin{gathered}
 T=H^2(S,\mathcal E(1)),\qquad D=H^4(\bar P,\mathcal E(2)),\qquad
 K=\ker(i_*:T\twoheadrightarrow D),\\
 A=K/\pi K,\qquad R=\operatorname{rad}A,\qquad V=A/R,\qquad
 s=\dim_F V,\qquad m=\dim_E K_E .
 \end{gathered}
\]
The notation for the geometric sheaf suppresses its pullbacks.
Use the entire smooth open $U$ of the pencil and set
$\Pi=\pi_1(U)$, $\Pi_0=\pi_1(U_{\bar k})$.

The calculation in Proposition~\ref{geom:roots} applies
because the geometric sheaf has rank one over $\mathcal O$ and is trivialized
by the cyclic cover. The local basis attached to a sheet has norm one.
The roots generate $K$, and reduction into $H^2(S,F(1))$ has image
\[
             \operatorname{im}(A\to H^2(S,F(1)))=N^\perp,\qquad
             N=i^*H^2(\bar P,F(1)).
\]
Its kernel lies in $R$, since the pairing reduces to the cup product
on the right. The same proposition gives nondegeneracy of $K_E$.

For the generators $\sigma_\delta$ of Theorem~\ref{uni:arithmetic}
take all transports of all elements of nodal inertia acting through
the nontrivial quadratic character. Each element in the kernel of that
character is a product of two such elements. All transported inertia
groups together generate $\Pi_0$ topologically, since the geometric
projective line has trivial fundamental group. Thus this choice also
works for wild inertia. The action on $D$ factors through the degree
map. By Lemma~\ref{geom:orbit} and Proposition~\ref{tw:scalar} the root lines
form one orbit and the scalar condition \eqref{uni:scalar} holds.

\begin{lemma}\label{tw:polarization}
Given $h_0\in\operatorname{Pic}(X)$, $N_0\ge1$ and a very ample
class $H_0$ on $X$, one can arrange
\[
 b_*h_P=h_0+\ell^{N_0}uH_0,\qquad
 s\ge11,\quad s\equiv-1\pmod\ell,\qquad s,m\ \text{odd}
\]
for arbitrarily large positive integers $u$, over an allowed extension.
For either sign there are $r\in K$ and
$\lambda_*\in D^{\Pi}$ such that
\begin{equation}\label{tw:unit}
 \bar r\in R,\qquad b_*\lambda_*=0,\qquad
 h(r,z_*)\equiv-1\pmod\pi
             \quad\text{whenever }i_*z_*=\lambda_* .
\end{equation}
Here $\bar r$ denotes the class of $r$ in $A$.
\end{lemma}

\begin{proof}
Pass to a sufficiently large allowed extension $k'/k$ and write
$k'_2$ for its quadratic extension. We first blow up a closed point
of degree two over $k'$ above which the cover has a sheet defined
over its residue field $k'_2$.
By Lang--Weil \cite{LangWeil}, $Y(k'_2)$ has order of magnitude
$|k'|^6$. The points over the prescribed proper closed subset contribute
$O(|k'|^4)$, and those above $X(k')$ at most $\ell\#X(k')$.
A remaining point gives the required sheet. Subtract the same large
positive multiple of $\ell$ on each conjugate exceptional plane.
The degree two point stays of degree two in subsequent allowed
extensions.

Put $\mathcal E_E=\mathcal E\otimes_{\mathcal O}E$, and let $b_j$
denote the dimension of the indicated cohomology. We have
\begin{equation}\label{tw:dims}
 \begin{aligned}
 s&=\chi(S)-2+2b_1(\bar P,F)-b_2(\bar P,F)
                                      -\dim_F\operatorname{rad}N,\\
 m&=\chi(S)+2b_1(\bar P,\mathcal E_E)-b_2(\bar P,\mathcal E_E).
 \end{aligned}
\end{equation}
The first equality is \eqref{geom:dim}. For the second, the nontrivial character
has no degree zero invariants on $S$, by weak Lefschetz. Its inverse
has the same Betti numbers by coefficient conjugation, so duality
computes the higher degrees. Also $\chi(S,\mathcal E_E)=\chi(S)$.
Indeed the Euler characteristic of the covering surface is
$\ell\chi(S)$ by the top Chern class formula and \'etaleness.
Over $E$ it is the sum of the Euler characteristics for all characters,
with the $\ell-1$ nontrivial summands equal by conjugation over
$\mathbb Q_\ell$.

For each further rational point blown up, subtract $t$ times the
exceptional plane, with $t$ large and even. By Lemma~\ref{geom:point} the
change in $\chi(S)$ is $2t^2-t^3$. Both ambient second Betti numbers
increase by one, and the first Betti numbers stay fixed. The new
orthogonal summand in $N$ has square $-t$. If $t\equiv0\pmod\ell$,
the radical gains one dimension, so the parity of $s$ stays fixed
and that of $m$ changes. Use this operation at most once to make
the parities equal. If $t\equiv2\pmod\ell$, the radical stays fixed.
Each such operation changes both parities and subtracts one from $s$
modulo $\ell$. Among $0,\ldots,2\ell-1$ repetitions one can therefore
make both dimensions odd and $s\equiv-1\pmod\ell$.

More precisely, choose all candidate rational points first by
Lang--Weil, avoiding the excluded set and the earlier centre.
For each candidate blowup fix a very ample bundle separating the
required jets. Choose the exceptional multiplicities in $h_P$ large
enough, subject to the indicated congruences, that subtracting this
fixed bundle leaves nonpositive exceptional coefficients. The
remainder is globally generated for $u$ large, by Serre vanishing
and global generation on $X$ for the product of the corresponding
powers of the point ideals twisted by the remaining base class.
Indeed their pullbacks generate the prescribed exceptional ideals.
Tensoring by this globally generated bundle preserves jet separation
since a section may be chosen nonzero at both specified points.
The leading term of $\chi(S)$ in $u$ is
$\ell^{3N_0}u^3 H_0^3$ by adjunction. Thus $s$ is large for all
candidates. Now choose the candidate by \eqref{tw:dims} and then a
general pencil. A nonempty geometric open in the Grassmannian contains
an open defined over the current finite field, by intersecting its
finitely many conjugates. Hence another allowed extension suffices.

Write $E_1$ for one of the first two conjugate planes and $L_1$ for
a line in it, using the chosen sheet to give both classes local
coefficients of norm one. The arithmetic Frobenius $\phi$ of the
current field has $\phi^2L_1=L_1$ for either sign. Set
\[
       \lambda_*=L_1+\phi L_1,\qquad
       r=i^*E_1-\ell z_1,\qquad i_*z_1=h_P E_1/\ell .
\]
The last quotient is specified by the multiplicity in $h_P$,
and a lift exists by the Gysin surjection. Thus $r\in K$ and
$\bar r\in R$ by the projection formula. The class $\lambda_*$ is
invariant and contracts to zero. For any lift $z_*$ the reduction of
$h(r,z_*)$ equals the intersection of $E_1$ with $L_1$, since the
other plane is disjoint. This is $-1$, proving \eqref{tw:unit}.
\end{proof}

In particular $\bar r$ remains nonzero in the reduction of the free
quotient of $K$, by its unit pairing with an integral class. We have
verified all hypotheses of Proposition~\ref{uni:geometric} and the
ambient group hypotheses of Theorem~\ref{uni:arithmetic}.

\subsection{Killing a torsion class}

\begin{proof}[Proof of Theorem~\ref{tw:kill}]
Necessity follows by pushing \eqref{tw:killclaim} forward for $a$
large enough to kill $\beta$ by $\ell^a$, then taking trace and using
that the extension degree is a unit in $O$.

Conversely, choose $N_0\ge a$ with $\ell^{N_0}\beta=0$ and use
Lemma~\ref{tw:polarization}. Then $h_P\cup b^*\beta=0$. Indeed
the original contribution vanishes by hypothesis and the exceptional
contributions factor through degree three cohomology of closed points,
which vanishes. The Leray construction of Lemma~\ref{geom:edge} gives a
continuous cocycle $c:\Pi\to T$ of torsion class and a $\lambda\in D$
with
\[
          i_*c(g)=g\lambda-\lambda,\qquad
          c(\sigma_\delta)\in\mathcal O\delta .
\]
Here the assertions about inertia apply to every chosen generator
by the specialization sequence at the node. If the open is shrunk
to trivialize $\mathcal O_{\mathbb P^1}(1)$ when proving the first
identity, that identity holds on the original group by surjectivity
of the homomorphism of fundamental groups. Since $[c]$ is torsion,
there is $v\in T_E$ with $c(g)_E=gv-v$.

Choose a lift $z_0$ of $\lambda$. The form in \eqref{uni:pair} is
integral on $K$ before reduction, as follows from
\eqref{uni:cocycle} on the generating roots. Replacing $\lambda$
by $\lambda+\lambda_*$ and $z_0$ by $z_0+z_*$ leaves
\eqref{uni:cocycle} unchanged and decreases $h(r,z_0-v)$ by one
modulo $\pi$. Thus one of the two choices satisfies \eqref{uni:pair}.
By Theorem~\ref{uni:arithmetic}, starting with a lift of arithmetic
Frobenius, there is a nonempty open of elements $g$ of degree
$1\bmod 2\ell M_0$ for which $gz-z=c(g)$ has an integral solution.
Choose a point over an allowed extension with such Frobenius
by Lemma~\ref{geom:cheb}.
The restriction of $[c]$ there is zero. The geometric restriction
of $b^*\beta$ already vanishes by Lemma~\ref{geom:edge}, and the chosen extension has $\ell$-cohomological dimension one. Thus the arithmetic
restriction itself vanishes. The polarization and the product of
the allowed degrees give \eqref{tw:killclaim}.
\end{proof}

\subsection{Detecting classes for the two signs}

\begin{proof}[Proof of Theorem~\ref{tw:gysin}]
First let $d=3$ and write $B(\mathcal L)$ for the left side of
\eqref{tw:gysinclaim}. We prove first that it maps onto
$H^4(\bar X,\mathcal L(2))^{G_k}$. For a given invariant $\lambda_0$
apply Lemma~\ref{tw:polarization} with $h_0=0$ and take
$\lambda=b^*\lambda_0+\lambda_*$. Any lift $z_0$ then satisfies
$h(r,z_0)\equiv-1\pmod\pi$, since the pullback pairs trivially with
the exceptional divisor. Use Theorem~\ref{uni:arithmetic} with
$c=0$, $v=0$, and Lemma~\ref{geom:cheb}. On the resulting smooth member
there is a geometric integral Frobenius invariant pushing to $\lambda$.
Hochschild--Serre over the chosen extension lifts it to an arithmetic
integral class. Push it to $X$, including trace, and divide by the
total extension degree, a unit in $O$. Its geometric value is
$\lambda_0$ by \eqref{tw:unit}.

Suppose that equality fails for at least one sign. The target is
a finitely generated $O$-module and hence every submodule is closed.
Arithmetic duality gives a nonzero annihilator of $B(\mathcal L)$
in $H^3(X,\mathcal L^\vee\otimes J(1))$ for some sign. The dual of
multiplication by $\pi:\mathcal L'\to\mathcal L$ takes this
annihilator to one for the other sign, by compatibility with Gysin
maps. Iteration eventually kills any such class, since
$\pi^{\ell-1}$ is $\ell$ times a conjugation invariant unit and the
class has finite order. Rename the sign at the last nonzero term
$\mathcal L$ and the class $\alpha$. The exact sequence
\[
 0\longrightarrow(\mathcal L/\pi)^\vee_F
 \longrightarrow\mathcal L^\vee\otimes J
 \xrightarrow{\pi^\vee}(\mathcal L')^\vee\otimes J
 \longrightarrow0
\]
therefore gives a lift
$\widetilde\alpha\in H^3(X,(\mathcal L/\pi)^\vee_F(1))$.
The first arrow uses $F\to J$, $a\mapsto a/\ell\bmod O$.
This passage between signs is what produces a lift in a single
residual line.

Use again a pencil with $h_0=0$. The restriction of $\alpha$
annihilates all allowed pushforwards after each allowed extension
by the projection formula. Identify the residual line with its dual
by the reduced Hermitian pairing. The class $\widetilde\alpha$
vanishes on each smooth geometric member, since the old part of
$h_P$ is a multiple of $\ell$, the exceptional contributions come
from points, and the degree three Gysin map is an isomorphism by
dual weak Lefschetz. The first Leray component in Lemma~\ref{geom:pairing}
gives
\[
 M=H^2(S,(\mathcal L/\pi)(1)),\quad
 \iota:T/\pi T\longrightarrow M,\quad
 w:\Pi\longrightarrow M,\qquad
 w(\sigma_\delta)=t_\delta\,\iota\delta .
\]
The map $\iota$ is equivariant and preserves pairings by construction.
The action on the nondegenerate space $M$ is the reflection in
$\iota\delta$ on each chosen generator.

If the labels are not given by a linear form on $A$, take
$\lambda=\lambda_*$, $c=0$ and $v=0$. By \eqref{tw:unit},
Theorem~\ref{uni:arithmetic} and Lemma~\ref{geom:cheb} we get a smooth
fibre over an allowed extension with Frobenius $g$ and an integral invariant $z$
such that $(w(g),\iota z)\ne0$. Lift $z$ to an arithmetic class and
push it down to $X$. By \eqref{geom:localpair} its pairing with $\alpha$
is $(w(g),\iota z)/\ell\bmod O$, contradicting annihilation.

Thus the labels are the values of a linear form $\nu:A\to F$.
Lemma~\ref{geom:linear} applies to $b^*\alpha$. Its functional on $K$
is $\nu/\ell\bmod O$ and vanishes on $\pi K$, which suffices even
if its extension to $T$ does not vanish on $\pi T$. We conclude
that $b^*\alpha|_{\bar P}=0$, hence $\alpha|_{\bar X}=0$ by
pushforward along the blowup. Now $\alpha$ belongs to the first Hochschild--Serre
filtration step, so its pairing only reads the geometric invariant
of an arithmetic class. Surjectivity onto all such invariants proved
above forces $\alpha=0$, a contradiction.

For $d=2$ use the identity. For $d>3$ apply Lemma~\ref{geom:cut} to
$\mathcal L$ over an allowed extension. The cover of the smooth
complete intersection threefold is geometrically connected by weak
Lefschetz for the finite \'etale cover. Its deck action still has
the prescribed inversion because the extension has odd degree.
The threefold case therefore gives \eqref{tw:gysinclaim}.
\end{proof}

%% file: etale-norms.tex
\section{Norms for \'etale covers}\label{norm:section}

For a finite flat map $\pi:Y\to X$ we call its proper pushforward on
Chow groups the norm. We shall need a representative with a prescribed
class on $Y$, even when the prescribed class is zero.

\begin{theorem}\label{norm:etale}
Let $X$ be smooth, projective and geometrically integral over a finite
field $k$, of dimension $d\geq 1$. Let $\ell\ne\operatorname{char} k$
be a prime and put $O=\mathbb Z_\ell$.
Let $\pi:Y\to X$ be a geometrically connected torsor under a finite
\'etale $k$-group with geometric group $C_\ell$ on which Frobenius acts
by inversion. This includes every geometrically connected \'etale
double cover when $\ell=2$. The map
\begin{equation}\label{norm:fiber}
  \mathrm{CH}_1(Y)\otimes O\longrightarrow
    (\mathrm{CH}_1(X)\otimes O)\times_{B_2(X)} B_2(Y)
\end{equation}
sending $w$ to $(\pi_*w,\operatorname{cl}(w))$ is surjective.
For odd $\ell$ it is also surjective over the quadratic
extension $k_2/k$, both on the whole groups and on each of the two
eigenspaces for $\operatorname{Gal}(k_2/k)$.
\end{theorem}

In the proof, Chow groups are tensored with $O$. For $d=1$ the
fundamental classes identify the Chow groups with their degree zero
cohomology groups, so the assertion follows directly. Assume $d\geq2$.
We use $E=k$ for $\ell=2$ and $E=k_2$ for odd $\ell$. Put
$G=\operatorname{Gal}(E/k)$, choose a character
$\varepsilon:G\to\{1,-1\}$, and set
\[
 e_\varepsilon=|G|^{-1}\sum_{\tau\in G}\varepsilon(\tau)\tau .
\]
Write $L_\varepsilon$ for the corresponding rank one $O$-sheaf over
$k$, and use a fixed trivialization over $E$. For any lisse free
$O$-sheaf $\mathcal A$ on a $k$-variety $V$, restriction identifies
\begin{equation}\label{norm:sign}
 H^r(V,\mathcal A\otimes L_\varepsilon)
     \simeq e_\varepsilon H^r(V_E,\mathcal A).
\end{equation}
Indeed, restriction and trace have composites $|G|$ and the group sum
with the indicated twist. The same argument identifies Chow groups
over $k$ with the invariant summands over $E$. Thus it suffices to
prove \eqref{norm:fiber} over $E$ in the chosen summand. For $\ell=2$
the projector here is the identity.

\subsection{The trace obstruction}
Put $I=\ker(\operatorname{Tr}:\pi_*O\to O)$ and
$\mathcal L=I\otimes L_\varepsilon$, and use the same notation for
their pullbacks. For a smooth projective $k$-variety $V$ over $X$ write
$V_Y=V\times_XY$. The exact sequence
\begin{equation}\label{norm:trace}
 0\longrightarrow I\longrightarrow\pi_*O
   \xrightarrow{\operatorname{Tr}}O\longrightarrow 0
\end{equation}
on $X$ remains exact on $V$. Its extension class
$\eta=\partial(1)\in H^1(X,I)$ satisfies $\ell\eta=0$, since the
constant section $1$ upstairs has trace $\ell$. After pullback and
tensoring by $L_\varepsilon$ and a Tate twist, the boundary on a
class $x$ of even degree is $x\cup\eta$. This follows by tensoring
the connecting morphism $O\to I[1]$ by the coefficient sheaf and
composing with $x$. In particular we have an exact sequence
\begin{equation}\label{norm:obstruction}
 B_2(V_Y,L_\varepsilon)\xrightarrow{\pi_*} B_2(V,L_\varepsilon)
     \xrightarrow{\,\cup\eta\,} B_1(V,\mathcal L).
\end{equation}
Finite \'etale base change and the projection formula identify the
first map with trace. These assertions hold at every finite coefficient
level and pass to inverse limits by finiteness. The boundary commutes
with proper Gysin maps over $X$ by the projection formula.

We first realize the Chow norm of a class
$z\in e_\varepsilon\mathrm{CH}_1(X_E)$ such that
$\operatorname{cl}(z)$ is a trace. In this part we may enlarge $k$
by any degree prime to $2\ell$, replacing $E$ by its compositum with
the new field. The sign is preserved. A solution descends by
corestriction to the original $E$ and division by this degree.
In particular we can meet any nonempty geometric open condition
in an affine parameter space defined over $k$, since the open has
points over all sufficiently large extensions.

\subsection{Divisibility of the canonical class of the centre}
Write
\[
 z=e_\varepsilon\sum_i a_i(u_i)_*[C_i],\qquad a_i\in O,
\]
using the normalizations $u_i:C_i\to X_E$ of finitely many integral
curves in a representative. If $z=0$, take $w_0=0$ and go
directly to the last subsection. View the disjoint union $C$ of the
$C_i$ as a smooth projective curve over $k$ by composing the structure
maps with
$\operatorname{Spec}E\to\operatorname{Spec}k$. It has a map to $X$.
In $C_E$ each $C_i$ has its distinguished copy and all its conjugates,
kept disjoint even if their images coincide. Individual components
may have larger fields of constants.

We construct, after an allowed extension, a smooth projective curve
$D$ and a finite flat map $q:D\to C$ of degree $r$ prime to $\ell$
such that
\begin{equation}\label{norm:canonical}
                 K_D\in\ell\operatorname{Pic}(D)
\end{equation}
in the ordinary Picard group. We use additive notation for line
bundles. For odd $\ell$ choose $r>1$ prime to $\operatorname{char} k$
with $r\not\equiv 0,1\pmod\ell$, and choose $a$ with
$a(r-1)\equiv 1\pmod\ell$. For $A$ very ample and $n$ large let
\[
               L=-aK_C+\ell n A.
\]
Choose a section $s$ of $rL$ with nonempty reduced zero divisor on
each geometric component. This is a nonempty open condition by
separation of first jets and positivity of the degrees. The equation
$y^r=s$ in the total space of $L$ defines $D$. It is finite flat of
degree $r$, smooth by the simple zeros and the choice of $r$, and
integral over each geometric component by Eisenstein at a simple
zero. Adjunction gives
$K_D=q^*(K_C+(r-1)L)$, proving \eqref{norm:canonical}.

For $\ell=2$ take $q$ to be the identity. To prove
\eqref{norm:canonical}, work on each connected component over its
field of constants. By the Riemann--Mumford theorem
\cite[Theorem~5.1]{norm:BPS}, geometric theta characteristics
correspond equivariantly to quadratic refinements of the Weil pairing
on the geometric $2$-torsion of the Jacobian. Frobenius $\phi$
preserves this pairing. For any refinement $Q$, the linear form
$Q\circ\phi-Q$ vanishes on $\ker(\phi-1)$ and hence equals
$u\circ(\phi-1)$ for some linear form $u$, by extension from
$\operatorname{im}(\phi-1)$. Then $Q-u$ is invariant. The
corresponding line bundle class descends because the Brauer group
of the finite field is zero. Its square is canonical by injectivity
of restriction on Picard groups to the algebraic closure, from
Hilbert's Theorem~90. This also works in genus zero.

\subsection{Carrying the obstruction to a threefold}
Embed $D$ into $\mathbb P^m$ by the $\ell$th power of a very ample
line bundle, with $m$ large enough that $W=X\times\mathbb P^m$ has
dimension $n\geq4$. Use the map to $X$ to obtain a closed embedding
$D\hookrightarrow W$. On $W_E$ form the cycle
\[
 Z=e_\varepsilon\sum_i (a_i/r)[q^{-1}(C_i)]
\]
using the distinguished copies. The notation includes all components
if a preliminary extension has split a $C_i$. For
$u:W_E\to X_E$ and the hyperplane class $\xi$ on the second factor
we have $u_*Z=z$ and $u_*(\xi Z)\in\ell\mathrm{CH}_0(X_E)$ by the
choice of the embedding. Thus the projective bundle formula gives
\[
             Z=z\times[\mathrm{pt}]+\ell w\times[\mathbb P^1]
             \quad\text{in }\mathrm{CH}_1(W_E)
\]
for a zero-cycle class $w$ on $X_E$. Every multiple of $\ell$ is a
norm by $\pi_*\pi^*=\ell$. Taking an exterior product with the point
in the given cohomological trace for $z$ now shows that
$\operatorname{cl}(Z)$ is a trace as well, in the chosen summand
by projection.

Take a smooth geometrically integral complete intersection threefold
$j:P\hookrightarrow W$ containing $D$, with all intermediate sections
smooth. Here is the existence argument over the algebraic closure.
For a sufficiently high power of a very ample bundle, sections
vanishing on $D$ generate first jets away from $D$ and the conormal
fibres on $D$. Indeed, start with a twist generating the ideal of
$D$ and multiply by sections separating first jets. For $t$ equations,
$1\leq t\leq n-3$, the bad incidence at a given point off $D$
imposes $t$ values and a rank defect of codimension $n-t+1$.
At a point of $D$ the rank defect in the conormal space of dimension
$n-1$ has codimension $n-t\geq3$. These codimensions exceed the
dimensions of the respective strata, so a general tuple works for
all prefixes. Connectedness follows by weak Lefschetz at each step,
and an allowed extension supplies such a tuple. The cover $P_Y$ is
geometrically connected. Indeed, its class over $\bar k$ is the
restriction of the class of $W_Y$ in $H^1(\overline W,F)$. This
class is nonzero since $W\to X$ has a section, and stays nonzero by
weak Lefschetz.

Write $Z_P$ for the same weighted curve on $P_E$. We claim
\begin{equation}\label{norm:threefold}
  \operatorname{cl}(Z_P)\cup\eta=0\qquad\text{in } B_1(P,\mathcal L),
\end{equation}
using \eqref{norm:sign}. Its pushforward vanishes by
\eqref{norm:obstruction} on $W$. To see that
$j_*:B_1(P,\mathcal L)\to B_1(W,\mathcal L)$ is an isomorphism,
work at each level $\Lambda=O/\ell^b$. Arithmetic duality identifies
the dual map with
\[
 H^2(W,(\mathcal L^\vee\otimes\Lambda)(1))
 \longrightarrow H^2(P,(\mathcal L^\vee\otimes\Lambda)(1)),
 \qquad \mathcal L^\vee=\mathcal{H}om_O(\mathcal L,O).
\]
Indeed geometric duality pairs invariants with coinvariants in the
two opposite steps of Hochschild--Serre over a finite field. On
each geometric affine complement of dimension $a\geq4$, compactly
supported cohomology of the indicated lisse sheaf vanishes below
$a$ by duality and affine vanishing
\cite[Theorems~15.1 and~24.1]{norm:Milne}. Thus geometric restriction
is an isomorphism in degrees one and two, as required for arithmetic
degree two. Passing to the inverse limit on the Gysin side proves
the claim. This uses the actual dual of the trace kernel and allows
torsion in the integral cohomology.

\subsection{Realizing the norm on a surface}
Let $b:M=\operatorname{Bl}_D P\to P$ be the blowup. Write
$Z_P=\sum_j c_j[D_j]$ on $P_E$, where the $D_j$ are the disjoint
connected components of $D_E$. Let $i_j:E_j\hookrightarrow M_E$ and
$p_j:E_j\to D_j$ denote the exceptional divisors and their projections.
Put
\[
 T=\sum_j c_j E_j\in e_\varepsilon(\operatorname{Pic}(M_E)\otimes O),
 \qquad h_0=-K_M\in\operatorname{Pic}(M).
\]
The equality in the Chow group that we need is
\begin{equation}\label{norm:blowup}
       h_0 T=b^*Z_P-\sum_j c_j(i_j)_*p_j^*K_{D_j}.
\end{equation}
In fact, parametrizing lines in $N_j=N_{D_j/P_E}$ and writing
$\xi_j=c_1(\mathcal O_{E_j}(1))$, the excess bundle is
$p_j^*N_j/\mathcal O_{E_j}(-1)$. Excess intersection
\cite[Theorem~6.3]{norm:Fulton} and self-intersection give
\[
 b^*[D_j]=(i_j)_*(p_j^*c_1(N_j)+\xi_j),
     \qquad E_j^2=-(i_j)_*\xi_j .
\]
Now use $K_{M_E}=b^*K_{P_E}+\sum_j E_j$ and
$c_1(N_j)=K_{D_j}-K_{P_E}|_{D_j}$.

Via \eqref{norm:sign}, define
\[
        \beta=c_1(T)\cup\eta\in H^3(M,\mathcal L(1))[\ell].
\]
The last sum in \eqref{norm:blowup} is divisible by $\ell$ by
\eqref{norm:canonical}, also in its sign summand by applying
$e_\varepsilon$. Since $\ell\eta=0$, \eqref{norm:threefold} gives
$h_0\cup\beta=0$ in $H^5(M,\mathcal L(2))$. The cover $M_Y$ remains
geometrically connected, as is seen on the dense open off the centre.
By the vanishing assertion \ref{geom:kill} for $\ell=2$ or
\ref{tw:kill} for odd $\ell$,
after a further allowed extension there is a smooth projective
geometrically integral surface $S$ with a map $f:S\to M$ such that
\[
          f_*[S]=h_0+\ell H,\qquad f^*\beta=0
\]
for a divisor class $H$ over the new base field.

The trace sequence on $S$ now says that $c_1(f_E^*T)$ comes by trace
from $(S_Y)_E$. By the divisor isomorphism \ref{geom:pic} a preimage
is the class of a divisor with coefficients in $O$, and injectivity
in \ref{geom:pic} on $S_E$ implies that the norm of this divisor is
exactly $f_E^*T$. This applies component by
component over the respective fields of constants of $(S_Y)_E$.
Pushing forward to $P_E$ and using the projection formula shows that
\[
       b_*\big((h_0+\ell H)T\big)=Z_P+\ell b_*(HT)
\]
is a norm, since the exceptional fibres in
\eqref{norm:blowup} push forward to zero. The last multiple of $\ell$
is a norm. Pushing $Z_P$ to $W_E$ and then to $X_E$, descending
through the extensions and applying $e_\varepsilon$, we obtain
$w_0\in e_\varepsilon\mathrm{CH}_1(Y_E)$ with $\pi_*w_0=z$.

\subsection{Prescribing the class upstairs}
Let $v\in e_\varepsilon B_2(Y_E)$ be the prescribed class, with
$\pi_*v=\operatorname{cl}(z)$. Return to the original fields.
The exact sequence
\eqref{norm:trace} tensored by $L_\varepsilon$ gives, using
\eqref{norm:sign},
\[
 v-\operatorname{cl}(w_0)\in
 \operatorname{im}\big(B_2(X,\mathcal L)
                   \longrightarrow B_2(Y,L_\varepsilon)\big).
\]
Choose a preimage. By the Gysin generation assertions
\ref{geom:gysin} and \ref{tw:gysin} in their respective cases, it is
a finite sum of $g_*u$ with $g:S\to X$ a map from a smooth projective
surface over a finite extension of $k$ and
$u\in H^2(S,g^*\mathcal L(1))$. The pushforward includes the trace
for that extension.

For each term the image of $u$ in $H^2(S_Y,L_\varepsilon(1))$
has trace zero on $S$. On passing to $E$ by
\eqref{norm:sign}, the divisor isomorphism \ref{geom:pic} gives a
divisor class in the chosen summand on $(S_Y)_E$ whose norm on $S_E$
is zero. If the constant fields split on base change, we use the
isomorphism on all components together and apply $e_\varepsilon$
to their direct sum. Proper pushforward to $Y_E$ is compatible with
the map of coefficient sheaves $I\to\pi_*O$ by finite \'etale base
change. Adding the resulting cycles gives $w_1$ with
\[
            \pi_*w_1=0,\qquad
            \operatorname{cl}(w_1)=v-\operatorname{cl}(w_0).
\]
Then $w_0+w_1$ gives the pair $(z,v)$. This proves
Theorem~\ref{norm:etale}.\qed

%% file: marked-curves.tex
\section{Roots of the divisor of marked points}\label{ram:marked-section}

The following lemma will let us prescribe contact with the branch
divisor of a cover. The hypothesis concerns a zero-cycle on a surface.
The conclusion concerns a line bundle on a single curve through its
support. All cohomology in the hypothesis is arithmetic.

\begin{lemma}\label{ram:marked}
Let $D$ be a smooth projective geometrically integral surface over a
finite field $k$, let $H$ be very ample, and let $Z\subset D$ be a finite
reduced subscheme. Suppose that
\[
                         [Z]=0\quad\text{in }H^4(D,F(2)).
\]
For each sufficiently large $n$ there exist a finite extension $k'/k$
of degree prime to $2\ell$ and a smooth geometrically integral curve
$B\in |nH|_{k'}$ containing $Z_{k'}$ such that
\[
                  \mathcal O_B(Z_{k'})\in\ell\operatorname{Pic}(B).
\]
One can require the parameter of $B$ to lie in any prescribed nonempty
open subset of the linear system through $Z$ defined over $k$.
Conversely, such a root over an extension of degree prime to $\ell$
implies the displayed vanishing.
\end{lemma}

The converse follows by Gysin and trace. For $Z=\varnothing$ the
assertion follows from Bertini and Lang--Weil \cite{LangWeil}.
We prove the remaining case in several steps.

\subsection{The torsor of roots}
Write $P=\operatorname{Bl}_Z D$, let $\Theta$ be the sum of the exceptional
curves, and put $h=nH-\Theta$, suppressing the pullback of $H$.
With $\theta=c_1(\mathcal O_P(\Theta))$ modulo $\ell$, we have
\begin{equation}\label{ram:h-theta}
                         h\theta=0\quad\text{in }H^4(P,F(2)).
\end{equation}
Indeed, pushforward is an isomorphism in this degree by the blowup
formula, since $H^2(Z,F(1))=0$, and the product pushes forward to $[Z]$.

Let $U\subset |h|$ parametrize smooth members. Write $i:B\hookrightarrow
\bar P$ for a geometric fibre, with base extension understood when
using the geometric generic point as base point. Put $\Pi=\pi_1(U)$,
$\Pi_0=\pi_1(U_{\bar k})$, and put
\[
 \begin{split}
  T&=H^1(B,F(1)),\qquad
  K=\ker\big(i_*:T\longrightarrow H^3(\bar P,F(2))\big),\\
  R&=K\cap K^\perp,\qquad V=K/R.
 \end{split}
\]
The Gysin map is surjective by duality and weak Lefschetz, and
$K^\perp=i^*H^1(\bar P,F(1))$. We trivialize twists for geometric
pairings, writing $(\, ,\,)$ for the perfect alternating form on $T$.
By adjunction $\dim V$ tends to infinity with $n$, since $\dim K^\perp$
is fixed. We take $\dim V\geq 8$.

For large $n$, $h$ is very ample and a general pencil is Lefschetz.
Here and below, sections away from the marked points separate jets of
any fixed bounded length for $n$ sufficiently large. This follows by
Serre vanishing on the family of the corresponding finite subschemes,
including the fixed conditions at $Z$. At a marked point both first
derivatives must vanish for a member to contain the exceptional line,
a condition of codimension two. Otherwise the member meets that line
transversely in one point. Away from these lines the incidence of a
singular point imposes three linear conditions at a varying point of a
surface. Two singular points or a degenerate quadratic tangent cone
give codimension at least two in the parameter space. At an ordinary
node varying the constant term smooths the node. These counts also
apply in characteristic two, where the split node has equation $uv=0$.

For each geometric path from a smoothing of a single node, choose an
inertia element acting by the transvection
\[
                        s_\delta x=x+(x,\delta)\delta .
\]
Here $\delta$ is a vanishing cycle, called a root. The local equation
$uv=t$ gives the usual tame formula in every characteristic under
consideration. The roots span $K$ by \cite[Proposition~4.3.3]{WeilII}
with finite coefficients. Their directions form one orbit under
geometric monodromy by \cite[Theorem~5.2 and its proof]{Illusie}.
In particular every root has nonzero image in $V$. The geometric
group is topologically generated by the inertia groups with all paths,
by purity and simple connectedness of the parameter projective space.
Every singular member of a general pencil is irreducible. Indeed a
separating node has zero vanishing cycle, as follows from the
normalization and vanishing cycle sequences.

The classes of $\ell$-th roots of $\mathcal O_B(\Theta)$ form the
fibres of a finite \'etale torsor under the $\ell$-torsion of the
relative Jacobian. This follows from \eqref{ram:h-theta} on geometric
degrees and multiplication by $\ell$ on the relative Picard scheme.
Choosing an origin gives a cocycle $c:\Pi\to T$ for the action
$x\mapsto gx+c(g)$. We will use the following two identities.
\begin{equation}\label{ram:inertia}
 c(\gamma_\delta)=t_\delta\delta,\qquad
 i_*c(g)=g\lambda-\lambda\quad(g\in\Pi)
\end{equation}
for some $\lambda\in H^3(\bar P,F(2))$. In the first formula
$\gamma_\delta$ denotes the chosen inertia element. Labels include
the path, so different occurrences of a root may have different labels.

For the first assertion, pass to a strictly henselian trait transverse
to the locus of curves with a single node. On the irreducible nodal
fibre the Kummer class of the divisor is zero, since $H^2$ is detected
by degree on the normalization. By proper base change the class is zero
on the total space over this trait. Kummer gives a root there. Thus
$c$ is a coboundary on inertia, in particular zero on elements acting
trivially on $T$.

For the second assertion work over the function field $k(U)$. The
first Hochschild--Serre component of the Kummer class of
$\mathcal O_B(\Theta)$ is the class of the root torsor, up to the
choice of sign of the boundary map. Indeed, a geometric root $M$
trivializes the Kummer obstruction, and the differences of its conjugates
are $gM\otimes M^{-1}\in\operatorname{Pic}(B)[\ell]=T$.
Gysin to the constant surface sends the Kummer class to $h\theta=0$.
Gysin respects the filtration, and no differential enters
$E_r^{1,j}$ for $r\geq 2$. Thus the image of $[c]$ in
$H^1(k(U),H^3(\bar P,F(2)))$ is zero. The absolute Galois group of
$k(U)$ surjects onto $\Pi$, so inflation in degree one is injective.
This proves \eqref{ram:inertia}.

\subsection{The possible labels}
The restriction of $[c]$ to $\Pi_0$ is nonzero. For $\ell=2$ the
same holds for $[c]+[c_{\rm can}]$, where $c_{\rm can}$ is the
cocycle of theta characteristics. To see both assertions, take
$L=\Theta$, or, in the second case, $L=\Theta+K_P+h$. Adjunction
identifies the latter root torsor on the fibres. If its class (or that
for $\Theta$) vanished geometrically, a general pencil over $\bar k$
would have a rational root class over its generic point. The pencil
has a section from any base point, so the class is represented by a
line bundle there. Close a representing divisor on the regular total
space $a:\widetilde P\to\bar P$ of the pencil. All fibres are reduced
and irreducible, so for a divisor $A$ and a fibre $B_0$ we obtain
\[
                        a^*L\sim \ell A+mB_0.
\]
Intersecting with an exceptional section shows $\ell\mid m$.
Consequently $L$ is divisible by $\ell$ in $\operatorname{Pic}(\bar P)$
by pushforward. But it has degree $-1$ on each exceptional line of
$P\to D$, since $K_P+h$ comes from $D$. This is a contradiction.

The labels $t_\delta$ therefore cannot be the values of a single
linear functional on $K$. Such a functional would be $(x,-)$ for
some $x\in T$ and would make $c$ a single coboundary on all geometric
inertia groups. For $\ell=2$ we have a stronger exclusion.
For any quadratic refinement $q$ on $V$ and every
$(\mu,a)\in K^\vee\times F$, some labelled root satisfies
\begin{equation}\label{ram:exclude}
               t_\delta\ne \mu(\delta)+a\big(1+q(\bar\delta)\big),
\end{equation}
where $\bar\delta$ is the image of $\delta$ in $V$.
Indeed the pullback of $q$ to $K$ extends to a
quadratic refinement $Q$ of $T$, by changing an arbitrary refinement
by a linear functional. The Riemann--Mumford theorem
\cite[Theorem~5.1]{norm:BPS} identifies theta characteristics equivariantly
with these refinements. Translation by $u\in T$ adds $(u,-)$ to a
refinement. Since
\[
                    Q(s_\delta x)-Q(x)
                   =(1+Q(\delta))(x,\delta),
\]
the extra label $1+q(\bar\delta)$ is precisely the one for $c_{\rm can}$
with this origin. An equality for all labels would contradict the
nonvanishing just proved.

\subsection{Four vanishing cycles modulo two}\label{ram:four}
Suppose $\ell=2$, so the ground field has odd characteristic. To
apply Proposition~\ref{res:binary} for every large
$n$, we exhibit three distinct mutually orthogonal roots in $V$ and
a fourth root pairing to one with all three. The construction takes
place over $\bar k$.

At a point $p$ of $P$ off the exceptional locus choose parameters
$x,y$ and a member $s_3=0$ of $|h|$ with initial form $f_3=xy(x-y)$
at $p$. We can require its strict transform $C_0$ on blowing up $p$
to be smooth and geometrically integral. In fact $h-3E_p$ on that
blowup is very ample for large $n$, and after fixing its restriction
to $E_p$ the system is free to first order away from the exceptional
loci. At the old exceptional lines the first derivatives at the
original marks can still be chosen nonzero. The three prescribed
zeros on $E_p$ are simple. Bertini and connectedness give the assertion.
Weak Lefschetz on the blowup gives an injection
\begin{equation}\label{ram:ambient}
                     H^1(\bar P,F)\longrightarrow H^1(C_0,F).
\end{equation}

For $j=0,1,2$ lift a variable homogeneous form $f_j(x,y)$ of degree
$j$ to a section $s_j$ vanishing to order at least $j$ with that
degree $j$ term, linearly in its coefficients. Denote all six
coefficients by $\mathbf a$. Blow up $(p,0)$ in
$\bar P\times\mathbb A^1_t$, take the product with the coefficient
space, and take the strict transform of
\[
                       s_3+t s_2+t^2s_1+t^3s_0=0 .
\]
The fibre at $t=0$ consists of $C_0$ joined at the three marked
directions to the cubic
\begin{equation}\label{ram:cubic}
 E_{\mathbf a}:\quad
 f_3(X,Y)+Z f_2(X,Y)+Z^2 f_1(X,Y)+Z^3 f_0=0 .
\end{equation}
Indeed the equation on the exceptional plane is the initial cubic in
$x,y,t$. At the three intersections the smoothing parameter is $t$
times a unit, since the two components of the ambient special fibre
meet transversely and $f_3$ has three simple zeros on their intersection.

Start with $\mathbf a_*$ giving the triangle $XY(X-Y-Z)=0$.
Its three affine nodes are noncollinear. Varying the constant and
linear terms gives arbitrary values there. In the complete local
base at $(0,\mathbf a_*)$, their three smoothing parameters
$w_1,w_2,w_3$ together with $t$ are part of a regular system of
parameters. Indeed each node has local equation $uv=w_i$, and the
first order smoothing is evaluation of the perturbation at the node.
The central fibre has dual graph the complete graph on four vertices.
The three edges from $C_0$ to the lines form a spanning tree.

Take the three $\mu_2$-torsors trivial on the normalized components
with sign $-1$ across just one of the three edges of the triangle
and sign $+1$ elsewhere. Proper base change over the complete strictly
local base extends their classes uniquely to the family. Denote their
images on the geometric generic fibre by $\delta_1,\delta_2,\delta_3$.
We check their relation to the original linear system.

Over this complete strictly local base the relative singular locus
is proper and has finite closed fibre, hence is finite after
discarding the closed image of the locus of positive dimensional
fibres. It decomposes into its parts at the nodes. The equation
$uv=w_i$ gives a section over $w_i=0$ for the corresponding part.
At the generic point of $w_i=0$ only the corresponding node remains
and $t$ is invertible. On this divisor separate the two branches of
that node, by blowing up its section in the nodal family. In the
local form $uv=0$ this just separates the two branches. The resulting
family is proper and flat, as one sees on the two smooth branches
and away from the section. It has connected reduced central fibre since deleting that edge
leaves the graph connected, so its geometric generic fibre is connected
as well. The $i$-th torsor becomes trivial on this family by proper
base change. Its gluing sign along the two sections is still $-1$,
since the sign is locally constant. Thus the specialization on the
curve with one node is the nonzero graph class. For a smoothing of
an irreducible curve with one node, $H^1$ of the special fibre injects
into that of the smooth fibre with image the fixed hyperplane of the
transvection. Its radical is the graph line by normalization, hence
is the vanishing line. This proves that each $\delta_i$ is a root of
the original system.

The three classes on the central fibre are independent by the spanning
tree description, and their cup products vanish since they vanish
on every normalized component. They stay independent on the smooth
fibre. For clarity, specialization in degree one is injective for a
nodal smoothing over a trait, by the vanishing cycle sequence and
$R^0\Phi F=0$ at a node. Here one can map the complete local base
ring into a power series ring over a field with independent variables,
sending the regular parameters to those variables times the
uniformizer. The map is injective by looking at the initial form,
and all six nodes are smoothed to first order. This gives the desired
comparison with the geometric generic fibre, compatibly with cup
products. If a combination of the three classes came from
$H^1(\bar P,F)$, the same equality would hold on the central fibre.
Restriction to $C_0$ and \eqref{ram:ambient} would force the ambient
class to vanish. Thus their images in $V$ are still independent.

Now take $t$ as uniformizer over $K_0=\bar k(\mathbf a)$.
The generic cubic in \eqref{ram:cubic} is smooth and its Jacobian
has no nonzero rational point of order two over $K_0$. To check this,
such a point would extend over the entire smooth parameter open by
normality and finiteness of the \'etale group of points of order
dividing two. It would remain nonzero there. Consider over
$\bar k(A,B,C)$ the curve
\[
                         v^2=u^3+Au^2+Bu+C
\]
with independent coefficients. The polynomial on the right is
separable and irreducible, also in characteristic three, so the
Jacobian has no such point. Adjoin the coordinates of two independent
generic points of this curve. This extension is regular, so it creates
no such point. The line through the points meets the cubic in a third
distinct rational point. Taking the line as the line at infinity and
sending the three points to the three zeros of $f_3$ gives, after
scaling the equation, a smooth member of \eqref{ram:cubic} over that
field. This also proves generic smoothness and gives the contradiction.

In the smoothing over $K_0[[t]]$ let $L$ be the graph subspace for
the three intersections of $C_0$ with $E_{\mathbf a}$. It has dimension
two, and there is a residue Galois equivariant isometry
\begin{equation}\label{ram:two-pieces}
             L^\perp/L=H^1(C_0,F)\perp H^1(\bar E_{\mathbf a},F).
\end{equation}
Indeed the specialization image of $H^1$ of the nodal fibre has
radical $L$ and the indicated quotient, by normalization and the
cup product on the components. Its dimension is $\dim T-2$ by the
genus formula, so it is $L^\perp$.

In this description all three $\delta_i$ belong to $L^\perp$ and
have the same image $(0,\varepsilon)$ with $\varepsilon\ne 0$.
To see this, first keep $t=0$ and smooth the triangle by varying
$\mathbf a$. On the triangle each of the three signs gives the same
nonzero class in its graph cohomology. It stays nonzero on the smooth
cubic by the same specialization injection, and the restrictions to
$C_0$ remain zero. The two comparisons can be made over the common field
\[
            \operatorname{Frac}(\bar k[[\mathbf a-\mathbf a_*]])((t)),
\]
which contains both the fraction field of the completed local base
and $K_0((t))$. After identifying geometric fibres there, use the
decomposition group over $K_0((t))$. A residue Galois element moving
$\varepsilon$ exists by the assertion about points of order two.
Lift it to the decomposition group and denote its geometric monodromy
image by $g$. The vector $g\delta_1$ is a root, and
\[
                (\delta_i,g\delta_1)=(\varepsilon,g\varepsilon)=1
                \qquad (1\leq i\leq 3),
\]
since distinct nonzero vectors in a symplectic plane over $\mathbb F_2$
pair to one. This gives the four required roots.

\subsection{Translations in the torsor}
Let $\Gamma$ be the geometric group on $V$. Its representation is
absolutely irreducible. Over any extension of $F$, a nonzero invariant
subspace contains a vector pairing nontrivially with a root. Subtract
its transform under the corresponding transvection, and use the
single orbit of directions and spanning.

For odd $\ell$ we will use $H^1(\Gamma,V^\vee)=0$. In fact
$\Gamma=\operatorname{Sp}(V)$. Call a direction available if all
transvections $x\mapsto x+a(x,v)v$ along it are in the group.
Root directions are available by taking powers since $F$ is a prime
field. Two nonorthogonal roots give the full symplectic group on
their plane, fixing its orthogonal complement. Suppose we have this
group on a proper nondegenerate $W$. There is a root $u+b$ with
$0\ne u\in W$ and $0\ne b\in W^\perp$, since otherwise the roots
would split into orthogonal orbits. As $-u+b$ is also available,
\[
                      s_{u+b}s_{-u+b}s_u^{-2}=s_b^2
\]
makes $b$ available. Choose another root $v+b'$ with $v\in W$,
$b'\in W^\perp$ and $(b,b')\ne 0$. The same argument, or the root
itself when $v=0$, gives $b'$. We have both symplectic groups on
$W$ and $\langle b,b'\rangle$. Acting on $u+b$ gives every mixed
direction, so transvections generate the full symplectic group on
their orthogonal sum. Induction proves the claim. Subtracting a
coboundary so that a cocycle vanishes at the central element $-1$,
and commuting with it, gives the claimed vanishing in degree one.

For every prime $\ell$ and all $x\in T$ we now prove
\begin{equation}\label{ram:orbit}
                 x+K\subset\{gx+c(g):g\in\Pi_0\}.
\end{equation}
Adjoin a symplectic plane with basis $e,f$, $(f,e)=1$, orthogonal
to $T$. For each labelled inertia element use the transvection in
the extended root $\widehat\delta=\delta+t_\delta e$. Let
$\widehat G$ be the group they generate. On $f+x$ a word induces,
modulo $Fe$, the original affine action on $x$. The extended roots
span $\widehat K=K\oplus Fe$, because otherwise the labels would
be linear on $K$. Its radical is $\widehat R=R\oplus Fe$.
The extended roots are stable under the generating transvections.
Indeed, conjugating inertia by a geometric word with affine action
$(g,c(g))$ sends its root and label to
$g\delta$ and $t_\delta-(c(g),g\delta)$, respectively. This is
exactly the action of the extended word, by pairing with the
transform of $f$.

Let $N$ be the kernel on $V$ of $\widehat G$. On $\widehat K$ its
elements act by adding maps $V\to\widehat R$, since the radical is
fixed pointwise. These maps form a $\Gamma$-submodule of
$\operatorname{Hom}(V,\widehat R)$, necessarily
$\operatorname{Hom}(V,R_0)$ for a subspace $R_0\subset\widehat R$.
Indeed the ambient module is a direct sum of copies of the absolutely
simple module $V^\vee$, and $F$ is prime. We claim
\begin{equation}\label{ram:R0}
               e\in R_0,\qquad \dim(\widehat R/R_0)\leq 1 .
\end{equation}
Take a functional on $\widehat R$ killing $R_0$ and extend it to
$\tau\in\widehat K^\vee$. For odd $\ell$ the differences $g\tau-\tau$
factor through a cocycle of $\Gamma$ with values in $V^\vee$, since
$N$ fixes $\tau$. The vanishing just proved lets us change $\tau$
by a functional from $V$ to make it invariant. Every extended root
is a transvection difference of two vectors in $\widehat K$, since
its image in $V$ is nonzero. Thus an invariant functional is zero,
so $R_0=\widehat R$ in this case.

For $\ell=2$, two extended roots with the same image in $V$ give
a product of transvections in $N$. On $\widehat K$ its difference
from the identity is their difference times pairing with their
common image. Hence $\tau$ has equal values on these roots. They
give a function $\psi$ on the roots of $V$ with
$\psi(v+w)=\psi(v)+\psi(w)$ when $(v,w)=1$, by stability of the
extended roots. By Proposition~\ref{res:binary} and Section~\ref{ram:four},
\[
                         \psi(v)=\nu(v)+a(1+q(v))
\]
for a linear functional $\nu$ and $a\in F$. If $\tau(e)=1$, this
contradicts \eqref{ram:exclude}. If $\psi$ is linear, $\tau$ is
pulled back from $V$ since the extended roots span $\widehat K$.
Thus the annihilator of $R_0$ in $\widehat R^\vee$ kills $e$ and
injects into the space of labels modulo linear functions, of
dimension at most one. This proves \eqref{ram:R0}.

Fix $y=f+x$. The map
\[
            N\longrightarrow \widehat K/R_0,\qquad
               n\longmapsto ny-y\bmod R_0
\]
is additive and its image is stable under $\widehat G$. Indeed
$N$ acts trivially on the quotient, and changing $y$ by a vector
in $\widehat K$ leaves the map unchanged. If $n$ adds
$u\mapsto(\bar u,v)b$ on $\widehat K$, with $b\in R_0$, then
$ny-y$ projects to $(y,b)v$ in $V$, by pairing $ny$ with $nu$.
Taking $b=e$ shows that the image surjects onto $V$. By
\eqref{ram:R0} a proper image would be an invariant hyperplane
with trivial quotient, giving a nonzero invariant functional on
$\widehat K$. We have already seen that none exists.

Finally take lifts $n,n'$ of the two maps
\[
       u\longmapsto(\bar u,v)e,\qquad
       u\longmapsto(\bar u,v')b,\qquad (v,v')=1,\quad b\in R_0 .
\]
Their actions commute on $\widehat K$. The projections of their
differences on $y$ are $v$ and $(y,b)v'$, so subtraction gives
\[
                       n'ny-nn'y=b+(y,b)e .
\]
Both maps fix $\widehat R$ pointwise, hence $(nn')^{-1}n'n$ adds
this vector to $y$. This also works after any previous move of $y$.
We can therefore correct all remaining differences in $R_0$ modulo
$Fe$. This proves \eqref{ram:orbit}.

\begin{proof}[Conclusion of the proof of Lemma~\ref{ram:marked}]
Lift $-\lambda$ in \eqref{ram:inertia} to $x\in T$. For any lift
$\phi\in\Pi$ of arithmetic Frobenius,
$\phi x+c(\phi)-x\in K$. By \eqref{ram:orbit} we can multiply
$\phi$ on the left by a geometric element so that its affine action
fixes $x$. Let $g$ denote the resulting element of the finite affine
image and let $m$ be its order. On the associated Galois cover of
the prescribed open, choose a geometric component and twist its
descent by $g^{-1}$. Indeed, with a right deck action one may choose
the component so that arithmetic Frobenius sends it to its translate
by $g$. The twisted component is geometrically integral, so
Lang--Weil supplies points over $k_a$ for all sufficiently large
$a\equiv 1\pmod{\operatorname{lcm}(m,2\ell)}$. Their images have
Frobenius conjugate to $g^a=g$. The resulting fixed root class is
represented by a line
bundle since the Brauer group of a finite field is zero. Blowing
down gives a smooth curve, as the chosen member meets each exceptional
line transversely once, and $\Theta$ cuts out $Z$ on it.
\end{proof}

%% file: branched-norms.tex
\section{Norms for ramified covers}\label{ram:section}

\begin{theorem}\label{ram:branched}
Let $\pi:Y\to X$ be a finite flat map between smooth projective
geometrically integral varieties of dimension $d\geq 1$ over a finite
field $k$. Let $\mathcal G$ be a finite \'etale $k$-group scheme with
geometric group $C_\ell$ on which Frobenius acts by inversion, where
$\ell\ne\operatorname{char} k$. Suppose that $\pi$ is a
$\mathcal G$-torsor off a smooth divisor $D$ and is totally ramified
along $D$. The divisor may be empty or disconnected. Then
\begin{equation}\label{ram:fiber}
 \mathrm{CH}_1(Y)\otimes O\longrightarrow
 (\mathrm{CH}_1(X)\otimes O)\times_{B_2(X)}B_2(Y),\qquad
 w\longmapsto(\pi_*w,\operatorname{cl}(w))
\end{equation}
is surjective. For odd $\ell$ this also holds over $k_2$, both on the
whole groups and on each eigenspace for $\operatorname{Gal}(k_2/k)$.
In particular the pushforward on the kernels of the arithmetic cycle
maps is surjective in all these cases.
\end{theorem}

We will construct a smooth projective variety $Q$ over $X$ and an
\'etale $\mathcal G$-torsor over $Q$ mapping to the given cover. We
first move curves so that their pullbacks to $Y$ become \'etale after
normalization. This step only needs the mod $\ell$ restriction of
their sum to the branch divisor.

\subsection{Moving into transverse position}

\begin{lemma}\label{ram:move}
Suppose $X$ is smooth projective geometrically integral of dimension
$d\geq 2$ over a finite field, and $D\subset X$ is a smooth divisor.
For each $z\in\mathrm{CH}_1(X)/\ell$ there is a finite extension
of degree prime to $2\ell$ over which the pullback of $z$ is
represented by a smooth geometrically integral embedded curve
transverse to $D$.
\end{lemma}

\begin{proof}
For $d=2$ take a Cartier divisor representing the class, add a
sufficiently large multiple of $\ell$ times a very ample divisor,
and take a general member. For $d\geq 3$ write a representative
as $\sum a_i[C_i]$ with distinct integral curves. Embed the disjoint
union $L$ of their normalizations into a projective space and use the
graph to embed $L$ in
\[
               M=X\times\mathbb P^m,\qquad N=\dim M=d+m.
\]
The curve $L$ is smooth over the perfect base field. Write
$D_M=D\times\mathbb P^m$. Cut out a surface $S$ by $N-2$ general
hypersurfaces of sufficiently high degree through $L$, in a fixed
projective embedding of $M$. Write $r:S\to X$ for the projection.

We record the dimension estimates for this construction over an
algebraic closure. Off $L$, sections of the twisted ideal of $L$
separate first jets and values at two distinct points. Along $L$
they generate the conormal space. These assertions hold uniformly
by global generation after twisting and separation of first jets by
a further very ample factor. Thus $S$ is smooth off $L$, and along
$L$ the failure of $N-2$ conormal vectors in dimension $N-1$ to be
independent has codimension two. Connectedness of ample complete
intersections gives geometric integrality. The curve $S\cap D_M$
is smooth off $L$ by the same incidence count. Even if a component
of $L$ lies in $D_M$, the general tangent plane of $S$ along it
contains its tangent line and has another direction transverse to
$D_M$ at a general point. Thus $S\cap D_M$ has only finitely many
singular points.

At a point off $L$, conditional on belonging to $S$, a general
tangent plane meets the kernel of the projection nontrivially in
codimension $d-1$ in the Grassmannian. Consequently the locus where
$dr$ drops rank has dimension at most $3-d$ off $L$. It is finite
also on $L$, since normalization is an isomorphism over a dense open
of each curve and the second tangent direction can be chosen freely
there. The pairs of distinct geometric points in $S$ with the same
image in $X$ have dimension at most one. Indeed, for both points
off $L$ the bound is
\[
                      d+2m-2(N-2)=4-d.
\]
For just one point on $L$ the bound is $1+m-(N-2)=3-d$.
For both points on $L$ there are only finitely many pairs, since the
curves are distinct and normalization is generically an isomorphism.
A positive dimensional fibre would give a family of pairs of dimension
at least two, hence $r$ is finite.

On $S$ use the Cartier divisor $A_0$ given by the components of $L$
with the original coefficients. Take a general member $A'$ of
$|A_0+\ell uH|$ for $H$ very ample on $S$ and $u$ sufficiently large.
It is smooth and geometrically integral, avoids the finite bad loci
above, and meets $S\cap D_M$ transversely. For each of the pairs
just considered, containing both points imposes two independent
conditions. Therefore $r$ is injective on the geometric points of
$A'$ and injective on its tangent spaces. It restricts to a closed
immersion, since every nonempty geometric fibre of the finite map
is then a single reduced point, and Nakayama's lemma applies. Its
image represents the desired class by pushforward and is transverse
to $D$. All the general choices are made successively in nonempty
opens of affine or projective spaces. They can be made over extensions
of degree prime to $2\ell$, by Lang--Weil.
\end{proof}

\subsection{Prescribing contact orders}

\begin{lemma}\label{ram:contact}
Let $X,D$ be as in Lemma~\ref{ram:move}. If
$z\in\mathrm{CH}_1(X)\otimes O$ has arithmetic class restricting to
zero in $H^{2d-2}(D,F(d-1))$, then after an extension of degree
prime to $2\ell$ its reduction modulo $\ell$ is a difference of two
smooth geometrically integral curves $C$ on $X$ such that
\begin{equation}\label{ram:divisible}
              C\not\subset D,\qquad D|_C\in\ell\operatorname{Div}(C).
\end{equation}
\end{lemma}

\begin{proof}
Take a representative $A$ modulo $\ell$ as in Lemma~\ref{ram:move}
and put $Z=A\cap D$. This is a reduced zero-cycle with zero mod
$\ell$ arithmetic class on $D$. We construct a smooth geometrically
integral surface $S$ containing $A$ for which $D_S=S\cap D$ is a
smooth curve and $\mathcal O_S(A)|_{D_S}$ has an $\ell$-th root.
When $d=2$ take $S=X$ and use the Kummer injection
$\operatorname{Pic}(D)/\ell\hookrightarrow H^2(D,F(1))$.

For $d\geq3$ take a smooth complete intersection threefold $P$
containing $A$, with $D_0=P\cap D$ smooth. Use $P=X$ for $d=3$.
One can take successive general sections of high degree through $A$.
Off $A$ this is Bertini. On $A$ the conormal space at each cut
has rank at least three, and at $Z$ transversality is preserved
because $T A$ is transverse to $D$. The arithmetic class of $Z$ on
$D_0$ is zero as well. Indeed the pushforward to $D$ on the
cohomology groups of zero-cycles is an isomorphism, dual to the
isomorphism on $H^1(-,F)$ given by weak Lefschetz in geometric
degrees zero and one and Hochschild--Serre.

Fix $H$ very ample on $P$ and choose a common sufficiently large $n$.
By Lemma~\ref{ram:marked} on each connected component of $D_0$ over
its field of constants, we can take a smooth divisor
\[
                  D_S\in |nH|_{D_0},\qquad Z\subset D_S,\qquad
                  \mathcal O_{D_S}(Z)\in\ell\operatorname{Pic}(D_S)
\]
after a single extension of the current ground field of degree prime
to $2\ell$. To check this, let a component have constant degree $c$
and let the lemma use an extension of degree $b$ over those constants.
Over an extension of the ground field of degree $a$ the new field
on each component has relative degree $a/\gcd(a,c)$ over the old
constants. We need $b\mid a/\gcd(a,c)$. Take $a$ to be the part
prime to $2\ell$ of the least common multiple of the products $bc$
for all components, and use the conjugate choices on the resulting
components.

The chosen equation lifts to an equation of a surface $S$ through
$A$ by Serre vanishing applied to
\[
 0\longrightarrow\mathcal I_A(nH-D_0)\longrightarrow
 \mathcal I_A(nH)\longrightarrow\mathcal I_{Z,D_0}(nH)\longrightarrow0 .
\]
Smoothness on $D_S$ follows from the prescribed restriction. On
$A-Z$ the differences of lifts generate the conormal space of rank
two, and away from $A\cup D_0$ they separate first jets. Thus a
general lift is smooth everywhere. Ample connectedness gives geometric
integrality, and $A$ is Cartier on $S$ with the required restriction.

Take a very ample line bundle $M$ on $S$. For large $u$ use the
two line bundles $M^{\ell u}(A)$ and $M^{\ell u}$. On $D_S$ each
is the $\ell$-th power of a line bundle that is very ample for
large $u$. Choose a section of each root with simple zeros and
prescribe its $\ell$-th power as the restriction of the corresponding
section on $S$. Such lifts exist by Serre vanishing. At every
prescribed zero the vanishing of the normal derivative excludes
a proper affine hyperplane of lifts, since the bundle of differences
after subtracting $D_S$ is globally generated. The finitely many
hyperplanes can be avoided simultaneously, regardless of the number
of zeros. Off $D_S$ first jets are free, so a general lift cuts out
a smooth curve, geometrically integral by connectedness. These open
conditions again require only extensions of degree prime to $2\ell$.
The two curves satisfy \eqref{ram:divisible} and their difference
on $S$ is linearly equivalent to $A$.
\end{proof}

\subsection{A free auxiliary action}
We return to Theorem~\ref{ram:branched}. When $D$ is empty use
Theorem~\ref{norm:etale}, and when $d=1$ use the fundamental classes.
Assume $D\ne\varnothing$ and $d\geq2$. We tensor Chow groups with $O$
throughout the proof. As in the \'etale case write $E=k$ for
$\ell=2$ and $E=k_2$ for odd $\ell$.

The action on the complement extends to $Y$ by normalization.
Strictly locally along $D$, with equation $u=0$ for $D$, the map
is given by
\[
                                w^\ell=u.
\]
Indeed the regular strictly henselian local ring is factorial, and
so is its localization at $u$. Kummer theory on the complement
therefore gives $w^\ell=u^a$ up to units and $\ell$-th powers.
The units in the local ring have $\ell$-th roots, and total
ramification gives $a\ne0\bmod\ell$. Changing the generator and
normalizing gives the asserted equation. In particular
$D'=(\pi^{-1}D)_{\rm red}\simeq D$, with $\pi^*D=\ell D'$.
If $\operatorname{cl}(z)=\pi_*v$ over $E$, its mod $\ell$ restriction
to $D_E$ vanishes. In fact the Gysin map from $H^1(D_E,F)$ pulled
back to $Y_E$ is zero. By purity the pullback on cohomology with
supports is multiplication by $\ell$ under the identification with
$D'_E$, as is seen on the local fundamental class from $u=w^\ell$.
Arithmetic duality and the projection formula give the assertion.

After a sufficiently large extension $k'/k$ of degree prime to
$2\ell$ we can choose a smooth projective geometrically integral
fourfold $Z_0$ with a free action of $\mathcal G$ and a linearized
hyperplane bundle. For its construction take five copies of the
regular representation, with $N=5\ell$ coordinates. Over $\bar k$
use the character functions as bases. Frobenius permutes the
associated coordinates, with the permutation accounting for its
actions on both the group and the roots of unity. Choose pairwise
distinct $b_i$ permuted in the same way by Frobenius over $k'$.
This is possible by taking distinct orbits of the required lengths
in the algebraic closure of a sufficiently large finite field.
The equations
\begin{equation}\label{ram:free}
             \sum_{i=1}^N b_i^j x_i^\ell=0,\qquad 0\leq j<N-5 ,
\end{equation}
are defined over $k'$ and invariant. Every point has at least $N-4$
nonzero coordinates by the Vandermonde determinant. The Jacobian has
rank $N-5$ there, and $N-4>5$ excludes every fixed projective
eigenspace of a nonidentity group element. Thus the complete
intersection is smooth of dimension four, geometrically connected
by ampleness, with the claimed free action. Weak Lefschetz gives
\begin{equation}\label{ram:low}
 H^1(\bar Z_0,J)=H^3(\bar Z_0,J)=0,\qquad
 H^2(\bar Z_0,J(1))=J h
\end{equation}
for the hyperplane class $h$, and likewise at each finite coefficient
level.

For now replace $k$ by $k'$ and $E$ by $Ek'$. The odd degree preserves
the inversion action and for odd $\ell$ the new quadratic involution
restricts to the original one. Form
\[
 Y\times Z_0\xrightarrow{q}Q=(Y\times Z_0)/\mathcal G
               \xrightarrow{\rho}X,\qquad W=Z_0/\mathcal G ,
\]
using the diagonal action. The map $q$ is a geometrically connected
\'etale $\mathcal G$-torsor, and $Q$ and $W$ are smooth projective
geometrically integral. The hyperplane bundle descends to $Q$,
where its class is again denoted by $h$. Over $X-D$ the fibres of
$\rho$ are twists of $Z_0$, and $(Q\times_XD)_{\rm red}=D\times W$.

\subsection{Lifting the Chow class to the quotient}
We work over $E$, leaving the base change implicit. Suppose
$\operatorname{cl}(z)=\pi_*v$. We claim that $z=\rho_*z_0$ for some
$z_0\in\mathrm{CH}_1(Q)$. A smooth geometrically integral variety
over a finite field has a zero-cycle of degree one by Lang--Weil
over two large coprime degrees. Fix such a cycle $\xi$ on $Z_0$
defined over $k$. Every multiple $\ell z'$ lifts, by taking
$q_*(\pi^*z'\times\xi)$.

By Lemma~\ref{ram:contact} it remains to lift the fundamental class
of a curve $C$ satisfying \eqref{ram:divisible}. We can do this over
the further extension of $E$ in that lemma, then trace the resulting
Chow lift back to $E$ and divide by the extension degree.
The normalization $C'$ of $C\times_X Y$ is an \'etale
$\mathcal G$-torsor over $C$, possibly disconnected. Indeed, in the
local equation for the cover, the order of $u|_C$ is a multiple
of $\ell$. Dividing $w$ by the appropriate power of a uniformizer
leaves an equation taking an $\ell$-th root of a unit. Form the
smooth projective variety
\[
                  f:T=(C'\times Z_0)/\mathcal G\longrightarrow C .
\]
It maps to $Q$ over $X$. In the Leray spectral sequence for
$J(1)$ the edge map
\[
                  H^3(C,J(1))\longrightarrow H^3(T,J(1))
\]
is injective. The incoming differential from $(1,1)$ is zero by
\eqref{ram:low}, and the one from $(0,2)$ is zero because the
descended hyperplane class lifts all of $H^0(C,R^2f_*J(1))=J$.
Arithmetic duality gives a surjection $B_2(T)\to B_2(C)=O$.
By Theorem~\ref{main:surj} a cycle on $T$ realizes a lift of the
generator. Its pushforward to $C$ equals $[C]$ since the cycle
map on a geometrically integral curve is an isomorphism in this
degree. This gives the required Chow lift to $Q$.

\subsection{Adjusting the arithmetic class}
We show, still over $E$, that
\begin{equation}\label{ram:vertical}
 \operatorname{cl}\big(\ker[\mathrm{CH}_1(Q)\xrightarrow{\rho_*}
                        \mathrm{CH}_1(X)]\big)
       =\ker[B_2(Q)\xrightarrow{\rho_*} B_2(X)] .
\end{equation}
Let $\alpha\in H^3(Q,J(1))$ annihilate the left hand side. First
restrict to $D\times W$. The projection onto $D$ admits a common
section on Chow groups and on $B_2$, by exterior product with a
zero-cycle of degree one on $W$ and its class. Consequently every
element of the kernel on $B_2$ for this projection is represented
by a cycle in the Chow kernel. Indeed, take a representative by
Theorem~\ref{main:surj} and subtract the image under the section
of its pushforward. These cycles map to the kernel in
\eqref{ram:vertical}. By duality $\alpha|_{D\times W}$ is pulled
back from $H^3(D,J(1))$. This argument applies component by component
over the respective fields of constants.

For $\Lambda=\mathbb Z/\ell^r$ consider on $X$ the triangle
\[
 \Lambda(1)\oplus\Lambda[-2]\xrightarrow{(1,h)}
                  R\rho_*\Lambda(1)\longrightarrow\mathcal B_r
                  \longrightarrow .
\]
The arrows into the direct image are pullback and cup product with
$h$. By \eqref{ram:low} and proper base change, $\mathcal B_r$ has
zero cohomology sheaves through degree three on $X-D$. Localization
with compact supports gives an injection
\[
           \mathbb H^3(X,\mathcal B_r)\hookrightarrow
           \mathbb H^3(D,\mathcal B_r|_D).
\]
Represent $\alpha$ and the class on $D$ at a common finite level,
increasing it until the asserted restriction equality holds there.
By proper base change over $D$ we may compute with $D\times W$,
since nilpotents do not affect \'etale cohomology. The image of
$\alpha$ in the right hand group vanishes and hence so does its
image on the left. The triangle gives, on passing to $J$,
\[
                    \alpha=\rho^*a+h\cup\rho^*b,\qquad
          a\in H^3(X,J(1)),\quad b\in H^1(X,J).
\]
For every closed point $x$ of $X-D$ all one-cycles on the fibre
$Q_x$ push forward to zero on $X$. By Theorem~\ref{main:surj}
and duality, $\alpha|_{Q_x}=0$. By \eqref{ram:low} and
Hochschild--Serre, cup product with $h$ identifies
$H^1(k(x),J)$ with $H^3(Q_x,J(1))$. Since $a|_x=0$, we have
$b|_x=0$ for all such $x$. Chebotarev gives $b=0$. We have thus
identified the annihilator with $\rho^*H^3(X,J(1))$. Both sides
of \eqref{ram:vertical} are submodules of the finitely generated
$O$-module $B_2(Q)$ and hence closed. Duality proves the equality.

\begin{proof}[Conclusion of the proof of Theorem~\ref{ram:branched}]
Take a pair $(z,v)$ over $E$. The pushforward to $X$ of
$q_*(v\times\operatorname{cl}(\xi))$ equals $\operatorname{cl}(z)$.
By \eqref{ram:vertical} we may arrange
\[
              \rho_*z_0=z,\qquad
              \operatorname{cl}(z_0)=q_*(v\times\operatorname{cl}(\xi)).
\]
If a sign is prescribed for odd $\ell$, apply the corresponding
projector to $z_0$. Both equalities persist because $\xi$ is defined
over $k$. Apply Theorem~\ref{norm:etale} to $q$ with the prescribed
class $v\times\operatorname{cl}(\xi)$ and Chow image $z_0$.
Project the resulting cycle to $Y$. Its pushforward to $X$ is $z$
and its class on $Y$ is $v$. Trace back from the extension used for
\eqref{ram:free} and divide by its degree, a unit in $O$. This
commutes with the sign projectors. For odd $\ell$ the positive
eigenspace gives the result over $k$ by restriction and trace divided
by two. Taking $v=0$ gives the assertion about kernels.
\end{proof}

%% file: separation.tex
\section{Separating the branch divisors}\label{tower:sep-section}

The degree of a change of constants matters when Frobenius acts by
inversion.  We use only extensions of odd degree and keep a boundary
throughout, since the next cover in a tower may have additional
ramification.

\begin{proposition}\label{tower:separation}
Let $P$ be smooth, projective and geometrically integral over a finite
field $\kappa$ of characteristic $p\ne\ell$.  Let $D$ be a strict normal
crossings divisor on $P$, and let $V\to P-D$ be a geometrically
connected torsor under a finite \'etale $\kappa$-group scheme
$\mathcal G$ of order $\ell$.  There exist an extension
$\kappa'/\kappa$ of degree prime to $2\ell$ and a projective dominant
generically finite map $h:P'\to P_{\kappa'}$ of degree prime to $2\ell$,
with $P'$ smooth, projective and geometrically integral over $\kappa'$,
such that the following hold.
\begin{enumerate}
\item The normalization $q:Y'\to P'$ in the generic pullback of $V$
is finite flat, with $Y'$ smooth and geometrically integral.  Its reduced
branch divisor $R$ is smooth, possibly empty.  The map is totally
ramified along $R$ and is a $\mathcal G_{\kappa'}$-torsor elsewhere.
\item There is a strict normal crossings divisor $D'$ containing $R$
and the inverse image of $D$ such that $(q^{-1}D')_{\rm red}$ is also
a strict normal crossings divisor.
\end{enumerate}
\end{proposition}

\begin{proof}
We allow a smooth divisor to be disconnected.  In a strict normal
crossings divisor the irreducible components are smooth and all their
intersections are transverse.  In particular, distinct geometric
components of a single irreducible component are disjoint.

\smallskip
\noindent\emph{Ramification coefficients.}
Over $\bar\kappa$ identify $\mathcal G$ with $\mu_\ell$.  The generic
torsor is represented by $b\in\bar\kappa(P)^\times$ modulo $\ell$-th
powers.  For a geometric component $E$ of $D$ put
$a_E=\operatorname{ord}_E(b)\bmod\ell$.
On a strictly henselian local ring at a geometric point, with boundary
parameters $t_E$, the equation on the complement has the form
\begin{equation}\label{tower:kummer}
                 z^\ell=u\prod_E t_E^{a_E},
\end{equation}
where we use integer representatives and $u$ is a unit.  Indeed, the
ring is regular and factorial, as is its localization obtained by
inverting the parameters.  The Kummer sequence on that localization
gives the asserted equation, and the valuations identify its exponents.
Thus the ramified components are exactly those with $a_E\ne0$.
Changing the identification multiplies all coefficients by a common
scalar in $\mathbb F_\ell^\times$.  Since the torsor descends, the same
holds when all the components are simultaneously conjugated by an
element of $\operatorname{Gal}(\bar\kappa/\kappa)$.

\smallskip
\noindent\emph{Changing one ramification index.}
On the current smooth model, let $A$ be a smooth union of boundary
components and let $r$ be a positive integer prime to $2p\ell$.
We can multiply the coefficients along all components of $A$ by $r$,
leaving the coefficients along the other old components unchanged.
We only need this operation if $r>1$ and $m=\dim P\ge2$.

Fix a very ample divisor $H$.  For $n$ sufficiently large, choose
smooth geometrically integral divisors
\[
       H_j\in |rnH-A|,\qquad 1\le j\le m,
\]
which together with the old boundary have strict normal crossings.
Over the algebraic closure the choices form a nonempty open in a
product of projective spaces by successive applications of Bertini
to the ambient variety and the finitely many strata.  Such an open
has points over every sufficiently large finite extension, so we may
take the extension degree prime to $2\ell$.  At each point of $A$ some
$H_j$ misses the point, since $m+1$ transverse divisors have empty
intersection.

For each $j$ take the $r$-th root of the section with divisor $A+H_j$
in the $r$-th tensor power of $\mathcal O(nH)$.  Normalize in the
compositum of the resulting function fields.  Even over $\bar\kappa$,
the successive degrees are all $r$.  At the generic point of $H_j$
the previous extensions are unramified, and the new equation is
Eisenstein there in a local trivialization.  This proves geometric
integrality and gives degree $r^m$.

Locally on a strictly henselian ring all unit factors have $r$-th
roots.  At a point of $A$, the equation for a missing $H_j$ supplies
the root of a parameter for $A$.  Dividing the other roots by this
one supplies the roots of the parameters for the $H_i$ through the
point.  Off $A$ only the latter roots are needed.  On each local
branch the resulting ring is obtained by replacing distinct regular
parameters by their $r$-th roots.  This ring is finite free and regular,
so it gives the normalization there.  The reduced inverse image of
each smooth divisor in the enlarged boundary is smooth, and the whole
reduced boundary has strict normal crossings.  The indices on $A$
and on the remaining old components are respectively $r$ and one.
The $H_j$ have coefficient zero for the pulled back torsor.

\smallskip
\noindent\emph{Removing the intersections.}
List the irreducible ramified divisors $D_i$ over the original field
$\kappa$.  Form the finite list of triples $(i,j,Z)$ with $i<j$ and
$Z$ a connected component over $\kappa$ of $D_i\cap D_j$.
For one geometric component of $Z$ take the ordered pair of coefficients
$(a_i,a_j)$ of the two branches through it.  All geometric components
of $Z$ are conjugate, so the ratio $a_j/a_i$ is well defined for this
triple.

Track each $D_i$ by taking reduced inverse images under finite maps
and strict transforms under blowups.  Write $A_i$ for the current
divisor so obtained.  We maintain the following properties.  Each
$A_i$ is smooth, the ramification is supported on their union, and
there is a single $c_i\in\mathbb F_\ell^\times$ multiplying the
original coefficients on all branches of $A_i$.  Initially $c_i=1$.
The operation just described with $A=A_i$ replaces $c_i$ by $rc_i$
and preserves the other properties.

Process one triple at a time.  The part of $A_i\cap A_j$ lying over
$Z$ is open and closed in this intersection.  Skip the triple if
this part is empty.  Otherwise choose $r$ prime to $2p\ell$ with
\[
                   rc_i a_i+c_j a_j=0\quad\text{in }\mathbb F_\ell.
\]
For $\ell=2$ take $r=1$.  For odd $\ell$ this follows by the Chinese
remainder theorem.  Apply the operation to the whole of $A_i$ and
then blow up the entire part of the new $A_i\cap A_j$ over $Z$,
including all its components.  This is a smooth centre cut out by
two boundary parameters.  No third boundary component contains a
component of the centre.  The two parameters each have order one on
the corresponding exceptional divisor, so \eqref{tower:kummer} gives
coefficient zero there by the displayed congruence.  The calculation
holds on every branch above $Z$ since the two original coefficients
change by the same scalar.

The two blowup charts show that the strict transforms no longer meet
over $Z$ and that the total reduced boundary still has strict normal
crossings.  The coefficients at the generic points of the strict
transforms are unchanged.  This proves the stated properties by
induction.  A removed intersection cannot recur, since each later
$A_i$ lies over its preceding $A_i$.  After the finite list is exhausted,
the ramified divisors are pairwise disjoint.  We include all auxiliary
and exceptional divisors in $D'$.

\smallskip
\noindent\emph{Normalization.}
All geometric degrees used in the process are prime to $\ell$, so
the geometric cyclic extension of degree $\ell$ remains a field.
At any geometric point \eqref{tower:kummer} now has at most one
nonzero exponent.  The normalization is locally split \'etale if all
exponents vanish.  Otherwise it adjoins an $\ell$-th root of a single
parameter $t$, since the remaining exponent is invertible modulo
$\ell$ and the unit has an $\ell$-th root.  These descriptions prove
smoothness, flatness, total ramification and the assertion about the
inverse image of $D'$.  The action extends by normalization, as can
be checked after splitting $\mathcal G$ by an \'etale base change,
and gives a torsor away from $R$.  The degrees and constant fields
have the asserted properties by construction.
\end{proof}

%% file: division.tex
\section{Division of the arithmetic kernel}\label{tower:division-section}

We divide a difference of two moving points on a curve.  For odd $\ell$
we arrange that the two points are interchanged by a quadratic descent
datum.  This makes Frobenius act by inversion on every cyclic quotient
in the tower of division points.  At $\ell=2$ the ordered pair itself
suffices.

\subsection{Correspondences and the generic point}

We use smooth projective integral varieties over $k$, allowing their
fields of constants to exceed $k$.  The Chow group and arithmetic
cohomology of such a variety are intrinsic to its underlying scheme.
In a pushforward to a variety with smaller field of constants the
trace is included.

\begin{lemma}\label{tower:zero}
For every such $T$ of dimension $t$, the map
\[
   \mathrm{CH}_0(T)\otimes O\longrightarrow H^{2t}(T,O(t))
\]
is injective.
\end{lemma}

\begin{proof}
Work over the full constant field $\kappa$ of $T$.  The trace to
$\kappa$ detects the degree.  By unramified class field theory
\cite{tower:KatoSaito}, in the form of \cite[Theorem~9.2]{tower:KerzSchmidt},
reciprocity identifies $\mathrm{CH}_0(T)^0$ with the finite group
\[
   \ker\bigl(\pi_1^{\rm ab}(T)\to
                  \operatorname{Gal}(\bar\kappa/\kappa)\bigr).
\]
The surjection here splits by lifting arithmetic Frobenius, since
the target is $\widehat{\mathbb Z}$.  Thus characters of $\pi_1(T)$
with values in $\mathbb Z/\ell^a$, for varying $a$, separate the
$\ell$-primary part of this kernel.  For such a character $\chi$ and a
closed point $v$, the projection formula gives
\[
 \operatorname{Tr}_{T/\kappa}
     \bigl(\mathrm{cl}_{\ell^a}([v])\cup\chi\bigr)
     =\chi(\operatorname{Frob}_v)
       \quad\text{in } H^1(\kappa,\mathbb Z/\ell^a)
                         \simeq\mathbb Z/\ell^a.
\]
Indeed, corestriction from $\kappa(v)$ evaluates on arithmetic
Frobenius of $\kappa$ by evaluating the original character on
arithmetic Frobenius of $\kappa(v)$.  Vanishing of the integral
class gives zero in all these pairings.  This detects the whole
degree zero group after tensoring with $O$, as required.
\end{proof}

For $A$ and $B$ as above, with $a=\dim A$, any correspondence
$\Gamma\in\mathrm{CH}_a(A\times_k B)\otimes O$ acts on one-cycles by
pullback from $A$, intersection with $\Gamma$, and pushforward to $B$.
Compatibility of cycle classes with these operations gives a map
$\Gamma_*:\mathcal N(A)\to\mathcal N(B)$.  We put
$\mathcal N(B)=0$ if $\dim B=0$.

\begin{lemma}\label{tower:support}
If $\Gamma$ vanishes in $\mathrm{CH}_0(B_{k(A)})\otimes O$, then
$\Gamma_*$ vanishes on $\mathcal N(A)$.
\end{lemma}

\begin{proof}
By localization and passage to the limit over open subsets of $A$
we may represent $\Gamma$ by a cycle
over a proper closed subset of $A$.  For an integral term $Z$ let
$W$ be its image in $A$ and $c=\operatorname{codim}_A W\ge1$.
Take a smooth projective integral alteration $\widetilde W\to W$
of degree $n$ prime to $\ell$ by Gabber's theorem
\cite[Theorem~2.1]{tower:IT10}, taking a component dominating $W$.
Write $f:\widetilde W\to A$ for the composite.  Pull the generic fibre
of $Z\to W$ back to $k(\widetilde W)$ and take the closures of its
components with their scheme multiplicities.  This gives
$\widetilde Z\in\mathrm{CH}_a(\widetilde W\times_k B)$ with
$(f\times1)_*\widetilde Z=n[Z]$.  The equality holds on cycles since
the lengths times the residue field degrees at the generic points
sum to $n$.

For $u\in\mathcal N(A)$ the projection formula gives
\[
 n[Z]_*u=\widetilde Z_*(f^*u),\qquad
 f^*u\in\mathrm{CH}_{1-c}(\widetilde W)\otimes O.
\]
Here $f^*$ is the pullback on Chow cohomology of smooth varieties.
For $c>1$ the latter group is zero.  For $c=1$ the pullback has
zero arithmetic cycle class and hence vanishes by
Lemma~\ref{tower:zero}.  Since $n$ is a unit in $O$, this proves the
lemma.
\end{proof}

Write $f_*$ for the action of the graph closure of a dominant rational
map $f:A\dashrightarrow B$.  These actions compose, since graph
composition agrees with the graph of the composite over the generic
point of the source.  If $f$ is generically finite of degree $n$, then
\begin{equation}\label{tower:degree}
               f_*({}^t\Gamma_f)_*=n\,1_{\mathcal N(B)}.
\end{equation}
Indeed, over the generic point of $B$ the two graphs give pullback
and pushforward along an extension of degree $n$, including any
inseparable degree.  Lemma~\ref{tower:support} gives both assertions.
In particular $f_*$ is surjective when $\ell\nmid n$.

\subsection{Passing through a tower of torsors}

Put $e=1$ for $\ell=2$ and $e=2$ for odd $\ell$.  For any finite
field $\kappa$ over $k$, let $\kappa(e)$ be its extension of degree
$e$ in a fixed algebraic closure.  Write $\mathcal G$ for the group
scheme of order $\ell$ on which Frobenius acts by inversion, including
the constant group of order two.

\begin{lemma}\label{tower:lift}
Let $P$ be smooth, projective and geometrically integral over $\kappa$,
with $P_0^\circ$ the complement of a strict normal crossings divisor.
Suppose
\[
             P_s^\circ\longrightarrow\cdots\longrightarrow
                         P_1^\circ\longrightarrow P_0^\circ
\]
is a tower of $\mathcal G$-torsors with geometrically connected total
space.  There exist a smooth projective integral $k$-variety $Z$ and
a dominant generically finite rational map $Z\dashrightarrow P_{\kappa(e)}$
which factors rationally through $(P_s^\circ)_{\kappa(e)}$ and gives
a surjection
\[
            \mathcal N(Z)\longrightarrow \mathcal N(P_{\kappa(e)}).
\]
\end{lemma}

\begin{proof}
At level $i$ keep a smooth projective geometrically integral model
$Q_i$ over $\kappa_i$, with $[\kappa_i:\kappa]$ prime to $2\ell$.
The complement $Q_i^\circ$ of its strict normal crossings boundary
maps dominantly to $(P_i^\circ)_{\kappa_i}$ with generic degree $m_i$
prime to $\ell$.  Start with $Q_0=P$, $\kappa_0=\kappa$ and $m_0=1$.
All $P_i^\circ$ are geometrically connected as images of $P_s^\circ$.
The pullback of the next torsor to $Q_i^\circ$ stays geometrically
connected, since over the algebraic closure the cyclic extension of
degree $\ell$ is linearly disjoint from the extension of degree $m_i$.
Frobenius still acts by inversion because $[\kappa_i:\kappa]$ is odd.

Apply Proposition~\ref{tower:separation} to this pullback.  We obtain
a field $\kappa_{i+1}$, a change of base
$Q_i'\to (Q_i)_{\kappa_{i+1}}$ of degree $b_i$ prime to $\ell$ and
a normalized cover $Q_{i+1}\to Q_i'$ of degree $\ell$.
Use the full boundary provided there.  On its complement the cover
is the pullback of the original torsor, so we have the required map
to $(P_{i+1}^\circ)_{\kappa_{i+1}}$.  Computing degrees over
$(P_i^\circ)_{\kappa_{i+1}}$ gives
\[
              \ell m_{i+1}=\ell b_i m_i.
\]
In particular the next geometric degree remains prime to $\ell$.

Since $[\kappa_{i+1}:\kappa_i]$ is odd, the compositum
$\kappa_{i+1}\kappa_i(e)$ is $\kappa_{i+1}(e)$.  Consider the maps
\[
 (Q_{i+1})_{\kappa_{i+1}(e)}
       \longrightarrow (Q_i')_{\kappa_{i+1}(e)}
       \longrightarrow (Q_i)_{\kappa_i(e)}.
\]
The first is surjective on $\mathcal N$ by Theorem~\ref{ram:branched},
applied over $\kappa_{i+1}$.  The second has degree
$b_i[\kappa_{i+1}:\kappa_i]$, so \eqref{tower:degree} applies.
Composing and taking $Z=(Q_s)_{\kappa_s(e)}$ proves the lemma.
\end{proof}

\subsection{A family of curves with two marked points}

\begin{theorem}\label{tower:divisibility}
For every smooth projective integral variety $X$ over a finite field
of characteristic different from $\ell$,
\[
                      \mathcal N(X)=\ell\mathcal N(X).
\]
\end{theorem}

\begin{proof}
Take $k$ to be the full constant field of $X$, so $X$ is geometrically
integral.  Dimension zero is immediate, and in dimension one the
fundamental class gives injectivity,
so we may assume $d=\dim X\ge2$.  Use $d-1$ copies of a sufficiently
ample complete linear system on $X$, and let $S_0$ be the product of
their parameter spaces.  Write $K_0=k(S_0)$.  The generic intersection
is a smooth projective geometrically integral curve $C/K_0$ by Bertini.
Over a nonempty open $U_0\subset S_0$ we have a smooth projective family
$\mathcal C$ of such curves, its relative Jacobian $\mathcal A$, and
the difference morphism
\[
  \mathcal C\times_{U_0}\mathcal C\longrightarrow\mathcal A,
          \qquad (x,y)\longmapsto [x]-[y].
\]
The two projections to $X$ give a field identification
\begin{equation}\label{tower:incidence}
        K_0(C\times C)=k(X\times X)(t_1,\ldots,t_a)
\end{equation}
for some $a\ge0$.  Indeed, off the diagonal in $X\times X$ each
linear system is subject to two independent linear conditions.
The full incidence scheme there is a product of projective bundles
over this open.  Restricting to $U_0$ leaves a nonempty open in it,
also dense in the relative square over $U_0$.

Let $\mathcal A_{K_0}[\ell]$ have Galois image $G$.  In its splitting
field take the fixed field $K_1$ of a Sylow $\ell$-subgroup of $G$.
Then $[K_1:K_0]$ is prime to $\ell$ and over $K_1$ the image is an
$\ell$-group.  Let $S_1$ be the normalization of $S_0$ in $K_1$ and
$C_1$ the closure of $C_{K_1}$ in $X\times S_1$.

\smallskip
\noindent\emph{Compactifying before the twist.}
We arrange a model on which exchanging the two factors is regular
before choosing the extension of constants of degree $e$.  Apply
Temkin's relative curve theorem \cite[Theorem~4.2.1]{tower:Temkin}
to $C_1\to S_1$ with closed subset $E$ over $S_0-U_0$, namely the full
inverse image of that complement.  Use the set of primes other than
$\ell$.  The morphism is dominant between integral schemes, its generic
fibre is smooth of dimension one and $E$ has empty generic fibre.
The base is excellent and universally resolvable by alterations with
degrees supported on this set of primes, by
\cite[Theorem~4.3.1(i), (iii)]{tower:Temkin} over the perfect field $k$.
The result is a projective alteration $S\to S_1$ of degree prime to
$\ell$ and a projective modification $\widetilde C$ of the proper
transform of $C_1$, with a log smooth morphism
\[
                   (\widetilde C,D_C)\longrightarrow (S,D_S).
\]
We take a dominating integral component of the altered base whose
generic degree is prime to $\ell$. Both schemes are regular, with
simple normal crossings boundaries. For projectivity, $S_1$ is finite
over the projective base $S_0$. The strict transform is closed in
the projective base change of $C_1$, and the alteration of the base
and the modification of the strict transform are projective.  The support of $D_C$ is the union of the inverse images
of $E$ and $D_S$.  Over $K=k(S)$ the modification of the smooth
projective curve $C_K$ is an isomorphism.  In particular
$\ell\nmid[K:K_0]$.

Let $\kappa$ be the algebraic closure of $k$ in $K$.  Normality of $S$ makes these constants regular on $S$. The degree
$[\kappa:k]$ divides $[K:K_0]$ since $K_0/k$ is purely transcendental.
For odd $\ell$ this constant degree may be even.  We now work over
$\kappa$, and form the product in fine and saturated log schemes
\[
      M=(\widetilde C,D_C)
          \mathbin{\times^{\rm fs}_{(S,D_S)}}(\widetilde C,D_C).
\]
The underlying scheme is finite over the ordinary fibre product
\cite[Lemma~A.2]{tower:BKK}.  In charts one takes the pushout of
the monoids, then integralizes and saturates, giving respectively a
closed immersion and a finite map at the last two steps.  Hence $M$
is projective.  Log smoothness is stable under base change and
composition, and the smooth pair $(S,D_S)$ is log smooth over
$\operatorname{Spec}\kappa$ with the trivial log structure.  Thus $M$ is log regular,
in particular normal, with dense open of trivial log structure
\cite[1.4, 1.5, 1.8]{tower:IllusieVI}.  The generic fibre $C_K\times_K C_K$
is geometrically integral, so precisely one component dominates $S$.
This component is open and closed, is preserved by the transposition
and is geometrically integral over $\kappa$.  Indeed, $\kappa$ is
algebraically closed in $K$, and $K$ is algebraically closed in the
function field of that fibre.

For $e=2$ base change this component to $\kappa(2)$ and descend to
$\kappa$ using the transposition composed with constant conjugation.
For $e=1$
keep the component as it stands.  Projective descent is effective
here because the tensor product of a very ample bundle and its
transpose has a descent datum by exchanging the factors.  The log
structure descends in the \'etale topology, so the descended scheme
is still log regular.  Apply the monoidal resolution of Illusie and
Temkin \cite[3.4.4--3.4.9]{tower:IT8}.  This gives a projective
modification by normalized blowups, an isomorphism on the trivial
log locus, with regular source and normal crossings boundary.

For precision, we make this boundary strict.  In \'etale coordinates
with boundary $\prod_{j=1}^b z_j=0$, blow up the strict transforms of
the original intersections of $r$ branches, in decreasing order of $r$
down to two.  At a given step distinct centres of that order have been
separated by the blowups of their larger intersections.  Thus their
union is smooth and descends, since its definition is invariant under
permuting the branches.  In the coordinate charts of these blowups,
intersecting boundary branches are indexed by a chain of nested
nonempty subsets of $\{1,\ldots,b\}$.  Indeed, blowing up the deepest
intersection singles out one parameter in each chart and leaves the
same construction on the ratios of the others to it.  The subset
sizes in a chain are distinct.  They record the order of the original
intersection giving each exceptional divisor, with size one for the
original branches, so two local branches of a single global component
cannot meet.  This proves strict normal crossings.

Write $W/\kappa$ for this smooth projective geometrically integral
model and $W^\circ$ for its trivial log locus.  Both projections on
that locus after extension to $\kappa(e)$ avoid $D_C$ and therefore
give two marked points $x,y$ of the family over $U_0$.  The map to
$S$ is defined over $\kappa$.  For $e=2$ the nontrivial constant
automorphism interchanges the points.  With $L=K\kappa(e)$ we have
\begin{equation}\label{tower:degree-initial}
  \kappa(e)(W)=L(C_L\times_L C_L),\qquad
  [\kappa(e)(W):K_0(C\times C)]=e[K:K_0].
\end{equation}
Here $[L:K]=e$ by the definition of $\kappa$, and the second equality
uses geometric integrality of $C\times C$ over $K_0$.

\smallskip
\noindent\emph{The division points.}
Pull back $\mathcal A$ to $W^\circ$.  For $e=2$ twist by $[-1]$ along
$\kappa(2)/\kappa$, and for $e=1$ use the pullback itself.  Denote the
resulting abelian scheme by $\mathcal A'$.  The difference
$\delta=[x]-[y]$ descends to a section of $\mathcal A'$ over
$W^\circ$, since interchanging the points negates their difference.

Before twisting, the image on $\ell$-torsion is an $\ell$-group.
Indeed the image over $K$ is already an $\ell$-group and passage to
the function field of $W$ can only decrease it.  This computes the
image on $W^\circ$ because the Galois group of the generic point
surjects onto the fundamental group of a normal integral scheme.
Every finite $\ell$-group acting linearly over $\mathbb F_\ell$ has
a complete invariant flag with trivial action on successive quotients.
Orbit counting gives a nonzero fixed vector in each nonzero quotient,
which proves this by induction.  Twisting this flag by the scalar
character above gives finite \'etale subgroup schemes
\[
  0=V_0\subset V_1\subset\cdots\subset V_{2g}=\mathcal A'[\ell],
      \qquad V_i/V_{i-1}\simeq\mathcal G_{W^\circ},
\]
where $g$ is the genus of $C$.  Put $T=[\ell]^{-1}(\delta)$ in
$\mathcal A'$.  Each arrow of
\begin{equation}\label{tower:division-torsors}
  T=T/V_0\longrightarrow T/V_1\longrightarrow\cdots
                   \longrightarrow T/V_{2g}=W^\circ
\end{equation}
is a $\mathcal G$-torsor.

To see geometric connectedness, pass to the geometric generic point
of $S$.  The twist is split there and the base is the square of the
geometric generic curve.  Fixing the second point $y$ gives the Abel
map $f_y:C_{\bar K}\to A$, where $A$ is its Jacobian.  The pullback
of $[\ell]:A\to A$ by $f_y$ is connected.  Otherwise the image $H$
of the monodromy in $A[\ell]$ would be proper, and quotienting by $H$
would give a lift of $f_y$ through the nontrivial isogeny
$A/H\to A$ induced by $[\ell]$.  Translate the lift by a kernel
point to send $y$ to zero.  By the universal property of the Jacobian
\cite[Proposition~6.1]{tower:MilneJ} the lift would induce a section
of the isogeny.  A section is a closed immersion of equal-dimensional
abelian varieties, hence an isomorphism, a contradiction.
This proves the assertion for the square as well, since every
connected component of a finite \'etale cover of the square maps
onto it.  Likewise every component of $T_{\bar\kappa}$ dominates
$W^\circ_{\bar\kappa}$ and would meet the geometric generic fibre.
Thus $T$ is geometrically connected.

\smallskip
\noindent\emph{Returning to one-cycles on $X$.}
Apply Lemma~\ref{tower:lift} to \eqref{tower:division-torsors}.
By \eqref{tower:incidence} and \eqref{tower:degree-initial} we obtain
dominant rational maps over $k$
\[
  Z\dashrightarrow W_{\kappa(e)}
        \dashrightarrow (X\times X)\times\mathbb P^a
        \longrightarrow X\times X.
\]
The first is surjective on $\mathcal N$ by that lemma, the second by
\eqref{tower:degree} since $\ell\nmid e[K:K_0]$, and the third by a
constant section.  The map
\[
  (\operatorname{pr}_1)_*-(\operatorname{pr}_2)_*:
                \mathcal N(X\times X)\longrightarrow\mathcal N(X)
\]
is also onto.  Indeed, $X$ has a zero-cycle $z$ of degree one by
\cite{LangWeil}, using points over two sufficiently large constant
extensions of coprime degrees.  The class $u\times z$ gives a right
inverse, since the second projection contracts each curve in this
product.  The whole composite is therefore a surjection
$\Phi:\mathcal N(Z)\to\mathcal N(X)$.

Over $k(Z)$ we have the two marked points on the curve and, by the
factorization through $T$ after splitting the twist, a Jacobian
point $w$ with $\ell w=[x]-[y]$.  Having a rational point on the
curve identifies its rational Jacobian points with degree zero
divisor classes, by rigidifying at that point.  Push a representative
of $w$ to $X_{k(Z)}$ and take its closure to obtain a correspondence
$Q\in\mathrm{CH}_{\dim Z}(Z\times_k X)$.  Over the generic point
of $Z$, the difference of the two graphs giving $\Phi$ agrees with
$\ell Q$ in the Chow group.  By Lemma~\ref{tower:support},
$\Phi=\ell Q_*$ on $\mathcal N(Z)$.  Consequently
\[
     \mathcal N(X)=\Phi(\mathcal N(Z))
                    \subseteq\ell\mathcal N(X)\subseteq\mathcal N(X).
\]
\end{proof}

%% file: completion.tex
\section{Completion and unramified cohomology}\label{sec:completion}

\begin{proof}[Proof of Theorem~\ref{main:complete}]
By Theorems~\ref{main:surj} and \ref{tower:divisibility} we have
\[
 0\longrightarrow\cN(X)\longrightarrow\CH_1(X)\otimes O
     \xrightarrow{\ \cl\ }B_2(X)\longrightarrow0,\qquad
 \cN(X)=\ell\cN(X).
\]
Reduction modulo $\ell^a$ is right exact and the first term has
zero reduction. Since $O/\ell^a=\Z/\ell^a$, we obtain
\[
    \CH_1(X)/\ell^a\xrightarrow{\;\sim\;}B_2(X)/\ell^a .
\]
The coefficient exact sequence embeds the right hand group in
$H^{2d-2}(X,\Z/\ell^a(d-1))$. The image consists precisely of
the classes admitting an integral lift, or equivalently the kernel
of the Bockstein into $H^{2d-1}(X,O(d-1))$. Taking the inverse
limit proves the completion statement since $B_2(X)$ is a
finitely generated $O$-module. The assertion for an arbitrary
integer prime to $p$ follows by the Chinese remainder theorem.
\end{proof}

\subsection{Threefolds}

For an integral smooth projective $X/k$, unramified means that
the residues at all codimension one points of $X$ vanish. We use
the corresponding subgroup of the cohomology of $k(X)$.

\begin{proof}[Proof of Theorem~\ref{main:nr}]
Suppose $\dim X=3$ and put
\[
 U_\ell=H^3_{\nr}(k(X)/k,J(2)),\qquad
 M=\CH^2(X),\qquad N=H^4_{\et}(X,\Z(2)),
\]
where the last group denotes \'etale motivic cohomology. By
\cite[Th\'eor\`eme 2.2]{CTK}, the quotient of $U_\ell$ by its
maximal divisible subgroup is the torsion of the cokernel of
the integral cycle map in degree four. Theorem~\ref{main:surj}
therefore gives divisibility of $U_\ell$.

To show that this divisible group vanishes, we use the fundamental
sequence and the coefficient triangle of
\cite[(1.3), (1.5), (2.4)]{CTK}. They give
\[
 0\longrightarrow M\longrightarrow N
   \longrightarrow H^3_{\nr}(k(X)/k,\Q/\Z(2))\longrightarrow0,
 \qquad N/\ell^a\lhook\joinrel\longrightarrow
                 H^4(X,\Z/\ell^a(2)).
\]
The composite from $M/\ell^a$ is the usual finite cycle map, which
is injective by Theorem~\ref{main:complete}. Applying multiplication
by $\ell^a$ to the short exact sequence gives surjections
\[
            N[\ell^a]\longrightarrow U_\ell[\ell^a]
                     \qquad(a\ge1).
\]
The coefficient triangle gives a surjection
$H^3(X,\Z/\ell^a(2))\twoheadrightarrow N[\ell^a]$.
By weights in geometric degrees two and three, Hochschild--Serre
gives $H^3(X,\Q_\ell(2))=0$, so $H^3(X,O(2))$ is finite.
The ordinary coefficient sequence now gives the uniform estimate
\[
 \#U_\ell[\ell^a]\leq \#H^3(X,\Z/\ell^a(2))
 \leq \#H^3(X,O(2))\cdot\#H^4(X,O(2))_{\Ts}.
\]
The increasing union of these bounded finite subgroups is $U_\ell$.
It is finite and divisible, hence zero.

For a field $K$ of characteristic different from $\ell$,
Merkurjev--Suslin identifies $H^2(K,J(2))$ with
$K_2^M(K)\otimes J$, a divisible group. Therefore
\[
 H^3(K,\mu_{\ell^a}^{\otimes 2})\longrightarrow H^3(K,J(2))
\]
is injective. The map preserves unramified classes by compatibility
with residues, giving the finite coefficient assertion. See also
\cite[Remarque 5.6]{CTK}.

Finally a finite coefficient class on $\bar k(X)$ descends to a
finite extension of $k$. At that level it can have only finitely
many nonzero residues, by spreading out on a nonempty open.
If it is geometrically unramified, each of these residues vanishes
over a further finite extension of constants, by continuity, taking
all geometric components of the corresponding divisors. Constant
extensions are \'etale, so no new ramification is introduced.
The finite field assertion then kills the original class.
For $J(2)$ one may pass to the direct limit: after choosing a
finite coefficient representative there are only finitely many
residues to kill by increasing the coefficient level. This proves
the assertion over $\bar k$ as well.
\end{proof}

The distinction between completion and tensor product is particularly
transparent in dimension three. The composite
\[
 H^3(X,J(2))\longrightarrow N\{\ell\}
             \longrightarrow H^4(X,O(2))_{\Ts}
\]
is the Bockstein isomorphism. Indeed, at level $\ell^a$ the
boundary into $N[\ell^a]$ followed by reduction modulo $\ell^b$
is the boundary for
\[
 0\longrightarrow\Z/\ell^b(2)
 \xrightarrow{\ \ell^a\ }\Z/\ell^{a+b}(2)
 \longrightarrow\Z/\ell^a(2)\longrightarrow0
\]
by naturality of the coefficient triangles. Take the limit in
$b$ and then the direct limit in $a$. The first map in the
composite is onto because the surjections to $N[\ell^a]$ are
compatible with coefficient inclusions. Thus the second is injective. The injection
$M\hookrightarrow N$ now shows that the cycle map is injective on
$M\{\ell\}$. By flatness of $O$ this is precisely the torsion of
$M\otimes O$. Thus $\cN(X)$ in dimension three is uniquely
$\ell$-divisible. The completion theorem does not require this
rational vector space to vanish.

\subsection{When the ordinary tensor product suffices}

We finish with a consequence of the decomposition of the diagonal
argument of Bloch and Srinivas \cite{BS}. We state the support
condition at the single point where the proof uses it.

\begin{corollary}\label{main:support}
Suppose $X$ is integral. Let $K=k(X)$, let $\Omega$ be an algebraic
closure of $K$, and let $\eta\in X(\Omega)$ be the point induced by
the generic point of $X$. Suppose there are finitely many smooth
projective integral $k$-varieties $V_i$ and correspondences
$D_i\in\CH_{\dim V_i}(V_i\times_k X)\otimes\Q$ such that
\[
 [\eta]\in \sum_i (D_i)_*\big(\CH_0((V_i)_\Omega)\otimes\Q\big)
                      \quad\text{in }\CH_0(X_\Omega)\otimes\Q .
\]
If $\cN(V_i)=0$ for each $i$ at a given $\ell\ne p$, then
$\cl_X:\CH_1(X)\otimes\Z_\ell\to B_2(X)$ is an isomorphism.
In particular, if all $V_i$ have dimension at most two, this holds
at every $\ell\ne p$, and $\CH_1(X)\otimes\Z[1/p]$ is finitely
generated as a $\Z[1/p]$-module.
\end{corollary}

\begin{proof}
Clear the denominators of the correspondences and of the zero-cycles,
and multiply once more to kill the torsion difference in the integral
Chow group. The resulting equality for a positive multiple of $[\eta]$
descends to a finite extension $L/K$, since the cycles and the rational
equivalences involve only finitely many coefficients. Push down to $K$.
The left hand multiple acquires a factor $[L:K]$, including any
inseparable degree. On the right the correspondence action commutes
with this pushforward. Closing the resulting zero-cycles over $X$ gives
integral correspondences $T_i\in\CH_{\dim X}(X\times_k V_i)$ and
\[
        b\Delta_X=\sum_i D_i\circ T_i+R,\qquad b>0,
\]
where the $D_i$ now denote integral multiples of the original ones
and $R$ restricts to zero at the generic point of the source.
Lemma~\ref{tower:support} and the hypothesis on the $V_i$ give
$b\cN(X)=0$. Since multiplication by $b$ is surjective on
$\cN(X)$ by Theorem~\ref{tower:divisibility}, the kernel vanishes.
Use Theorem~\ref{main:surj} for surjectivity.

If $\dim V_i\le2$, the required injectivity follows from
Lemma~\ref{geom:pic} and the fundamental class of a curve.
Also each $\CH_1(V_i)$ is finitely generated. By localization we
can represent $R$ by a cycle over a proper closed subset of $X$.
For each of its finitely many terms use the integral pullback and
pushforward calculation in the proof of Lemma~\ref{tower:support}.
After multiplying by a common multiple $m>0$ of the alteration
degrees, its action on $\CH_1(X)$ factors through a finite sum of
groups $\CH_0(\widetilde W)$ for smooth projective varieties over
finite fields. These are finitely generated by class field theory
as in Lemma~\ref{tower:zero}. Thus $mb\,\CH_1(X)$ is a subgroup of
a finitely generated abelian group. Write $mb=p^a n$ with $p\nmid n$.
Theorem~\ref{main:complete} embeds $\CH_1(X)/n$ in a finite group.
After inverting $p$ this is the quotient by the image of
multiplication by $mb$, which proves finite generation.
\end{proof}